\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{5b563f854bd6f09c8d94b4a3dec5152932d2c6197114e2ee9f753177bc611567}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\nset}[1]{[#1]}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\idx}[2]{[#1:#2]}
\newcommand{\ga}[2]{#1[#2]}
\newcommand{\dl}[1]{\delta_{#1}}
\newcommand{\push}[1]{#1_{*}}
\newcommand{\adj}[1]{#1^{\ast}}
\newcommand{\tp}[1]{#1^{\mathsf T}}
\newcommand{\Eu}[3]{E_{#1,#2}(#3)}
\newcommand{\Unit}[1]{#1^{\times}}
\newcommand{\comm}[2]{[#1,#2]}
\newcommand{\pim}[2]{#1_{#2}}
\newcommand{\nrk}[2]{r_{#1}(#2)}
\newcommand{\Adj}[2]{\mathrm{Adj}_{#1}(#2)}
\newcommand{\nark}[3]{r^{\mathrm{adj}}_{#1,#2}(#3)}
\newcommand{\ball}[2]{B_{#1}(#2)}
\newcommand{\nul}[2]{\nu(#1,#2)}
\newcommand{\indm}[2]{\Phi_{#1,#2}}
\newcommand{\matat}[2]{\mathrm{mat}_{#2}(#1)}
\newcommand{\Free}[1]{\mathrm F_{#1}}
\newcommand{\EL}[2]{\mathrm{EL}_{#1}(#2)}
\newcommand{\GL}[2]{\mathrm{GL}_{#1}(#2)}
\newcommand{\xel}[3]{x_{#1#2}(#3)}
\newcommand{\Uni}[1]{\mathrm U(#1)}
\newcommand{\Ort}[1]{\mathrm O(#1)}
\newcommand{\Fix}[2]{#1^{#2}}
\newcommand{\Heis}[1]{\mathrm H_{#1}}
\newcommand{\dotp}[2]{#1\cdot #2}
\newcommand{\Tr}[2]{T(#1,#2)}
\newcommand{\Wre}[1]{W_{#1}}
\newcommand{\Res}[2]{R(#1,#2)}
\newcommand{\Kp}[2]{K_{#1}(#2)}
\newcommand{\CI}{\mathcal I}
\newcommand{\PI}{\mathcal P}
\newcommand{\ME}{\mathcal E}
\newcommand{\tru}{\mathrm{true}}
\newcommand{\fal}{\mathrm{false}}
\DeclareMathOperator{\aug}{aug}
\DeclareMathOperator{\reg}{reg}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\const}{const}
\DeclareMathOperator{\Per}{Per}
\DeclareMathOperator{\red}{red}
\DeclareMathOperator{\out}{out}
\DeclareMathOperator{\ent}{ent}
\DeclareMathOperator{\erow}{row}
\DeclareMathOperator{\ecol}{col}
\DeclareMathOperator{\esgn}{sgn}
\DeclareMathOperator{\elab}{lab}
\DeclareMathOperator{\ex}{ex}
\DeclareMathOperator{\padv}{pv}
\DeclareMathOperator{\padl}{pl}
\DeclareMathOperator{\cgen}{gen}

\title{Chain-dependent mod~$p$ ranks in Kazhdan groups}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Chain-dependent mod $p$ ranks in Kazhdan groups}

\hypersetup{
  pdftitle={Chain-dependent mod p ranks in Kazhdan groups},
  pdfauthor={Yifeng Li},
  pdfsubject={Let p be a prime. Every finitely generated group F embeds in a finitely generated group G with Kazhdan's property (T), chosen before any chain, such that every residual chain of F with p-power indices is the trace on F of a residual chain (G\_j) of G with p-power indices with intersection of the subgroups F G\_j equal to F. Applied to a recent counterexample over a free group to Lueck's approximation in characteristic p, this gives matrices over the group algebras, over every field of characteristic p, of finitely generated groups with property (T) whose normalised ranks have different limits along two residual chains with p-power indices. For odd p, every matrix over the group algebra over F\_p of a free group of positive rank embedded in a finitely generated group E is encoded into one finite symmetric generating set S of E x P, with P a finite 2-group, so that for every normal subgroup H of E of p-power index the normalised mod p adjacency rank of the Cayley graph of (E x P)/(H x \{1\}) with respect to S is an affine function, independent of H, of the normalised rank of the matrix at H. The resulting Cayley graphs of finite quotients of one group with property (T) satisfy a uniform Poincare inequality, every ball of the word metric eventually maps injectively to them, and along two residual chains with p-power indices in a common subgroup of finite index their normalised adjacency ranks over F\_p tend to a limit L, respectively stay at most L - 1/|S|, where S is the generating set. The results are formalised in Lean 4},
  pdfkeywords={Kazhdan's property (T), residual chains, Lueck approximation, positive characteristic, mod p rank, Cayley graphs, group algebras, Heisenberg group, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $p$ be a prime. Every finitely generated group $F$ embeds in a finitely generated group $G$
with Kazhdan's property (T), chosen before any chain, such that every residual chain of $F$ with
$p$-power indices is the trace on $F$ of a residual chain $(G_j)$ of $G$ with $p$-power indices
with $\bigcap_jFG_j=F$. Applied to a recent counterexample over a free group to Lück's
approximation in characteristic $p$, this gives matrices over the group algebras, over every field
of characteristic $p$, of finitely generated groups with property (T) whose normalised ranks have
different limits along two residual chains with $p$-power indices. For odd $p$, every
matrix over the group algebra over $\F_p$ of a free group of positive rank embedded in a finitely
generated group $E$ is encoded into one finite symmetric generating set $S$ of $E\times P$, with $P$
a finite $2$-group, so that for every normal subgroup $H$ of $E$ of $p$-power index the normalised
mod~$p$ adjacency rank of the Cayley graph of $(E\times P)/(H\times\{1\})$ with respect to $S$ is an
affine function, independent of $H$, of the normalised rank of the matrix at $H$. The resulting Cayley graphs of finite quotients of one group with property (T) satisfy a
uniform Poincaré inequality, every ball of the word metric eventually maps injectively to them, and
along two residual chains with $p$-power indices in a common subgroup of finite index their
normalised adjacency ranks over $\F_p$ tend to a limit $L$, respectively stay at most $L-1/\card S$,
where $S$ is the generating set. The results are formalised in Lean~4.
\end{abstract}

\keywords{Kazhdan's property (T), residual chains, Lück approximation, positive characteristic,
mod $p$ rank, Cayley graphs, group algebras, Heisenberg group, formal verification}

\section{Introduction}\label{sec:intro}

Let $G$ be a group, $K$ a field and $A$ a matrix over the group algebra $K[G]$. For a normal subgroup
$N$ of finite index, $A$ acts on a finite dimensional space of functions on $G/N$, and the rank of
this action divided by the index $\idx GN$ is the normalised rank of $A$ at $N$. For a chain
$G>G_1>G_2>\cdots$ of normal subgroups of finite index with trivial intersection, Jaikin-Zapirain asks
whether the normalised ranks of $A$ along the chain converge, whether the limit depends on the chain
and which values it takes \cite[Question~1.1, p.~2]{JaikinZapirain2019}. He states the conjecture
that (1) they converge, (2) the limit does not depend on the chain, and (3) under a bound on the
orders of the finite subgroups of $G$ the limit lies in $\frac1{\mathrm{lcm}(G)}\Z$, where
$\mathrm{lcm}(G)$ is the least common multiple of these orders; parts (1) and (2) form the Lück
approximation conjecture \cite[Conjecture~1.2, p.~2]{JaikinZapirain2019}, and in positive
characteristic he records that they are only known when $G$ is amenable \cite[p.~3]{JaikinZapirain2019}.
His Conjecture~2.4 states convergence and independence for sofic approximations of $G=F/N$
\cite[Conjecture~2.4, p.~8]{JaikinZapirain2019}. The same convergence and independence are parts (1)
and (2) of a conjecture of Jaikin-Zapirain and Souza, whose part (3) concerns locally indicable groups
\cite[Conjecture~2, p.~39 of arXiv~v2]{JaikinZapirainSouza2026}. Abért, Jaikin-Zapirain and Nikolov
prove the convergence and the independence of the chain for finitely generated amenable groups over
every field, a result of Elek, and call it an important question whether amenability can be omitted
for $K=\F_p$ \cite[Theorem~17 and the sentence after it, p.~16]{AbertJaikinZapirainNikolov2011}. Page
numbers in citations are the printed page numbers of the version identified in the bibliography by its
arXiv or Hexagon version, by its commit or by its date, and of the preprint version for
\cite{JaikinZapirain2019}.

Part (2) fails in positive characteristic. Brende and Claude~Opus~5.5 give a $110\times110$ matrix
over $\F_3[F]$, with $F$ the free group of rank $89$, whose normalised ranks tend to $110$ along every
chain with $3$-group quotients that is cofinal in the pro-$3$ topology, while along a congruence chain
whose quotients are $11$-groups the normalised kernel stays at least $20$, and their Theorem~A states
that part (2) fails over every field of characteristic $3$ \cite[Theorems~A, P and~H, p.~3]{BrendeClaude2026}.
Naik gives, over $\F_2$, a matrix over the group algebra of a free group and two strictly descending
chains of normal subgroups of finite index with trivial intersection along which the normalised ranks
converge to limits that differ by at least $2^{-36}$ \cite[Theorem~B, p.~5, and Corollary~1.3]{Naik2026};
the two chains are nested \cite[Section~8.8]{Naik2026}, and for every $s\ge2$ no quotient by the
$s$th term of either chain is a $2$-group \cite[Remark~8.9, p.~33]{Naik2026}. The note of Claude proves that over
every field of characteristic $p>0$ there are a finitely generated free group and a matrix over its
group algebra whose normalised nullities converge to a limit at least $1$ along one residual chain and
to $0$ along another, and for every $\varepsilon>0$ to a limit strictly between $0$ and $\varepsilon$
along a third, all indices in these chains being powers of $p$ \cite[Theorem~1.2, p.~1]{Claude2026}.
It states that the convergence part of the conjecture is open in characteristic $p$
\cite[Open Problem~6.3, p.~9]{Claude2026}. Building on this note \cite[Section~2.2, p.~5]{Ganz2026},
Ganz constructs for every prime $p$ finitely presented residually $p$ groups and matrices over their
group algebras over $\F_p$ whose limits of normalised nullities along chains of normal subgroups of
index $p^j$ fill the cube $[0,1]^{\N}$, and, for every $0<\varepsilon<1$, a group and one element
without nonzero left or right annihilators, both of which may depend on $\varepsilon$, whose limits
along such chains fill $[0,1-\varepsilon]$ \cite[Theorems~C and~D, p.~3]{Ganz2026}.

We ask whether chain dependence can occur in groups with Kazhdan's property (T). Ershov and
Jaikin-Zapirain prove that the group $\EL nR$ generated by the elementary matrices has property (T)
for every finitely generated associative ring $R$ with $1$ and every $n\ge3$
\cite[Theorem~1.1, p.~1]{ErshovJaikinZapirain2010}. With this theorem Mimura proves that every
countable residually finite group embeds in a residually finite group with property (T)
\cite[Proposition~2.1, p.~4]{Mimura2019}. In his proof the group with property (T) is the elementary
group $E(n,\F_p[\tilde H])$, $n\ge3$, over the group algebra of a residually finite $2$-generated
group $\tilde H$ that contains the given group, the given group enters through groups generated by
involutions, and the residual finiteness comes from the kernels of the maps to
$E(n,\F_p[\tilde H/\tilde N_m])$ for a chain $(\tilde N_m)$ of normal subgroups of $\tilde H$
\cite[pp.~4--5, Lemmas~2.2 and~2.3]{Mimura2019}.

The third context is that of graphs. Abért asks whether, for a locally convergent sequence of integer
labelled graphs of bounded degree, the normalised mod $p$ rank of the adjacency matrix converges
\cite[Question~12, p.~3]{Abert2010}. Mészáros states a conjecture of Abért and Szegedy: for every
Benjamini--Schramm convergent sequence of finite graphs and every prime $p$, the dimension of the
kernel of the adjacency matrix over $\F_p$ divided by the number of vertices converges
\cite[Section~1, p.~5]{Meszaros2020}. Yoshida gives two sequences of finite simple bipartite graphs of
maximum degree three with a common Benjamini--Schramm limit along which the normalised adjacency
ranks over $\F_2$, and over every field of characteristic two, converge to different limits, and
states that this disproves the conjecture of Abért and Szegedy in characteristic two
\cite[Theorem~1.1 and the sentence after it, p.~2]{Yoshida2026}. He also obtains every value of an
interval $[a_0,a_1]$ as a limiting normalised rank for the same local limit
\cite[Corollary~6.2, p.~10]{Yoshida2026}, and notes that his argument leaves odd characteristic open
and does not give towers of connected covers along a chain of normal subgroups of one group
\cite[Section~10, p.~14]{Yoshida2026}. The note of Claude gives two sequences of graphs of bounded
degree with the same Benjamini--Schramm limit, made of bipartite graphs of a matrix over a free group,
along which the normalised adjacency ranks over $\F_2$ have different limits, and states that
alternating between the two sequences answers Abért's question in the negative for $p=2$ and that
labelling the edges by the coefficients does so for every $p$
\cite[Corollary~6.2 and the paragraph after it, p.~8]{Claude2026}.

This paper places the dependence on the chain inside groups with property (T), for every prime $p$,
and, for odd $p$, inside the Cayley graphs of the finite quotients of one group with property (T)
with respect to one generating set. The objects in the statements are defined in \cref{sec:defs}:
property (T) (\cref{def:property-t}), residual chains and $p$-power indices
(\cref{def:residual-chain}), the normalised rank $\nrk NA$ (\cref{def:normalised-rank}), the
normalised adjacency rank $\nark kNS$ of the Cayley graph (\cref{def:cayley-adjacency}) and the
sets $\ball Sr$ (\cref{def:word-ball}).

\subsection{Embeddings that extend chains}\label{sec:intro-embedding}

\begin{theorem}\label{thm:embedding}
Let $p$ be a prime and $F$ a finitely generated group. There are a group $G$ and a homomorphism
$\iota\colon F\to G$ such that $G$ is finitely generated, $G$ has property (T), $\iota$ is injective,
and for every residual chain $(c_j)$ of $F$ with $p$-power indices there is a residual chain $(c'_j)$
of $G$ with $p$-power indices such that $\iota^{-1}(c'_j)=c_j$ for every $j\in\N$ and
\[
\bigcap_{j\in\N}\bigl(\iota(F)\vee c'_j\bigr)=\iota(F).
\]
\end{theorem}
% Lean: thm_embedding (P0021/Theorems.lean), Statements.KazhdanEmbedding (B0080/Statements/Main.lean), R0179 (B0080/Verify.lean), kazhdan_embedding, exists_kazhdan_embedding (B0080/Embedding/Main.lean)

The group $G$ and the map $\iota$ are chosen before the chain. Mimura's proposition says nothing about
chains; \cref{thm:embedding} adds that every residual chain of $F$ with $p$-power indices extends to such a
chain of $G$, with $\bigcap_j(\iota(F)\vee c'_j)=\iota(F)$. The clause on chains is
vacuous when $F$ has no residual chain with $p$-power indices; this is the case for every finite group
whose order is not a power of $p$, since a finite group with such a chain has order a power of $p$,
and by \cref{cor:residually-p} it is never the case for a finitely generated residually $p$ group.
% Lean: cor_finite_chain, eventually_eq_bot, cor_residually_p (P0021/Chains.lean)

A group $F$ is \emph{residually $p$} if for every $g\in F$ with $g\ne1$ there is a normal subgroup $N$
of $F$ such that $\idx FN$ is a power of $p$ and $g\notin N$.

\begin{corollary}\label{cor:residually-p}
Let $p$ be a prime and $F$ a finitely generated group that is residually $p$. Then $F$ has a
residual chain with $p$-power indices, and there are a group $G$ and an injective homomorphism
$\iota\colon F\to G$ such that $G$ is finitely generated, has property (T) and is residually $p$, and
for every residual chain $(c_j)$ of $F$ with $p$-power indices there is a residual chain $(c'_j)$ of
$G$ with $p$-power indices such that $\iota^{-1}(c'_j)=c_j$ for every $j\in\N$ and
$\bigcap_{j}(\iota(F)\vee c'_j)=\iota(F)$.
\end{corollary}
% Lean: cor_residually_p, IsResiduallyP, exists_residualChain_of_isResiduallyP, infPrefix, infPrefix_succ, infPrefix_normal, infPrefix_index, infPrefix_le (P0021/Chains.lean), thm_embedding (P0021/Theorems.lean), exists_index_inf, IsResidualChain.exists_notMem (B0080/Chains/Basic.lean)

\begin{proof}
As a quotient of a free group on a finite set, $F$ is countable; let $k\mapsto u_k$ be a surjection
from $\N$ onto $F$, choose normal subgroups $K_k$ of $p$-power index with $u_k\notin K_k$ if
$u_k\ne1$ and $K_k=F$ otherwise, and put $c_j=K_0\cap\dots\cap K_j$. This is a residual chain, and
its indices are powers of $p$ since an intersection of two normal subgroups of $p$-power index has
$p$-power index (\texttt{exists\_index\_inf}, \texttt{B0080/Chains/Basic.lean}). Take $G$ and $\iota$
as in \cref{thm:embedding} and the chain $(c'_j)$ of $G$ that extends $(c_j)$; every $g\ne1$ of $G$
lies outside some $c'_j$ (\texttt{IsResidualChain.exists\_notMem}, \texttt{B0080/Chains/Basic.lean}),
so $G$ is residually $p$.
\end{proof}

\subsection{Ranks over group algebras}\label{sec:intro-rank}

\begin{theorem}\label{thm:rank}
Let $p$ be a prime. There are a group $G$, natural numbers $a$ and $b$, a matrix
$A\in M_{a\times b}(\ga{\F_p}G)$ and residual chains $(c_j)$ and $(c'_j)$ of $G$ with $p$-power indices
such that $G$ is finitely generated, $G$ has property (T),
\[
\nrk{c_j}A\to b\quad(j\to\infty),\qquad \nrk{c'_j}A\le b-1\quad\text{for every }j\in\N,
\]
and the sequence $(\nrk{c'_j}A)_j$ converges. Moreover:
\begin{enumerate}[label=(\alph*)]
\item There are a group $G$, natural numbers $a$ and $b$, a matrix $A\in M_{a\times b}(\ga{\F_p}G)$,
residual chains $(c_j)$ and $(c'_j)$ of $G$ with $p$-power indices and $L\in\R$ such that
\begin{enumerate}[label=(\roman*)]
\item $G$ is finitely generated, has property (T) and is infinite;
\item $c_j\le c'_j$ for every $j\in\N$;
\item $\nrk{c_j}A\to b$, $\nrk{c'_j}A\le b-1$ for every $j\in\N$, $\nrk{c'_j}A\to L$, and $L\le b-1$;
\item for every real $\varepsilon>0$ there are a residual chain $(c''_j)$ of $G$ with $p$-power indices
and $L''\in\R$ with $\nrk{c''_j}A\to L''$ and $b-\varepsilon<L''<b$.
\end{enumerate}
\item There are a group $G$, natural numbers $a$ and $b$, a matrix $A\in M_{a\times b}(\ga{\F_p}G)$ and
residual chains $(c_j)$ and $(c'_j)$ of $G$ with $p$-power indices such that $G$ is finitely generated,
$G$ has property (T), and for every field $k$ of characteristic $p$, with $A_k\in M_{a\times b}(\ga kG)$
the matrix obtained from $A$ by mapping every coefficient along the ring homomorphism $\F_p\to k$,
$\nrk{c_j}{A_k}\to b$, $\nrk{c'_j}{A_k}\le b-1$ for every $j\in\N$, and the sequence
$(\nrk{c'_j}{A_k})_j$ converges.
\end{enumerate}
\end{theorem}
% Lean: thm_rank (P0021/Theorems.lean), Statements.RankDependsOnChain (B0080/Statements/Main.lean), R0180 (B0080/Verify.lean), rank_depends_on_chain (B0080/Rank/ChainDependence.lean), cor_rank_nested (P0021/Rank.lean), thm_rank_all_fields, normalizedRank_extendScalars (P0021/Corollaries.lean)

\Cref{thm:rank} is proved in \cref{sec:ranks-proof}. By (a)(iii) and (a)(iv), the limits along residual
chains with $p$-power indices of one matrix over one group include $b$, a value at most $b-1$, and
values strictly below $b$ that accumulate at $b$. In particular there are a finitely generated group
$G$ with property (T) and a matrix $A$ over $\ga{\F_p}G$ such that no real number is the limit of
$(\nrk{c_j}A)_j$ for every residual chain $(c_j)$ of $G$ with $p$-power indices.
% Lean: cor_rank_nested, cor_chain_dependence (P0021/Rank.lean)
The residual chains of \cref{thm:rank} are chains of normal subgroups of finite index with trivial
intersection as in Question~1.1 of \cite{JaikinZapirain2019}; so, for finitely generated groups with
property (T) and the field $\F_p$, \cref{thm:rank} answers part (2) of that question and contradicts
part (2) of Conjecture~1.2 of \cite{JaikinZapirain2019} and part (2) of Conjecture~2 of
\cite{JaikinZapirainSouza2026}. The matrix and the two chains over the free group are those of the
note of Claude \cite[Theorem~1.2, p.~1]{Claude2026}; \cref{thm:rank} transports them into the group of
\cref{thm:embedding} without changing the normalised ranks (\cref{prop:induction}(d)). What is new in
\cref{thm:rank} is the ambient group with property (T) and the chains with $p$-power indices in it.

For every prime $p$ the first assertion of \cref{thm:rank} holds with $a=6p^{12}$ and
$b=12p^6(2p^3+1)$, and with $\nrk{c'_j}A\le b-6$ for every $j\in\N$.
% Lean: thm_rank_explicit, explicit_counterexample (P0021/Rank.lean)
It also holds with a group $G$ that contains a subgroup isomorphic to $(\Z/p)^n$ for every $n\in\N$:
in the proof of \cref{thm:embedding} for an infinite free group, the group $G$ is the augmentation kernel
$\Kp pP$ of \cref{def:aug-kernel} with $P$ infinite, and for distinct elements $g_1,\dots,g_n\ne1$ of a
group $P$ the elementary matrices (\cref{def:elementary}) $\xel01{\sum_iv_i(\dl{g_i}-\dl1)}$,
$v\in\F_p^n$, form a subgroup of $\Kp pP$ isomorphic to $(\Z/p)^n$.
Part~(3) of Conjecture~1.2 of \cite{JaikinZapirain2019} assumes a bound on the orders of the finite
subgroups of $G$.
% Lean: thm_rank_elementaryAbelian, augmentationKernel_elementaryAbelian, augmentationKernel_elementaryAbelian_of_infinite, rootElement, rootVector, augmentation_rootVector, rootVector_add, rootVector_zero, coeff_rootVector, rootHom, rootHom_injective, exists_kazhdan_embedding_augmentationKernel (P0021/Embedding.lean)

\subsection{Cayley graphs}\label{sec:intro-cayley}

\begin{theorem}\label{thm:cayley}
Let $p$ be a prime with $p\ne2$.
\begin{enumerate}[label=(\arabic*)]
\item There are a group $\Gamma$, a finite set $S\subseteq\Gamma$, sequences $(N_j)$ and $(N'_j)$ of
subgroups of $\Gamma$ and $L\in\R$ such that
\begin{enumerate}[label=(\alph*)]
\item $\Gamma$ has property (T);
\item $S$ generates $\Gamma$, $s^{-1}\in S$ for every $s\in S$, $1\notin S$, and $S$ is nonempty;
\item $(N_j)$ and $(N'_j)$ are residual chains of $\Gamma$;
\item $N_j\le N'_0$ for every $j$, and $\idx{N'_0}{N_j}$ and $\idx{N'_0}{N'_j}$ are powers of $p$ for
every $j$;
\item for every $j$, the maps $g\mapsto gN_j$ and $g\mapsto gN'_j$ are injective on $\{1\}\cup S$;
\item for every $k\in\N$ there is $j_0$ such that for every $j\ge j_0$ the maps $g\mapsto gN_j$ and
$g\mapsto gN'_j$ are injective on $\ball Sk$;
\item $\nark{\F_p}{N_j}S\to L$ as $j\to\infty$;
\item $\nark{\F_p}{N'_j}S\le L-1/\card S$ for every $j$.
\end{enumerate}
\item There are groups $G$ and $P$, natural numbers $\ell$, $m$, $r$, $a$ and $b$, a finite set
$S\subseteq G\times P$, residual chains $(d_j)$ and $(d'_j)$ of $G$, a matrix
$M\in M_{a\times b}(\ga{\F_p}{\Free r})$, a homomorphism $\iota\colon\Free r\to G$, a residual chain
$(c_j)$ of $\Free r$ and $L_1\in\R$ such that
\begin{enumerate}[label=(\alph*)]
\item $G$ is finitely generated, $G$ and $G\times P$ have property (T), and $\card P=2^{2\ell+1}$;
\item $S$ generates $G\times P$, $s^{-1}\in S$ for every $s\in S$, $1\notin S$, and $2^\ell\le\card S$;
\item $d_j\le d'_j$ for every $j$; the indices $\idx G{d_j}$ and $\idx G{d'_j}$ are powers of $p$, and
$\idx{G\times P}{d_j\times\{1\}}$ and $\idx{G\times P}{d'_j\times\{1\}}$ are of the form $p^t2^{2\ell+1}$
with $t\in\N$;
\item for every $j$, the quotient maps of $G\times P$ by $d_j\times\{1\}$ and by $d'_j\times\{1\}$ are
injective on $\{1\}\cup S$, and for every $k\in\N$ both are injective on $\ball Sk$ for all large $j$;
\item $\nark{\F_p}{d_j\times\{1\}}S\to\frac12+\frac m{2^\ell}$;
\item $\iota$ is injective, $(c_j)$ has $p$-power indices, $\iota^{-1}(d'_j)=c_j$ for every $j$,
$\nul M{c_j}\to L_1$ and $L_1\ge1$;
\item $\nark{\F_p}{d'_j\times\{1\}}S=\frac12+\frac m{2^\ell}-\frac{\nul M{c_j}}{2^\ell}$ and
$\nark{\F_p}{d'_j\times\{1\}}S\le\frac12+\frac m{2^\ell}-\frac1{2^\ell}$ for every $j$, and
$\nark{\F_p}{d'_j\times\{1\}}S\to\frac12+\frac m{2^\ell}-\frac{L_1}{2^\ell}$.
\end{enumerate}
\end{enumerate}
\end{theorem}
% Lean: thm_cayley (P0021/Theorems.lean), Statements.CayleyRankDependence (B0080/Statements/Main.lean), R0181 (B0080/Verify.lean), cayley_rank_dependence (B0080/Cayley/Main.lean), cor_cayley_second_limit (P0021/Cayley.lean)

Part (1) is the statement \texttt{R0181}; both parts are proved in \cref{sec:cayley}. The indices in
(1)(d) are relative indices in $N'_0$ (\cref{sec:conventions}); since the chains are descending,
$N'_j\le N'_0$ as well. The nonemptiness of $S$ makes the gap $1/\card S$ in (1)(h) positive, and every
group $\Gamma$ with a finite nonempty generating set $S$ and residual chains $(N_j)$ and $(N'_j)$ that
satisfy (1)(g) and (1)(h) is finitely generated and infinite, and $\idx\Gamma{N_j}\to\infty$ and
$\idx\Gamma{N'_j}\to\infty$; the indices of every residual chain of an infinite group tend to infinity.
% Lean: cor_cayley_infinite, cayley_witness_index (P0021/Cayley.lean), infinite_of_gap, eventually_eq_bot, tendsto_index_of_infinite (P0021/Chains.lean)
For every field $k$, group $\Gamma$, finite set $S\subseteq\Gamma$ and subgroup $N$ of finite index,
$\nark kNS=\nrk ND$ for the $1\times1$ matrix $D$ over $\ga k\Gamma$ with entry $\sum_{s\in S}\dl s$.
So \cref{thm:cayley}(1) gives, for every prime $p\ne2$, a group $\Gamma$ with property (T), a finite
nonempty generating set $S$, residual chains $(N_j)$ and $(N'_j)$ of $\Gamma$ and $L\in\R$ with
$\nrk{N_j}D\to L$ and $\nrk{N'_j}D\le L-1/\card S$ for every $j$, for $D$ over $\ga{\F_p}\Gamma$.
% Lean: normalizedAdjacencyRank_eq_normalizedRank (P0021/Cayley.lean), cor_cayley_matrix (P0021/Corollaries.lean)
For every prime $p$, group $\Gamma$, finite set $S\subseteq\Gamma$ and residual chains $(N_j)$ and
$(N'_j)$ of $\Gamma$ that satisfy (1)(d), the sequences $(\nark{\F_p}{N_j}S)_j$ and
$(\nark{\F_p}{N'_j}S)_j$ are nondecreasing and converge, since $\nark{\F_p}NS=1-\nul DN\le1$ for
normal $N$ of finite index (\cref{lem:rank-rules}(g)) and by \cref{lem:nullity-monotone}; if they
satisfy (1)(g) and (1)(h) as well, the limit of the second sequence is at most $L-1/\card S$.
% Lean: cayley_witness_monotone, normalizedAdjacencyRank_eq_one_sub, normalizedAdjacencyRank_le_one, normalizedAdjacencyRank_mono, relIndex_pow_of_le, chain_monotone, chain_converges (P0021/Cayley.lean)

We call a sequence $(K_j)$ of normal subgroups of finite index of $\Gamma$ \emph{locally convergent
with respect to $S$} if for every $r\in\N$ the map $g\mapsto gK_j$ is injective on $\ball Sr$ for all
large $j$; clause (1)(f) says this of both chains. In the Cayley graph of $\Gamma/K$ with respect to
$S$ (\cref{def:cayley-adjacency}) the edges go from $y$ to $s\cdot y$, $s\in S$. Let $K$ be a normal
subgroup of $\Gamma$ such that $g\mapsto gK$ is injective on $\ball S{2r+1}$. Then for every
$a\in\Gamma$ the map $g\mapsto gaK$ is injective on $\ball Sr$, its image is the set of the elements
$s_1\cdots s_l\cdot aK$ with $l\le r$ and $s_1,\dots,s_l\in S$, and for $g,h\in\ball Sr$ and $s\in S$
one has $haK=s\cdot gaK$ if and only if $h=sg$. For a locally convergent sequence, and in particular
for every residual chain, and every $r$, these three assertions hold for $K=K_j$, every vertex
$aK_j$ and all large $j$.
% Lean: ball_isomorphic, eventually_ball_isomorphic, eventually_ball_isomorphic_of_residualChain (P0021/Corollaries.lean), IsResidualChain.eventually_injOn, wordBall_finite (B0080/Chains/Basic.lean)
For symmetric $S$ they say that $g\mapsto gaK_j$ is an isomorphism of rooted, edge-labelled induced
balls of radius $r$ from the Cayley graph of $\Gamma$ at $1$ onto the Cayley graph of $\Gamma/K_j$ at
$aK_j$; for general $S$ they concern directed forward balls. We read local convergence as the local
convergence of these Cayley graphs to the Cayley graph of $\Gamma$.

Interleaving the two chains of \cref{thm:cayley}(1) gives a locally convergent sequence along which
the normalised adjacency ranks do not converge, and property (T) gives the finite quotients a uniform
inequality of Poincaré type.

\begin{corollary}\label{cor:alternating}\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item Let $p$ be a prime with $p\ne2$. There are a group $\Gamma$ with property (T), a finite nonempty
set $S\subseteq\Gamma$ that generates $\Gamma$ with $s^{-1}\in S$ for every $s\in S$ and $1\notin S$, a
sequence $(K_j)_{j\in\N}$ of normal subgroups of finite index of $\Gamma$ with $\bigcap_jK_j=\{1\}$, and
$L\in\R$ such that
\begin{enumerate}[label=(\alph*)]
\item $K_j\le K_1$ and $\idx{K_1}{K_j}$ is a power of $p$ for every $j$;
\item for every $j$, the map $g\mapsto gK_j$ is injective on $\{1\}\cup S$;
\item for every $r\in\N$ there is $j_0$ such that $g\mapsto gK_j$ is injective on $\ball Sr$ for every
$j\ge j_0$;
\item $\nark{\F_p}{K_{2j}}S\to L$, and $\nark{\F_p}{K_{2j+1}}S\le L-1/\card S$ for every $j$;
\item the sequence $(\nark{\F_p}{K_j}S)_j$ does not converge.
\end{enumerate}
\item Let $\Gamma$ be a group with property (T) and $S\subseteq\Gamma$ a finite set that generates
$\Gamma$. There is a real $\varepsilon>0$ such that for every subgroup $N$ of finite index of $\Gamma$
and every function $f\colon\Gamma/N\to\C$ with $\sum_{x\in\Gamma/N}f(x)=0$ and $f\ne0$ there is
$s\in S$ with
\[
\varepsilon^2\sum_{x\in\Gamma/N}\abs{f(x)}^2\le\sum_{x\in\Gamma/N}\abs{f(s^{-1}x)-f(x)}^2.
\]
\item Let $\Gamma$ be a group with property (T) and $S\subseteq\Gamma$ a finite set that generates
$\Gamma$ with $s^{-1}\in S$ for every $s\in S$. There is a real $\varepsilon>0$ such that for every
subgroup $N$ of finite index of $\Gamma$ and every function $f\colon\Gamma/N\to\C$ with
$\sum_{x\in\Gamma/N}f(x)=0$, with $A=\Adj NS$ over $\C$ and $(Af)(x)=\sum_{y\in\Gamma/N}A(x,y)f(y)$,
\[
\frac{\varepsilon^2}2\sum_{x}\abs{f(x)}^2\le\frac12\sum_{s\in S}\sum_{x}\abs{f(s^{-1}x)-f(x)}^2
=\sum_{x}\overline{f(x)}\bigl(\card S\,f(x)-(Af)(x)\bigr),
\]
all sums over $x$ being over $\Gamma/N$.
\end{enumerate}
\end{corollary}
% Lean: cor_alternating, alternate, alternate_even, alternate_odd, alternate_cases (P0021/Cayley.lean), thm_cayley (P0021/Theorems.lean), cor_expander, permAction, permAction_apply, permAction_mul, permAction_one, permAction_add, permAction_smul, norm_permAction, sum_permAction, permRepresentation, meanZero, mem_meanZero, meanZeroAction, meanZeroRepresentation, meanZeroRepresentation_apply, norm_meanZero, norm_meanZeroRepresentation_sub, eq_zero_of_invariant, moved_le_of_closure, exists_moved_of_noInvariant, exists_moved_of_meanZero, cor_expander_quadratic, quadratic_identity, cayleyAdjacency_mulVec, correlation, conj_correlation, sum_correlation_inv, sum_norm_sub_sq (P0021/Expander.lean)

\begin{proof}
(1) Take $\Gamma$, $S$, $(N_j)$, $(N'_j)$ and $L$ as in \cref{thm:cayley}(1), and put $K_{2j}=N_j$ and
$K_{2j+1}=N'_j$. Every $K_j$ is normal of finite index, and $\bigcap_jK_j\le\bigcap_jN_j=\{1\}$. Since
$K_1=N'_0$, (a) is \cref{thm:cayley}(1)(d) together with $N'_j\le N'_0$; (b) is
\cref{thm:cayley}(1)(e); for (c), if $j_0$ is as in \cref{thm:cayley}(1)(f), then every $j\ge2j_0$ has $\lfloor j/2\rfloor\ge j_0$;
(d) is \cref{thm:cayley}(1)(g),(h). If the sequence converged to some $L'$, its even terms would give
$L'=L$ and its odd terms $L'\le L-1/\card S<L$.

(2) Let $Q\subseteq\Gamma$ be a finite set and $\kappa>0$ a real number as in \cref{def:property-t} for $\Gamma$. Since the displacement
$\nrm{\pi(g)v-v}$ under an isometric linear action is subadditive in $g$ and invariant under
$g\mapsto g^{-1}$, there is $M\ge1$ with $\nrm{\pi(q)v-v}\le M\sum_{s\in S}\nrm{\pi(s)v-v}$ for all
$q\in Q$ and all such actions; put $\varepsilon=\kappa/(M(\card S+1))$. The functions on $\Gamma/N$
with sum $0$ form a finite dimensional unitary representation of $\Gamma$ under
$(g\cdot f)(x)=f(g^{-1}x)$ with no nonzero invariant vector, as $\Gamma$ acts transitively on
$\Gamma/N$; so some $q\in Q$ has $\kappa\nrm f\le\nrm{q\cdot f-f}\le M\sum_{s\in S}\nrm{s\cdot f-f}$.
As $\kappa\nrm f>0$, the sum is positive, so $S$ is nonempty; for $s\in S$ with $\nrm{s\cdot f-f}$
largest this gives $\varepsilon\nrm f\le\nrm{s\cdot f-f}$, and
squaring gives the inequality.

(3) Here $(Af)(x)=\sum_{s\in S}f(s^{-1}x)$. Expanding $\abs{f(s^{-1}x)-f(x)}^2$, and using that
$x\mapsto s^{-1}x$ permutes $\Gamma/N$ and $s\mapsto s^{-1}$ permutes $S$, gives the equality. Take
$\varepsilon$ as in (2); for $f\ne0$ the inequality follows from (2), as all summands are nonnegative,
and for $f=0$ both sides vanish.
\end{proof}

In the reading of local convergence fixed above, \cref{cor:alternating}(1) answers Abért's
Question~12 and the conjecture of Abért and Szegedy as stated by Mészáros in the negative for every
odd prime $p$, with the Cayley graphs, without labels, of finite quotients of one group with
property (T) with respect to one generating set; the sequence $(K_j)$ need not be descending.

Along both chains of \cref{thm:rank} and along both chains of \cref{thm:cayley}(2) the normalised
ranks converge. Convergence along a single residual chain in groups with property (T) is the first
question of \cref{sec:open}.
% Lean: thm_rank (P0021/Theorems.lean), cor_cayley_second_limit (P0021/Cayley.lean)

The proof of \cref{thm:cayley} encodes the matrix of \cref{thm:lueck} into the generating set of a
product of a Kazhdan group with a finite $2$-group. The encoding holds for every matrix over the
group algebra of a free group of positive rank embedded in a finitely generated group.

\begin{theorem}\label{cor:encoding}
Let $p$ be a prime with $p\ne2$, let $r,a,b\in\N$, $M\in M_{a\times b}(\ga{\F_p}{\Free{r+1}})$, $G$ a
finitely generated group and $\iota\colon\Free{r+1}\to G$ an injective homomorphism. There are a group
$P$, natural numbers $\ell$ and $e$ and a finite set $S\subseteq G\times P$ such that
$\card P=2^{2\ell+1}$, $S$ generates $G\times P$, $s^{-1}\in S$ for every $s\in S$, $1\notin S$,
$2^\ell\le\card S$, and for every normal subgroup $H$ of $G$ such that $\idx GH$ is a power of $p$,
\[
\nark{\F_p}{H\times\{1\}}S=\frac12+\frac{\nrk H{\push\iota M}+e}{2^\ell}.
\]
\end{theorem}
% Lean: cor_encoding (P0021/Cayley.lean), exists_monomialDecomposition, closure_cayleyGeneratingSet, inv_mem_cayleyGeneratingSet, one_notMem_cayleyGeneratingSet, card_le_card_cayleyGeneratingSet (B0080/Cayley/GeneratingSet.lean), normalizedAdjacencyRank_cayleyGeneratingSet (B0080/Cayley/Rank.lean), normalizedRank_ker (B0080/Rank/Quotient.lean), entryMatrix_mapDomain (B0080/Cayley/Main.lean), exists_symmetric_generators (B0080/Chains/Basic.lean), HeisenbergGroup.card_eq (B0080/Heisenberg/Group.lean)

\Cref{cor:encoding} is proved in \cref{sec:adjacency}; the group $P$ is the Heisenberg group over
$\F_2$ of \cref{def:heisenberg}.

The results of other authors that enter the proofs are statements of the Lean libraries of other
authors whose files batch \texttt{B0080} of \cite{clarelab2026math} ships,
namely property (T) of $\EL nA$, $n\ge3$, for finitely generated rings $A$ of prime characteristic
(\cref{thm:ejz}), the case of prime characteristic of the theorem of Ershov and Jaikin-Zapirain
\cite{ErshovJaikinZapirain2010}, from the library \texttt{GroupApproximation} of the repository
\cite{GroupApproximation2026} as distributed in \cite{Burton2026}, and the counterexample over a free
group (\cref{thm:lueck}) of the note of Claude \cite{Claude2026}, from its library \texttt{Lueck}, with
the monotonicity of normalised nullities (\cref{lem:nullity-monotone}), all stated in
\cref{sec:external}; and the ranks of block and block diagonal matrices from the library
\texttt{Shared} of the repository \texttt{anthropics/crypto-notes}
(\texttt{Matrix.rank\_fromBlocks\_zero\_zero}, \texttt{Matrix.rank\_blockDiagonal},
\texttt{Shared/LinearAlgebra/RankBlocks.lean}).

\subsection{Outline of the proofs}\label{sec:intro-outline}

\Cref{sec:defs} fixes the conventions and the definitions and states the results of the shipped
libraries. \Cref{sec:kazhdan-embedding} proves \cref{thm:embedding}, with two ideas. First
(\cref{sec:wreath}), the power functions $x_s=(t\mapsto s^t,0)$ in the unrestricted wreath product
$F\wr\Z$ satisfy $\comm{x_s}{\sigma}=\const(s)$ for the shift $\sigma$, so that $F$ lies in the
commutator subgroup of the finitely generated group $\Wre S$ they generate with $\sigma$, while the
reductions of periodic functions extend every residual chain of $F$ with $p$-power indices to $\Wre S$
(\cref{prop:wreath-chain}(d)); with the diagonal matrices of \cref{sec:elementary}, $F$ then embeds in
$\EL3{\F_p[\Wre S]}$, which has the real property (T) of \cref{def:kazhdan-pair} by \cref{thm:ejz}. Second (\cref{sec:embedding}), $G$ is
the augmentation kernel $\Kp p{\Wre S}$ (\cref{def:aug-kernel}): over a finite $p$-group a matrix
congruent to the identity modulo the augmentation ideal has order a power of $p$
(\cref{sec:unipotent}), so the congruence kernels in $\Kp p{\Wre S}$ modulo a chain with $p$-power
indices have $p$-power indices and give the chains (\cref{prop:kernel-chain}), and the real property (T) passes
to this subgroup of finite index (\cref{sec:kazhdan}). \Cref{sec:ranks} shows that normalised ranks are invariant
under induction from a subgroup (\cref{prop:induction}) and deduces \cref{thm:rank}.
\Cref{sec:encoding} proves \cref{cor:encoding}, with a third idea: over a field of odd characteristic
the regular representation of the finite Heisenberg group splits into the components of its two
central characters (\cref{sec:heisenberg}); the matrix, written as a sum of signed monomials and
linearised (\cref{sec:monomials}), is carried by the generating set (\cref{sec:generators}) into the
component of the nontrivial central character, while the generators that make the Cayley graph
connected contribute a component of full rank for the trivial one (\cref{prop:adjacency-rank}).
\Cref{sec:cayley} proves \cref{thm:cayley}.

\paragraph{Formal verification.}
All numbered statements of the paper are formalised in Lean~4 with Mathlib, and \cref{app:lean}
identifies their formal statements and proofs. \Cref{thm:embedding}, the first assertion of
\cref{thm:rank} and \cref{thm:cayley}(1) are the results \texttt{R0179}, \texttt{R0180} and
\texttt{R0181}, with statements \texttt{Statements.KazhdanEmbedding},
\texttt{Statements.RankDependsOnChain} and \texttt{Statements.CayleyRankDependence}, of batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0080}{\texttt{B0080}} of the repository
\cite{clarelab2026math}, published by the author, at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}. The batch ships the
parts of the libraries \texttt{GroupApproximation}, \texttt{Shared} and \texttt{Lueck} of other authors
that it imports, with the changes recorded in its \texttt{NOTICE} file. The Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0021/lean}{\texttt{papers/P0021/lean}} of the
repository of this paper \cite{li2026math} imports the batch, restates these theorems from it and
\cref{thm:lueck} from the library \texttt{Lueck}, and proves the further statements whose rows in
\cref{app:lean} name its files.

\section{Background}\label{sec:defs}

This section fixes the conventions of the paper and defines the objects in the statements of
\cref{thm:embedding,thm:rank,thm:cayley}, together with the real property (T), the normalised nullity
and the elementary groups, which recur in the proofs; further definitions are made where they are first used.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$. A natural
number $m$ is a \emph{power of $p$} if $m=p^e$ for some $e\in\N$; thus $1$ is a power of every $p$.
For $N\in\N$ we write $\Z/N$ for the ring of integers modulo $N$, and for a prime $p$ we write
$\F_p=\Z/p$. The cardinality of a finite set $X$ is $\card X$. The value of an index, a rank or a
nullity that is infinite, the value of a quotient by $0$, and the universe of sets in which groups
and Hilbert spaces are taken are those of the formal statements; they are fixed in the preamble of
\cref{app:lean}, and every statement of the paper is meant with them.

Let $G$ be a group. The \emph{commutator} of $a,b\in G$ is $\comm ab=aba^{-1}b^{-1}$, and
$\comm GG$ is the subgroup generated by all commutators. For a subgroup $N\le G$ we write $G/N$ for
the set of left cosets $gN$, on which $G$ acts by $g\cdot(hN)=(gh)N$; if $N$ is normal, $G/N$ is the
quotient group. The \emph{index} $\idx GN$ is the number of left cosets of $N$. For subgroups
$H,K\le G$, the \emph{relative index} $\idx KH$ is the index of $H\cap K$ in $K$; if $H\le K$, it is
the index of $H$ in $K$. The subgroup
generated by $H$ and $K$ is $H\vee K$. For $r\in\N$, $\Free r$ is
the free group on the set $\nset r$. A \emph{finite $p$-group} is a finite group whose order is a
power of $p$.

Rings are associative and have a unit $1$; ring homomorphisms preserve $1$, and subrings contain $1$. For $p\in\N$, a ring $A$ has \emph{characteristic $p$} if for every $m\in\N$, $m\cdot1=0$ in $A$ if and only if $p$ divides $m$.

Let $R$ be a ring. For sets $I$ and $J$, an $I\times J$ \emph{matrix} over $R$ is a function
$I\times J\to R$, and $M_{I\times J}(R)$ is the set of these; we write $M_{a\times b}(R)$ for
$M_{\nset a\times\nset b}(R)$ and $M_I(R)=M_{I\times I}(R)$. Products of matrices are formed when
the summation index set is finite. For $a\in I$, $b\in J$ and $c\in R$, $\Eu abc$ is the matrix with
entry $c$ at $(a,b)$ and $0$ elsewhere. The transpose of $X$ is $\tp X$. The group of units of $R$ is
$\Unit R$, and for a finite set $\Omega$ we write $\GL\Omega R=\Unit{M_\Omega(R)}$ and, for a function
$d\colon\Omega\to R$, $\diag(d)$ for the diagonal matrix with entries $d$. For matrices $A$, $B$, $C$,
$D$ over $R$ indexed by $I\times J$, $I\times J'$, $I'\times J$ and $I'\times J'$,
$\begin{psmallmatrix}A&B\\C&D\end{psmallmatrix}$ is the matrix indexed by
$(I\sqcup I')\times(J\sqcup J')$ with these four blocks. For a set $\Omega$ and matrices
$A_\kappa\in M_{I\times J}(R)$, $\kappa\in\Omega$, the block diagonal matrix
$\diag(A_\kappa)_{\kappa\in\Omega}$ is indexed by $(I\times\Omega)\times(J\times\Omega)$; its entry at
$((i,\kappa),(j,\kappa'))$ is $A_\kappa(i,j)$ if $\kappa=\kappa'$ and $0$ otherwise. For a finite set
$E$, sets $I$ and $J$ and maps $\erow\colon E\to I$, $\ecol\colon E\to J$ and $c\colon E\to R$, the
\emph{entry matrix} is $\ent(\erow,\ecol,c)=\sum_{e\in E}\Eu{\erow(e)}{\ecol(e)}{c(e)}\in M_{I\times J}(R)$
(entryMatrix, B0080/Cayley/Matrix.lean). Matrices $X\in M_{I\times J}(k)$ over a
field $k$ have a \emph{rank} $\rk X$: the dimension over $k$ of the $k$-linear span of the columns of
$X$ in the space $k^I$ of functions $I\to k$. For finite $I$ and $J$ this is the usual rank.

Let $k$ be a commutative ring and $G$ a group. The \emph{group algebra} $\ga kG$ is the set of
functions $a\colon G\to k$ with finite support $\supp a=\{g : a(g)\ne0\}$; we call $a(g)$ the
coefficient of $a$ at $g$. Addition is pointwise, and the product is
$(ab)(g)=\sum_{hh'=g}a(h)b(h')$. For $g\in G$ and $c\in k$ we write $c\dl g$ for the element with
coefficient $c$ at $g$ and $0$ elsewhere, and $\dl g=1\dl g$; the unit of $\ga kG$ is $\dl1$. For a
map $\varphi\colon G\to H$ into a group $H$, $\push\varphi\colon\ga kG\to\ga kH$ is defined by
$(\push\varphi a)(h)=\sum_{g\in G,\ \varphi(g)=h}a(g)$. For a matrix $A$ over $\ga kG$, $\push\varphi A$ is the
matrix with entries $\push\varphi(A_{ij})$.

\subsection{Property (T)}\label{sec:defs-t}

For a complex Hilbert space $H$, $\Uni H$ is the group of $\C$-linear isometric bijections of $H$;
for a real Hilbert space $E$, $\Ort E$ is the group of $\R$-linear isometric bijections of $E$.
Homomorphisms into these groups are not required to satisfy any continuity condition.

\begin{definition}\label{def:property-t}
A group $G$ has \emph{property (T)} if there are a finite set $Q\subseteq G$ and a real number
$\kappa>0$ such that for every complex Hilbert space $H$, every homomorphism $\pi\colon G\to\Uni H$
and every $\xi\in H$ with $\nrm\xi=1$ the following holds: if $\nrm{\pi(q)\xi-\xi}<\kappa$ for all
$q\in Q$, then there is $\eta\in H$ with $\eta\ne0$ and $\pi(g)\eta=\eta$ for all $g\in G$.
\end{definition}
% Lean: HasPropertyT (B0080/Statements/Main.lean)

If a finite set $Q\subseteq G$ and a real number $\kappa>0$ satisfy the condition of
\cref{def:property-t}, then $Q$ generates $G$. Otherwise let $K\ne G$ be the subgroup generated by $Q$: if
$\idx GK$ is infinite, the action of $G$ on $\ell^2(G/K)$ by translation, and if it is finite, the action on
the functions on $G/K$ with sum $0$, has no nonzero invariant vector, while $\dl K$, respectively
$\dl K-1/\idx GK$, is a nonzero vector fixed by $Q$; this contradicts \cref{def:property-t}.
% Lean: closure_eq_top_of_kazhdan, closure_eq_top_of_hasPropertyT, false_of_fixed, lpRepresentation, lp_eq_zero_of_invariant (P0021/Generation.lean), meanZeroRepresentation, eq_zero_of_invariant, exists_moved_of_noInvariant (P0021/Expander.lean)

\begin{definition}\label{def:kazhdan-pair}
Let $G$ be a group.
\begin{enumerate}[label=(\alph*)]
\item A homomorphism $\rho\colon G\to\Ort E$ into the orthogonal group of a real Hilbert space $E$
has \emph{no nonzero invariant vectors} if every $y\in E$ with $\rho(g)y=y$ for all $g\in G$ is $0$.
\item A pair $(Q,\varepsilon)$ of a finite set $Q\subseteq G$ and a real number $\varepsilon$ is a
\emph{Kazhdan pair} for $G$ if $\varepsilon>0$ and for every real Hilbert space $E$, every
homomorphism $\rho\colon G\to\Ort E$ and every $x\in E$ with $\nrm x=1$ the following holds: if
$\nrm{\rho(q)x-x}<\varepsilon$ for all $q\in Q$, then there is $y\in E$ with $y\ne0$ and
$\rho(g)y=y$ for all $g\in G$.
\item $G$ has the \emph{real property (T)} if it has a Kazhdan pair.
\end{enumerate}
\end{definition}
% Lean: GroupApproximation.IsKazhdanPair, GroupApproximation.HasKazhdanPropertyT, GroupApproximation.IsKazhdanPair.HasNoInvariantVectors (GroupApproximation/Kazhdan/Kazhdan.lean)

\Cref{lem:real-complex} shows that the real property (T) implies property (T).

\subsection{Residual chains}\label{sec:defs-chains}\label{sec:chains}

\begin{definition}\label{def:residual-chain}
Let $G$ be a group. A sequence $(c_j)_{j\in\N}$ of subgroups of $G$ is a \emph{residual chain} of
$G$ if every $c_j$ is normal in $G$, every $c_j$ has finite index in $G$, $c_j\le c_i$ whenever
$i\le j$, and $\bigcap_{j\in\N}c_j=\{1\}$.
\end{definition}
% Lean: IsResidualChain (B0080/Statements/Main.lean)

A residual chain has \emph{$p$-power indices} if
$\idx G{c_j}$ is a power of $p$ for every $j$.

\subsection{Normalised ranks and Cayley graphs}\label{sec:defs-ranks}

\begin{definition}\label{def:normalised-rank}
Let $k$ be a commutative ring, $G$ a group, $I$ and $J$ sets, $A\in M_{I\times J}(\ga kG)$ and
$N\le G$ a subgroup.
\begin{enumerate}[label=(\alph*)]
\item The \emph{permutation image} of $A$ at $N$ is the matrix
$\pim AN\in M_{(I\times G/N)\times(J\times G/N)}(k)$ with entries
\[
\pim AN\bigl((i,x),(j,y)\bigr)=\sum_{g\in\supp A_{ij},\ g\cdot y=x}A_{ij}(g)
\qquad(i\in I,\ j\in J,\ x,y\in G/N).
\]
\item If $k$ is a field, the \emph{normalised rank} of $A$ at $N$ is the real number
\[
\nrk NA=\frac{\rk\pim AN}{\idx GN}.
\]
\end{enumerate}
\end{definition}
% Lean: permutationImage, normalizedRank (B0080/Statements/Main.lean)

\begin{definition}\label{def:cayley-adjacency}
Let $k$ be a commutative ring, $\Gamma$ a group, $N\le\Gamma$ a subgroup and $S\subseteq\Gamma$ a
finite set.
\begin{enumerate}[label=(\alph*)]
\item The \emph{adjacency matrix} $\Adj NS\in M_{\Gamma/N}(k)$ has entries
\[
\Adj NS(x,y)=\card{\{s\in S : s\cdot y=x\}}\cdot1_k\qquad(x,y\in\Gamma/N).
\]
\item If $k$ is a field, the \emph{normalised adjacency rank} is the real number
\[
\nark kNS=\frac{\rk\Adj NS}{\idx\Gamma N}.
\]
\end{enumerate}
\end{definition}
% Lean: cayleyAdjacency, normalizedAdjacencyRank (B0080/Statements/Main.lean)

The matrix $\Adj NS$ is the adjacency matrix of the graph on $\Gamma/N$ with an edge from $y$ to
$s\cdot y$ for every $y\in\Gamma/N$ and $s\in S$, edges counted with multiplicity. If $N$ is normal,
we call this graph the \emph{Cayley graph} of $\Gamma/N$ with respect to $S$ and $\Adj NS$ its
adjacency matrix.

\begin{definition}\label{def:word-ball}
Let $\Gamma$ be a group, $S\subseteq\Gamma$ a finite set and $r\in\N$. The set $\ball Sr$ consists
of all products $s_1s_2\cdots s_l$ with $l\le r$ and $s_1,\dots,s_l\in S$, the empty product
being $1$.
\end{definition}
% Lean: wordBall (B0080/Statements/Main.lean)

If $S$ is a symmetric generating set of $\Gamma$, that is, $S$ generates $\Gamma$ and $s^{-1}\in S$
for every $s\in S$, we call $\ball Sr$ the \emph{ball of radius $r$ of the word metric of $S$}.

\subsection{The normalised nullity}\label{sec:defs-nullity}

\begin{definition}\label{def:nullity}
Let $k$ be a field, $\Gamma$ a group, $I$ a set, $J$ a finite set,
$M\in M_{I\times J}(\ga k\Gamma)$ and $N$ a normal subgroup of $\Gamma$. For $\gamma\in\Gamma$ and
$x\in\Gamma/N$ we write $x\gamma$ for the product of $x$ and $\gamma N$ in $\Gamma/N$.
\begin{enumerate}[label=(\alph*)]
\item The \emph{induced map} $\indm MN$ is the $k$-linear map from the space of functions
$J\times\Gamma/N\to k$ to the space of functions $I\times\Gamma/N\to k$ given by
\[
(\indm MNf)(i,x)=\sum_{j\in J}\ \sum_{\gamma\in\supp M_{ij}}M_{ij}(\gamma)\,f(j,x\gamma).
\]
\item The \emph{nullity} of $M$ at $N$ is the dimension of the kernel of $\indm MN$; the
\emph{normalised nullity} is the real number
$\nul MN=(\text{nullity of $M$ at $N$})/\idx\Gamma N$.
\item The matrix $\matat MN\in M_{(I\times\Gamma/N)\times(J\times\Gamma/N)}(k)$ has entries
\[
\matat MN\bigl((i,x),(j,y)\bigr)=\sum_{\gamma\in\supp M_{ij},\ x\gamma=y}M_{ij}(\gamma).
\]
\end{enumerate}
\end{definition}
% Lean: Lueck.inducedMap, Lueck.nullity, Lueck.normalizedNullity (Lueck/Definitions/Approximation.lean), Lueck.matrixAt, Lueck.pair (Lueck/Nullity/Basic.lean)

\subsection{Elementary groups}\label{sec:defs-elementary}

\begin{definition}\label{def:elementary}
Let $R$ be a ring, not necessarily commutative, and $\Omega$ a finite set. For $i,j\in\Omega$ with
$i\ne j$ and $a\in R$, the \emph{elementary matrix} $\xel ija\in\GL\Omega R$ is the unit $1+\Eu ija$,
whose inverse is $1-\Eu ija$. The \emph{elementary group} $\EL\Omega R$ is the subgroup of
$\GL\Omega R$ generated by all $\xel ija$ with $i\ne j$ and $a\in R$. For $n\in\N$ we write $\EL nR$ for $\EL{\nset n}R$.
\end{definition}
% Lean: GroupApproximation.elementaryUnit, GroupApproximation.elementaryGroup (GroupApproximation/Leavitt/ElementaryGroup.lean)

\subsection{Results of the shipped libraries}\label{sec:external}

This section states the results of other authors on which the proofs of
\cref{thm:embedding,thm:rank,thm:cayley} rest. Batch \texttt{B0080} of \cite{clarelab2026math} ships in
its directory \path{batches/B0080/vendor} the files of three Lean libraries of other authors that its
modules import, with the changes recorded in its file \path{batches/B0080/NOTICE}, which states that
none of them changes a statement: the library \texttt{GroupApproximation} of the repository
\texttt{SauersML/group-approximation} at commit \texttt{b4cbab68}, as distributed in the directory
\texttt{lean} of the repository \texttt{peterburton1728/hyperlinear-not-sofic} at commit
\texttt{5aab8250}, and the libraries \texttt{Shared} and \texttt{Lueck} of the repository
\texttt{anthropics/crypto-notes} at commit \texttt{a9d52cd5}, the library \texttt{Lueck} being the
formalisation of note~000195 of that repository, ``Lück Approximation Fails in Positive
Characteristic'', by Claude. Every statement of this section is a statement of these libraries,
credited to their authors; none of them is claimed as a result of this paper.

Two inputs are available as proved theorems in these libraries. The first, \cref{thm:ejz}(a), is a
formalisation of the case of prime characteristic of the theorem of Ershov and Jaikin-Zapirain
\cite[Theorem~1.1]{ErshovJaikinZapirain2010}, which states that $\EL nR$ has property (T) for every
finitely generated associative ring $R$ with $1$ and every $n\ge3$. The second, \cref{thm:lueck},
formalises the construction of note~000195 \cite[Theorem~1.2, p.~1]{Claude2026}, including the lower
bound $1$ for every term of the first chain, which is used below.

\Cref{thm:ejz} gives the finitely generated group with property (T) of \cref{sec:embedding}, and
\cref{lem:nullity-monotone,thm:lueck} enter \cref{sec:ranks,sec:cayley}.

\subsubsection{Property (T) of elementary groups}\label{sec:external-ejz}

A ring $A$ is \emph{finitely generated} if there is a finite set $s\subseteq A$ such that the smallest
subring of $A$ containing $s$ is $A$. For a ring homomorphism $f\colon R\to S$ and a finite set
$\Omega$, we write $\push f\colon\GL\Omega R\to\GL\Omega S$ for the homomorphism that applies $f$ to
every entry.

\begin{theorem}\label{thm:ejz}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be a prime, let $A$ be a ring, not necessarily commutative, of characteristic $p$ that is
finitely generated, and let $n\in\N$ with $n\ge3$. Then $\EL nA$ has the real property (T) of
\cref{def:kazhdan-pair}.
\item Let $k$ be a finite field, $R$ a $k$-algebra of finite type, not necessarily commutative, and
$n\in\N$ with $n>2$. Then $\EL nR$ is finitely generated.
\item Let $R$ and $S$ be rings, not necessarily commutative. For every finite set $\Omega$ and every
ring homomorphism $f\colon R\to S$, $\push f$ maps $\EL\Omega R$ into $\EL\Omega S$; thus $\push f$
restricts to a homomorphism $\EL\Omega R\to\EL\Omega S$, given on every $g\in\EL\Omega R$ by applying
$f$ to the entries of $g$.
\item For every $N\in\N$ and every $\Z/N$-algebra $A$, not necessarily commutative, $A$ is finitely
generated if and only if $A$ is a $\Z/N$-algebra of finite type.
\end{enumerate}
\end{theorem}
% Lean: GroupApproximation.primeCharFinitelyGeneratedRingElementary_hasKazhdanPropertyT, GroupApproximation.isFinitelyGeneratedRing_iff_finiteType_zmod, GroupApproximation.IsFinitelyGeneratedRing (GroupApproximation/PropertyT/FinitelyGeneratedRing.lean), GroupApproximation.primeCharGeneralRankElementary_hasKazhdanPropertyT (GroupApproximation/Steinberg/GeneralRankFiniteFieldPropertyT.lean), GroupApproximation.elementaryGroup_finitelyGenerated_finiteField, GroupApproximation.elementaryUnit_mul, GroupApproximation.elementaryUnit_commutator, GroupApproximation.finiteElementaryGenerators, GroupApproximation.mem_finiteElementaryGenerators, GroupApproximation.elementaryCoefficientSubalgebraOver, GroupApproximation.elementaryMatrixUnitMap, GroupApproximation.elementaryMatrixUnitMap_elementaryUnit, GroupApproximation.elementaryGroup_map_le, GroupApproximation.elementaryGroupMap, GroupApproximation.elementaryGroupMap_apply, GroupApproximation.elementaryUnit_mem (GroupApproximation/Leavitt/ElementaryGroup.lean)

Parts (b), (c) and (d) are standard. For (b), let $H$ be the subgroup generated by the $\xel ijc$ with
$i\ne j$ and $c$ in $\{1\}$, in a finite set of generators of the $k$-algebra $R$ or in the image of
$k$. The identities $\xel ija\,\xel ijb=\xel ij{a+b}$ and $\comm{\xel ija}{\xel jlb}=\xel il{ab}$ for
pairwise distinct $i,j,l$ show, as $n>2$, that the $a\in R$ with $\xel ija\in H$ for all $i\ne j$ form
a $k$-subalgebra of $R$ that contains the generators, hence all of $R$; so $\EL nR=H$. Part (c) holds because $\push f(\xel ija)=\xel ij{f(a)}$, and
(d) because the image of $\Z/N$ in $A$ lies in every subring of $A$.

\subsubsection{Lück's normalised nullity}\label{sec:external-lueck}

\begin{lemma}\label{lem:nullity-monotone}
Let $p$ be a prime, $k$ a field of characteristic $p$, $\Gamma$ a group, $I$ a set, $J$ a finite set,
$M\in M_{I\times J}(\ga k\Gamma)$, and let $N'\le N$ be normal subgroups of $\Gamma$ such that $N'$ has
finite index in $\Gamma$ and $\idx N{N'}$ is a power of $p$. Then $\nul M{N'}\le\nul MN$.
\end{lemma}
% Lean: Lueck.normalizedNullity_le, Lueck.nullity_le_relIndex_mul, Lueck.translate (Lueck/Nullity/Monotone.lean), Lueck.finrank_le_card_mul_finrank_invariants, Lueck.exists_fixed_ne_zero (Lueck/Background/PGroups.lean)

Bergeron, Linnell, Lück and Sauer state the corresponding inequality for the coinvariants of a module
under a normal subgroup of $p$-power index
\cite[Lemma~4.1, pp.~9--10 of arXiv~v3]{BergeronLinnellLueckSauer2014}.

\begin{proof}
Write $\nu'$ and $\nu$ for the nullities of $M$ at $N'$ and $N$, and $K'$ for the kernel of
$\indm M{N'}$, a finite dimensional space. The equations of \cref{def:nullity}(a) that define $K'$ are
invariant under left translation of $x$, so $\Gamma/N'$ acts linearly on $K'$ by
$(t\cdot f)(j,x)=f(j,t^{-1}x)$. Let $P\le\Gamma/N'$ be the image of $N$, a group of order $\idx N{N'}$,
a power of $p$. A $P$-invariant element of $K'$ is constant on the fibres of $\Gamma/N'\to\Gamma/N$, so
it defines an element of the kernel of $\indm MN$, and distinct invariant elements define distinct
elements; hence the space $K'^P$ of invariants has dimension at most $\nu$.

Choose a linear projection $\varpi$ of $K'$ onto $K'^P$. The linear map
$f\mapsto(\varpi(t\cdot f))_{t\in P}$ from $K'$ to the functions $P\to K'^P$ is injective: if $f\ne0$
lies in its kernel, so does $t\cdot f$ for every $t\in P$, since the components of the image of
$t\cdot f$ are those of the image of $f$ permuted, and hence so does every element of the set $B$ of
$\F_p$-linear combinations of the $t\cdot f$. The set $B$ is finite, $P$-invariant and of cardinality
divisible by $p$, so the number of fixed points of the $p$-group $P$ on $B$, which is congruent to
$\card B$ modulo $p$, is divisible by $p$; as $0$ is one of them, $B$ contains a nonzero fixed vector
$w$. Then $\varpi(w)=w\ne0$, although $w$ lies in the kernel. Hence
$\dim K'\le\card P\dim K'^P$, that is, $\nu'\le\idx N{N'}\nu$, and dividing by
$\idx\Gamma{N'}=\idx N{N'}\idx\Gamma N$ gives $\nul M{N'}\le\nul MN$.
\end{proof}

\begin{theorem}\label{thm:lueck}
Let $p$ be a prime and $k$ a field of characteristic $p$. There are $r,a,b\in\N$ and a matrix
$M\in M_{a\times b}(\ga k{\Free r})$ with the following three properties.
\begin{enumerate}[label=(\roman*)]
\item There are a residual chain $(c_j)$ of $\Free r$ with $p$-power indices and $L\in\R$ with
$L\ge1$ such that $\nul M{c_j}\to L$ as $j\to\infty$ and $\nul M{c_j}\ge1$ for every $j$.
\item There is a residual chain $(c_j)$ of $\Free r$ with $p$-power indices such that
$\nul M{c_j}\to0$ as $j\to\infty$.
\item For every real $\varepsilon>0$ there are a residual chain $(c_j)$ of $\Free r$ with $p$-power
indices and $L\in\R$ with $0<L<\varepsilon$ such that $\nul M{c_j}\to L$ as $j\to\infty$.
\end{enumerate}
\end{theorem}
% Lean: thm_lueck (P0021/Theorems.lean), Lueck.Setting.exists_counterexample, Lueck.Setting.ofPrime, Lueck.IsCounterexample (Lueck/Theorem.lean), Lueck.ResidualChain, Lueck.HasLimit, Lueck.HasPowerIndex, Lueck.ResidualChain.IsPChain (Lueck/Definitions/Approximation.lean)

\section{Chain-preserving Kazhdan embeddings}\label{sec:kazhdan-embedding}

\subsection{Augmentation and unipotence over finite \texorpdfstring{$p$}{p}-groups}\label{sec:unipotent}

\Cref{prop:unipotent} is used in \cref{sec:embedding}, to show that the images of the augmentation
kernel in the finite quotients are finite $p$-groups, and in \cref{sec:adjacency}.

\begin{definition}\label{def:augmentation}
Let $k$ be a commutative ring and $Q$ a group. The \emph{augmentation}
$\aug_Q\colon\ga kQ\to k$ is the ring homomorphism $\aug_Q(a)=\sum_{q\in\supp a}a(q)$.
\end{definition}
% Lean: augmentation (B0080/GroupRing/Nilpotent.lean)

\begin{proposition}\label{prop:unipotent}
Let $p$ be a prime, let $Q$ be a finite group such that every element of $Q$ has order a power of $p$
(equivalently, $\card Q$ is a power of $p$), let $d=\dim_{\F_p}\ga{\F_p}Q$, and let $\Omega$ be a finite set.
\begin{enumerate}[label=(\alph*)]
\item If $N\in M_\Omega(\ga{\F_p}Q)$ satisfies $\aug_Q(N_{ab})=0$ for all $a,b\in\Omega$, then $N^d=0$.
\item If $\Omega$ is nonempty and $M\in M_\Omega(\ga{\F_p}Q)$ satisfies $\aug_Q(M_{ab})=1$ for $a=b$ and
$\aug_Q(M_{ab})=0$ for $a\ne b$, then there is $e\in\N$ with $M^{p^e}=1$.
\end{enumerate}
\end{proposition}
% Lean: matrix_pow_eq_zero, exists_pow_eq_one_of_augmentation, socleSeries, single_mul_mem_socleSeries, socleSeries_le_succ, mul_sub_augmentation_smul_mem, mul_mem_socleSeries, quotientRepresentation, exists_mem_socleSeries_succ_notMem, socleSeries_finrank_eq_top, augmentation_single, charP_monoidAlgebra (B0080/GroupRing/Nilpotent.lean), IsPGroup.iff_card, IsPGroup.card_modEq_card_fixedPoints (Mathlib/GroupTheory/PGroup.lean)

\begin{proof}
Let $\mathcal S_0=\{0\}$ and $\mathcal S_{i+1}=\{v\in\ga{\F_p}Q : \dl qv-v\in\mathcal S_i\text{ for every }q\in Q\}$.
By induction on $i$, each $\mathcal S_i$ is a subspace stable under left multiplication by every $\dl q$,
and $\mathcal S_i\subseteq\mathcal S_{i+1}$; checking on $x=r\dl q$, where $\aug_Q(x)=r$, gives
$xv-\aug_Q(x)v\in\mathcal S_i$ for $v\in\mathcal S_{i+1}$ and $x\in\ga{\F_p}Q$, so an element of augmentation
$0$ maps $\mathcal S_{i+1}$ into $\mathcal S_i$. If $\mathcal S_i\ne\ga{\F_p}Q$, the finite $p$-group $Q$ acts
on the nonzero finite $\F_p$-vector space $\ga{\F_p}Q/\mathcal S_i$, whose number of fixed points is
congruent to its order, hence divisible by $p$; as $0$ is fixed, there is a nonzero fixed point, and it is the
class of an element of $\mathcal S_{i+1}\setminus\mathcal S_i$. So $\dim\mathcal S_i\ge i$ as long as $\mathcal S_i\ne\ga{\F_p}Q$, and
$\mathcal S_d=\ga{\F_p}Q$.

(a) By induction on $j$, if all entries of $X\in M_\Omega(\ga{\F_p}Q)$ lie in $\mathcal S_{i+j}$, then all
entries of $N^jX$ lie in $\mathcal S_i$: for the step, $N^{j+1}X=N^j(NX)$, and each entry of $NX$ is a sum of
products of an element of augmentation $0$ with an element of $\mathcal S_{i+j+1}$, so it lies in
$\mathcal S_{i+j}$. Taking $X=1$, $j=d$ and $i=0$ gives $N^d=0$.

(b) We take $e=d$. The matrix $N=M-1$ satisfies the hypothesis of (a), so $N^d=0$; the ring
$\ga{\F_p}Q$ has characteristic $p$, as $r\mapsto r\dl1$ is injective, and so has $M_\Omega(\ga{\F_p}Q)$ for
nonempty $\Omega$; since $1$ commutes with $N$, $M^{p^d}=1+N^{p^d}=1$, because $p^d\ge d$.
\end{proof}

\subsection{Permanence of property (T)}\label{sec:kazhdan}

The real property (T) implies property (T), and it passes to subgroups of finite index and to
products with finite groups; these permanence properties are standard. In \cref{sec:embedding} the second is
applied to the augmentation kernel, and in \cref{sec:cayley} the third to the product of a Kazhdan
group with a Heisenberg group.

\begin{lemma}\label{lem:real-complex}
Let $G$ be a group. If $G$ has the real property (T), then $G$ has property (T).
\end{lemma}
% Lean: realIsometryHom, hasPropertyT_of_real (B0080/Kazhdan/Complex.lean)

\begin{proof}
Restricting scalars to $\R$ makes a complex Hilbert space $H$ a real Hilbert space $H_\R$ with the
inner product $\mathrm{Re}\langle x,y\rangle$ and the same norm, and turns every element of $\Uni H$
into an element of $\Ort{H_\R}$; this is a homomorphism $\Uni H\to\Ort{H_\R}$. If $(Q,\kappa)$ is a
Kazhdan pair for $G$ and $\pi\colon G\to\Uni H$ is a homomorphism, applying the Kazhdan pair to the
composite $G\to\Ort{H_\R}$, which acts on vectors as $\pi$ does, shows that $Q$ and $\kappa$ have the
property of \cref{def:property-t}.
\end{proof}

Let $G$ be a group with the real property (T). Every subgroup $H$ of finite index of $G$ has the real
property (T) (\cref{prop:finite-index}(b); \texttt{hasKazhdanPropertyT\_of\_finiteIndex},
\texttt{B0080/Kazhdan/FiniteIndex.lean}), and for every finite group $P$ the group $G\times P$ has
the real property (T) and property (T) (\cref{prop:product}(b); \texttt{hasKazhdanPropertyT\_prod},
\texttt{hasPropertyT\_prod}, \texttt{B0080/Kazhdan/Product.lean}). The proofs, which construct explicit Kazhdan pairs
for $H$ and for $G\times P$ from one for $G$, are in \cref{app:kazhdan}.

\subsection{Diagonal matrices in elementary groups}\label{sec:elementary}

This subsection shows that, for every ring $R$, every group $P$ and every homomorphism
$\varphi\colon P\to\Unit R$, the diagonal matrix with entries $\varphi(x),1,1$ lies in $\EL3R$ whenever
$x$ lies in the commutator subgroup of $P$. The proof combines Whitehead's lemma, which writes a
diagonal matrix with entries $u$ and $u^{-1}$ as a product of six elementary matrices, with a
commutator identity between two such matrices that share one index (\cref{prop:diagonal-commutator}).
In \cref{sec:embedding} this is applied to the homomorphism $g\mapsto\dl g$ from a group into the
units of its group algebra over $\F_p$, after \cref{sec:wreath} has placed the given group inside a
commutator subgroup.

Throughout, $R$ is a ring, not necessarily commutative, and $n\in\N$; matrices are indexed by
$\nset n$. For $d\colon\nset n\to\Unit R$ we write $\diag(d)$ for the diagonal matrix with entries
$d(0),\dots,d(n-1)$, and $d^{-1}$ and $dd'$ for the pointwise inverse and product; diagonal matrices
multiply entrywise, so $\diag(d)$ is a unit of $M_n(R)$, $\diag(d)\diag(d')=\diag(dd')$,
$\diag(d)^{-1}=\diag(d^{-1})$ and $\diag(1)=1$ (diagUnit, diagUnit\_val, diagUnit\_mul, diagUnit\_inv,
diagUnit\_one, B0080/Elementary/Basic.lean). For $i\ne j$ in $\nset n$ and $u\in\Unit R$, let
$d_{i,j,u}$ take the value $u$ at $i$, $u^{-1}$ at $j$ and $1$ elsewhere, and for $i\in\nset n$ let
$d_{i,u}$ take the value $u$ at $i$ and $1$ elsewhere. The commutator of $u,w\in\Unit R$ is
$\comm uw=uwu^{-1}w^{-1}$.

\begin{proposition}\label{prop:diagonal-commutator}
Let $R$ be a ring and $n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For all $i\ne j$ in $\nset n$ and $u\in\Unit R$,
\[
\xel iju\,\xel ji{-u^{-1}}\,\xel iju\cdot\xel ij{-1}\,\xel ji1\,\xel ij{-1}=\diag(d_{i,j,u}),
\]
and $\diag(d_{i,j,u})\in\EL nR$.
\item For all pairwise distinct $i,j,l\in\nset n$ and $u,w\in\Unit R$,
\[
\comm{\diag(d_{i,j,u})}{\diag(d_{i,l,w})}=\diag(d_{i,\comm uw}),
\]
and this matrix lies in $\EL nR$.
\item The map $D\colon\Unit R\to\GL3R$, $D(u)=\diag(d_{0,u})$ for $n=3$, the diagonal matrix with entries
$u,1,1$, is a homomorphism. For every group $P$, every homomorphism $\varphi\colon P\to\Unit R$ and
every $x\in\comm PP$, $D(\varphi(x))\in\EL3R$.
\end{enumerate}
\end{proposition}
% Lean: diagUnit, diagUnit_val, diagUnit_mul, diagUnit_one, diagUnit_inv, single_mul_single_eq, weyl_eq, diagonal_update_eq, whitehead, diagUnit_mem, diagUnit_commutator, diagUnit_commutator_mem, diagonalUnitHom, diagonalUnitHom_val, diagonalUnitHom_mem_of_mem_commutator (B0080/Elementary/Basic.lean)

\begin{proof}
(a) The $(x,y)$ entry of $\Eu abr\,\Eu ces$ is $\sum_zE_{a,b}(r)_{xz}E_{c,e}(s)_{zy}$, whose summand
can be nonzero only when $x=a$, $z=b=c$ and $y=e$; so the product is $\Eu ae{rs}$ if $b=c$ and $0$
otherwise. Expanding with this rule, for $r,s\in R$ with $rs=sr=-1$,
\[
\bigl(1+\Eu ijr\bigr)\bigl(1+\Eu jis\bigr)\bigl(1+\Eu ijr\bigr)
=D_0+\Eu ijr+\Eu jis,\qquad D_0=1+\Eu ii{-1}+\Eu jj{-1}.
\]
With $(r,s)=(u,-u^{-1})$ and $(r,s)=(-1,1)$ this gives the two triple products on the left. By the
same rule $D_0$ is idempotent and annihilates $\Eu ij{\cdot}$ and $\Eu ji{\cdot}$ on both sides, and
the only nonzero products of the remaining terms are $\Eu iju\Eu ji1=\Eu iiu$ and
$\Eu ji{-u^{-1}}\Eu ij{-1}=\Eu jj{u^{-1}}$. So the left side is $D_0+\Eu iiu+\Eu jj{u^{-1}}$, which is
$\diag(d_{i,j,u})$. The six factors are elementary matrices, so $\diag(d_{i,j,u})\in\EL nR$.

(b) The commutator is $\diag(t)$ with $t$ the pointwise commutator of $d_{i,j,u}$ and $d_{i,l,w}$; $t$ is
$\comm uw$ at $i$, $u^{-1}u=1$ at $j$, $w^{-1}w=1$ at $l$ and $1$ elsewhere. It lies in $\EL nR$ because
both matrices and their inverses do, by (a).

(c) $D$ is a homomorphism since $d_{0,uv}=d_{0,u}d_{0,v}$ and $d_{0,1}=1$. Hence
$\{x\in P : D(\varphi(x))\in\EL3R\}$ is a subgroup of $P$. For $a,b\in P$ it contains $\comm ab$,
since $D(\varphi(\comm ab))=\diag(d_{0,\comm{\varphi(a)}{\varphi(b)}})$ lies in $\EL3R$ by (b) with the
indices $0,1,2$. So it contains the subgroup $\comm PP$ generated by the commutators.
\end{proof}

\subsection{The wreath step}\label{sec:wreath}

This section places a finitely generated group $F$ in the commutator subgroup of a finitely
generated subgroup $\Wre S$ of $F\wr\Z$ and extends every residual chain of $F$ with $p$-power
indices to such a chain of $\Wre S$ (\cref{prop:wreath-chain}). The commutator condition lets
\cref{sec:embedding} map $F$ into an elementary group by diagonal matrices
(\cref{prop:diagonal-commutator}(c)).

\begin{definition}\label{def:wreath}
Let $D$ and $Q$ be groups. The \emph{unrestricted wreath product} $D\wr Q$ is the set of pairs
$w=(w_\ell,w_r)$ of an arbitrary function $w_\ell\colon Q\to D$ and an element $w_r\in Q$, with the
product
\[
(ww')_\ell(t)=w_\ell(t)\,w'_\ell(w_r^{-1}t),\qquad (ww')_r=w_rw'_r\qquad(t\in Q).
\]
It is a group; its unit is $(t\mapsto1,1)$, and $(w^{-1})_\ell(t)=w_\ell(w_rt)^{-1}$,
$(w^{-1})_r=w_r^{-1}$. When $Q$ is $\Z$ or $\Z/q$ we write $Q$ additively, so that
$(ww')_\ell(t)=w_\ell(t)\,w'_\ell(t-w_r)$ and $(ww')_r=w_r+w'_r$. Let $F$ be a group. In $F\wr\Z$ we
put
\begin{enumerate}[label=(\alph*)]
\item $\const(f)=(t\mapsto f,\ 0)$ for $f\in F$;
\item $\sigma=(t\mapsto 1,\ 1)$;
\item $x_s=(t\mapsto s^t,\ 0)$ for $s\in F$;
\item for a finite set $S\subseteq F$, $\Wre S$ is the subgroup of $F\wr\Z$ generated by the finite
set $\{\sigma\}\cup\{x_s : s\in S\}$;
\item for a normal subgroup $N$ of $F$ and $q\in\N$, the \emph{periodic subgroup} $\Per(N,q)$ is the
subgroup of those $w\in F\wr\Z$ such that $w_\ell(t_1)N=w_\ell(t_2)N$ for all $t_1,t_2\in\Z$ with
$q\mid t_1-t_2$;
\item for $N$ and $q$ as in (e) with $q\ne0$, and with $\operatorname{val}(\tau)\in\{0,1,\dots,q-1\}$
the representative of $\tau\in\Z/q$, the \emph{reduction} is the homomorphism
$\red\colon\Per(N,q)\to(F/N)\wr(\Z/q)$,
\[
\red(w)=\bigl(\tau\mapsto w_\ell(\operatorname{val}(\tau))N,\ \ w_r\bmod q\bigr).
\]
\end{enumerate}
\end{definition}
% Lean: RegularWreathProduct, RegularWreathProduct.mul_left, RegularWreathProduct.mul_right, RegularWreathProduct.one_left, RegularWreathProduct.one_right, RegularWreathProduct.inv_left, RegularWreathProduct.inv_right (Mathlib/GroupTheory/RegularWreathProduct.lean), constDiagonal, shift, powerSequence, constDiagonal_left, constDiagonal_right, generatingSet, wreathSubgroup, dvd_sub_val, periodicSubgroup, reduction (B0080/Embedding/WreathProduct.lean)

The set $\Per(N,q)$ is closed under products and inverses, since
$(ww')_\ell(t)N=w_\ell(t)N\cdot w'_\ell(t-w_r)N$ and $(w^{-1})_\ell(t)N=(w_\ell(t+w_r)N)^{-1}$ and a
translation by $w_r$ preserves congruence modulo $q$. The map $\red$ is multiplicative by the same
product rule: at $\tau\in\Z/q$ the first coordinates of $\red(ww')$ and $\red(w)\red(w')$ are
$w_\ell(\operatorname{val}\tau)\,w'_\ell(\operatorname{val}\tau-w_r)N$ and
$w_\ell(\operatorname{val}\tau)\,w'_\ell(\operatorname{val}(\tau-w_r\bmod q))N$, which agree because
$w'\in\Per(N,q)$ and $q$ divides $a-\operatorname{val}(a\bmod q)$ for every $a\in\Z$
(\texttt{dvd\_sub\_val}, \texttt{B0080/Embedding/WreathProduct.lean}).

\begin{proposition}\label{prop:wreath-chain}
Let $F$ be a group.
\begin{enumerate}[label=(\alph*)]
\item The map $\const\colon F\to F\wr\Z$ is an injective homomorphism, and
$\comm{x_s}{\sigma}=\const(s)$ for every $s\in F$.
\item Let $S\subseteq F$ be finite. Then $\sigma\in\Wre S$, $x_s\in\Wre S$ for every $s\in S$, and
$\Wre S$ is finitely generated.
\item Let $S\subseteq F$ be a finite set that generates $F$. Then $\const(f)\in\Wre S$ for every
$f\in F$. The map $\psi\colon F\to\Wre S$, $\psi(f)=\const(f)$, is an injective homomorphism, and
$\psi(f)\in\comm{\Wre S}{\Wre S}$ for every $f\in F$.
\item Let $S$ and $\psi$ be as in (c), $p$ a prime and $(c_j)$ a residual chain of $F$ with $p$-power
indices. Then there is a sequence $(L_j)_{j\in\N}$ of subgroups of $\Wre S$ such that $(L_j)$ is a
residual chain of $\Wre S$ with $p$-power indices, $\psi^{-1}(L_j)=c_j$ for every $j$, and
\[
\bigcap_{j\in\N}\bigl(\psi(F)\vee L_j\bigr)=\psi(F).
\]
\end{enumerate}
\end{proposition}
% Lean: constDiagonal, constDiagonal_injective, commutator_powerSequence_shift, shift_mem, powerSequence_mem, constDiagonal_mem, diagonalEmbedding, diagonalEmbedding_val, diagonalEmbedding_injective, diagonalEmbedding_mem_commutator (B0080/Embedding/WreathProduct.lean), wreathSubgroup_fg (P0021/Instances.lean), exists_residualChain (B0080/Embedding/Periodic.lean)

\begin{proof}
(a) Since $\const(f)_r=0$, the product rule gives $\const(fg)=\const(f)\const(g)$, and the coordinate
at $0$ recovers $f$ from $\const(f)$. For the commutator, the product and inverse rules give, for
every $t\in\Z$,
\[
(x_s\sigma)_\ell(t)=s^t,\ (x_s\sigma)_r=1,\qquad
(x_s\sigma x_s^{-1})_\ell(t)=s^t\,s^{-(t-1)}=s,\ (x_s\sigma x_s^{-1})_r=1,
\]
and $\sigma^{-1}=(t\mapsto1,-1)$, so $(x_s\sigma x_s^{-1}\sigma^{-1})_\ell(t)=s$ and
$(x_s\sigma x_s^{-1}\sigma^{-1})_r=0$. Hence $\comm{x_s}{\sigma}=\const(s)$.

(b) The elements $\sigma$ and $x_s$ ($s\in S$) form the finite generating set of $\Wre S$.

(c) The sets $\{f\in F : \const(f)\in\Wre S\}$ and $\{f\in F : \const(f)\in\comm{\Wre S}{\Wre S}\}$
are subgroups of $F$, as $\const$ is a homomorphism. Both contain $S$, since for $s\in S$ the element
$\const(s)=\comm{x_s}{\sigma}$ is a commutator of two elements of $\Wre S$ by (a) and (b). As $S$
generates $F$, both are $F$; so $\psi$ is defined, and it is an injective homomorphism by (a).

(d) Write $W=\Wre S$. First let $N$ be a normal subgroup of $F$ and $q\ne0$ with $\idx FN\mid q$.
Then $F/N$ is a finite group whose order divides $q$, so $(sN)^q=1$ for $s\in F$, and
$s^{t_1}N=s^{t_2}N$ whenever $q\mid t_1-t_2$; thus $x_s\in\Per(N,q)$, and as $\sigma$ has constant
first coordinate, $W\le\Per(N,q)$ (\texttt{powerSequence\_mem\_periodicSubgroup},
\texttt{wreathSubgroup\_le\_periodicSubgroup}, \texttt{B0080/Embedding/Periodic.lean}). Let $\Res Nq$
be the kernel of the homomorphism $W\to(F/N)\wr(\Z/q)$, $w\mapsto\red(w)$; it is normal in $W$
(\texttt{residualSubgroup}, \texttt{B0080/Embedding/Periodic.lean};
\texttt{residualSubgroup\_normal}, \texttt{P0021/Instances.lean}). For $w\in W$, $\red(w)=1$ says that
$q\mid w_r$ and $w_\ell(\operatorname{val}\tau)\in N$ for every $\tau\in\Z/q$; since
$q\mid t-\operatorname{val}(t\bmod q)$ and $w\in\Per(N,q)$, the coset $w_\ell(t)N$ equals
$w_\ell(\operatorname{val}(t\bmod q))N$ for every $t\in\Z$. Hence
\begin{equation*}
w\in\Res Nq\iff q\mid w_r\ \text{and}\ w_\ell(t)\in N\ \text{for every}\ t\in\Z
\qquad(w\in W)\tag{$\ast$}
\end{equation*}
(\texttt{reduction\_eq\_one\_iff}, \texttt{B0080/Embedding/WreathProduct.lean};
\texttt{mem\_residualSubgroup}, \texttt{B0080/Embedding/Periodic.lean}). The index
$\idx W{\Res Nq}$ is the order of the image of $W$, which by Lagrange's theorem divides the order
$\idx FN^q\cdot q$ of $(F/N)\wr(\Z/q)$ (\texttt{index\_residualSubgroup\_dvd},
\texttt{B0080/Embedding/Periodic.lean}).

Now, for $j\in\N$, write $\idx F{c_j}=p^{e_j}$ and $q_j=p^j\idx F{c_j}=p^{j+e_j}$, and put
$L_j=\Res{c_j}{q_j}$; this is defined, since $q_j\ne0$ and $\idx F{c_j}\mid q_j$. Every $L_j$ is
normal in $W$. An integer $n$ that is divisible by $q_j$ for every $j$ is $0$, since
$q_{\abs n}\ge p^{\abs n}>\abs n$ (\texttt{eq\_zero\_of\_forall\_dvd},
\texttt{B0080/Embedding/Periodic.lean}).

\emph{Indices.} $\idx W{L_j}$ divides
$\idx F{c_j}^{q_j}q_j=(p^{e_j})^{p^jp^{e_j}}p^jp^{e_j}=p^{e_jp^jp^{e_j}+j+e_j}$. A divisor of a power of
the prime $p$ is a power of $p$, so $\idx W{L_j}$ is a power of $p$; in particular it is not $0$, and
$L_j$ has finite index.

\emph{The sequence decreases.} Since $c_{j+1}\le c_j$, the index $\idx F{c_j}$ divides
$\idx F{c_{j+1}}$, and $p^j\mid p^{j+1}$; so $q_j\mid q_{j+1}$. If $w\in L_{j+1}$, then
$q_j\mid q_{j+1}\mid w_r$ and $w_\ell(t)\in c_{j+1}\le c_j$ for every $t$, so $w\in L_j$ by ($\ast$).

\emph{Trivial intersection.} Let $w\in L_j$ for every $j$. By ($\ast$), $q_j\mid w_r$ for every $j$,
so $w_r=0$; and every $w_\ell(t)$ lies in $\bigcap_jc_j=\{1\}$. Hence $w=1$. Thus $(L_j)$ is a
residual chain of $W$ with $p$-power indices.

\emph{Traces.} For $f\in F$ we have $\psi(f)_r=0$ and $\psi(f)_\ell(t)=f$ for all $t$, so by
($\ast$) $\psi(f)\in L_j$ if and only if $f\in c_j$. Hence $\psi^{-1}(L_j)=c_j$.

\emph{The intersection.} Every $\psi(F)\vee L_j$ contains $\psi(F)$. Conversely, let
$w\in\psi(F)\vee L_j$ for every $j$. Fix $j$. Since $L_j$ is normal, $\psi(F)\vee L_j$ is the set
of products $\psi(f)y$ with $f\in F$ and $y\in L_j$; write $w=\psi(f)y$ in this form. Then $w_r=y_r$ and
$w_\ell(t)=f\,y_\ell(t)$ for all $t$, hence $q_j\mid w_r$ and
\[
w_\ell(0)^{-1}w_\ell(t)=y_\ell(0)^{-1}f^{-1}f\,y_\ell(t)=y_\ell(0)^{-1}y_\ell(t)\in c_j
\]
by ($\ast$). As this holds for every $j$, $w_r=0$, and
$w_\ell(0)^{-1}w_\ell(t)\in\bigcap_jc_j=\{1\}$ gives $w_\ell(t)=w_\ell(0)$ for every $t$. Hence
$w=\const(w_\ell(0))=\psi(w_\ell(0))\in\psi(F)$.
\end{proof}

\subsection{The augmentation kernel and the proof of \texorpdfstring{\cref{thm:embedding}}{Theorem 1.1}}\label{sec:embedding}

For a prime $p$ and a group $P$, the kernels of the reductions of the augmentation kernel $\Kp pP$
(\cref{def:aug-kernel}) modulo a residual chain of $P$ with $p$-power indices have $p$-power indices,
and they meet a diagonal copy of a group mapped into $\comm PP$ exactly in the preimages of the chain
(\cref{prop:kernel-chain}). With $P=\Wre S$ and the chain of \cref{prop:wreath-chain}(d), this proves
\cref{thm:embedding}.

Throughout, $p$ is a prime, and matrices in $\GL3R$ are indexed by $\nset3=\{0,1,2\}$. For a normal
subgroup $N$ of a group $P$ we write $\pi_N\colon P\to P/N$ for the quotient map.

\begin{definition}\label{def:aug-kernel}
Let $P$ be a group.
\begin{enumerate}[label=(\alph*)]
\item The map $P\to\Unit{\ga{\F_p}P}$, $g\mapsto\dl g$, is a homomorphism, since $\dl g\dl h=\dl{gh}$
and $\dl1=1$.
\item The \emph{augmentation kernel} $\Kp pP$ is the kernel of the homomorphism
$\EL3{\ga{\F_p}P}\to\EL3{\F_p}$ that applies $\aug_P$ (\cref{def:augmentation}) to every entry
(\cref{thm:ejz}(c)).
\item For $g\in\Kp pP$ and $a,b\in\nset3$ we write $g_{ab}\in\ga{\F_p}P$ for the entry of the matrix
$g$ at $(a,b)$.
\end{enumerate}
\end{definition}
% Lean: unitHom, unitHom_val, augmentationKernel, matrixEntry (B0080/Embedding/Chain.lean), GroupApproximation.elementaryGroupMap, GroupApproximation.elementaryGroupMap_apply, GroupApproximation.elementaryMatrixUnitMap (GroupApproximation/Leavitt/ElementaryGroup.lean)

\begin{proposition}\label{prop:kernel-chain}
Let $P$ be a group. For a normal subgroup $N$ of $P$ let
$\rho_N\colon\Kp pP\to\GL3{\ga{\F_p}{P/N}}$ be the homomorphism that applies $\push{(\pi_N)}$ to every
entry. Let $(L_j)_{j\in\N}$ be a sequence of normal subgroups of $P$ and $K_j=\ker\rho_{L_j}$ for
$j\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Every $K_j$ is a normal subgroup of $\Kp pP$.
\item If $(L_j)$ is a residual chain of $P$, then $K_j\le K_i$ whenever $i\le j$. If moreover
$(L_j)$ has $p$-power indices, then $\idx{\Kp pP}{K_j}$ is a power of $p$ for every $j$.
\end{enumerate}
Let further $F$ be a group, $\iota_0\colon F\to P$ a homomorphism with $\iota_0(f)\in\comm PP$ for
every $f\in F$, and $\iota\colon F\to\Kp pP$ the homomorphism
$\iota(f)=\diag(\dl{\iota_0(f)},1,1)$.
\begin{enumerate}[label=(\alph*),resume]
\item For every $j\in\N$ and $f\in F$, $\iota(f)\in K_j$ if and only if $\iota_0(f)\in L_j$. Hence
$\iota^{-1}(K_j)=\iota_0^{-1}(L_j)$ for every $j$.
\item Suppose that $(L_j)$ is a residual chain of $P$ and
$\bigcap_j(\iota_0(F)\vee L_j)=\iota_0(F)$. If $g\in\Kp pP$ lies in $\iota(F)\vee K_j$ for every
$j$, then $g\in\iota(F)$.
\item If $(L_j)$ is a residual chain of $P$, then $\bigcap_jK_j=\{1\}$.
\end{enumerate}
\end{proposition}
% Lean: reductionHom, reductionHom_matrixEntry, mem_ker_reductionHom, ker_reductionHom_mono, augmentation_mapDomain, isPGroup_range_reductionHom, index_ker_reductionHom, diagonalUnitEmbedding, matrixEntry_diagonalUnitEmbedding, ext_matrixEntry, augmentation_matrixEntry, single_eq_one_iff, eq_of_mapDomain_eq, eq_single_of_mapDomain_eq_single, kernelChain, kernelChain_normal, kernelChain_antitone, index_kernelChain, diagonalUnitEmbedding_mem_kernelChain, comap_kernelChain, mem_range_of_forall_mem_sup (B0080/Embedding/Chain.lean), iInf_kernelChain_of_residualChain, support_one_apply_subset (P0021/Embedding.lean), IsPGroup.iff_card (Mathlib/GroupTheory/PGroup.lean), Subgroup.index_ker (Mathlib/GroupTheory/Index.lean)

\begin{proof}
We use three facts. First, $\push{(\pi_N)}$ is a ring homomorphism, so applied entrywise it maps units
of the matrix ring to units; thus $\rho_N$ is a homomorphism with
$\rho_N(g)_{ab}=\push{(\pi_N)}(g_{ab})$, and $g\in\ker\rho_N$ if and only if
$\push{(\pi_N)}(g_{ab})$ is $1$ for $a=b$ and $0$ for $a\ne b$. Second, an element $g$ of $\Kp pP$ is
determined by its entries, and $\aug_P(g_{ab})$ is $1$ for $a=b$ and $0$ for $a\ne b$, because
applying $\aug_P$ entrywise gives the identity matrix. Third, by \cref{prop:diagonal-commutator}(c),
applied to the homomorphism $g\mapsto\dl g$ of \cref{def:aug-kernel}(a) and to $x=\iota_0(f)\in\comm PP$,
$\diag(\dl{\iota_0(f)},1,1)\in\EL3{\ga{\F_p}P}$, and $f\mapsto\diag(\dl{\iota_0(f)},1,1)$ is a
homomorphism, as the composite of $\iota_0$, $g\mapsto\dl g$ and the homomorphism $D$ of
\cref{prop:diagonal-commutator}(c); its entrywise augmentation is the identity, since
$\aug_P(\dl g)=1$ (augmentation\_single, B0080/GroupRing/Nilpotent.lean); so $\iota$ is a homomorphism
into $\Kp pP$, and $\iota(f)_{ab}$ is $\dl{\iota_0(f)}$ for $a=b=0$, $1$ for $a=b\ne0$ and $0$ for
$a\ne b$.

(a) $K_j$ is the kernel of a homomorphism.

(b) If $i\le j$, then $L_j\le L_i$, so $\pi_{L_i}$ factors through $\pi_{L_j}$, and the first fact gives
$K_j\le K_i$. Let $\idx P{L_j}=p^e$, so that $P/L_j$ is a finite $p$-group, and let $g\in\Kp pP$.
Since $\aug_{P/L_j}\circ\push{(\pi_{L_j})}=\aug_P$, the entries of $\rho_{L_j}(g)$ have augmentation
$1$ on and $0$ off the diagonal by the second fact, and \cref{prop:unipotent}(b) gives $k$ with
$\rho_{L_j}(g)^{p^k}=1$. The ring $\ga{\F_p}{P/L_j}$ is finite (finite\_monoidAlgebra,
B0080/GroupRing/Nilpotent.lean), so the image of $\rho_{L_j}$ is a finite group in which every element
has order a power of $p$; by Cauchy's theorem its order, which is $\idx{\Kp pP}{K_j}$, is a power of
$p$.

(c) By the first and third facts, $\iota(f)\in K_j$ if and only if
$\push{(\pi_{L_j})}(\dl{\iota_0(f)})=\dl{\iota_0(f)L_j}$ equals $1$, the other entries being $1$ and
$0$ in any case. For every group $Q$ and $q\in Q$ we have $\dl q=1$ in $\ga{\F_p}Q$ only for $q=1$, as
$1\ne0$ in $\F_p$; applied with $Q=P/L_j$ this shows that $\iota(f)\in K_j$ if and only if $\iota_0(f)\in L_j$.

(d) Let $s\subseteq P$ be the union of $\{1\}$ and the supports $\supp g_{ab}$, $a,b\in\nset3$. It is
finite, and a finite set maps injectively to $P/L_j$ for all large $j$
(\texttt{IsResidualChain.eventually\_injOn}, \texttt{B0080/Chains/Basic.lean}); let $j_0$ be such that
$x\mapsto xL_j$ is injective on $s$ for every $j\ge j_0$. For such $j$ and $x\in\ga{\F_p}P$ with
$\supp x\subseteq s$ we have $(\push{(\pi_{L_j})}x)(vL_j)=x(v)$ for $v\in s$, since $v$ is the only
element of $s$ in its coset. Hence two elements of $\ga{\F_p}P$ with support in $s$ and the same image
under $\push{(\pi_{L_j})}$ are equal; and if $\supp x\subseteq s$ and
$\push{(\pi_{L_j})}x=\dl q$, then $x\ne0$, every $v\in\supp x$ satisfies $vL_j=q$ and $x(v)=1$, and
two elements of $\supp x$ lie in one coset and so coincide, whence $x=\dl u$ for some $u\in s$ with
$uL_j=q$.

We claim that for every $j\ge j_0$ there is $f\in F$ such that $g_{ab}=1$ for $a=b\ne0$, $g_{ab}=0$ for
$a\ne b$, and $g_{00}=\dl u$ for some $u\in s$ with $\iota_0(f)^{-1}u\in L_j$.

Let $j\ge j_0$. Since $K_j$ is normal, $\iota(F)\vee K_j$ is the set of products $\iota(f)k$ with
$f\in F$ and $k\in K_j$; write $g=\iota(f)k$ in this form. Then $\rho_{L_j}(g)=\rho_{L_j}(\iota(f))$, so
$\push{(\pi_{L_j})}(g_{ab})=\push{(\pi_{L_j})}(\iota(f)_{ab})$ for all $a,b$. If $(a,b)\ne(0,0)$, then
$\iota(f)_{ab}$ is $1=\dl1$ or $0$, whose support lies in $\{1\}\subseteq s$; as
$\supp g_{ab}\subseteq s$, $g_{ab}=\iota(f)_{ab}$. At $(0,0)$,
$\push{(\pi_{L_j})}(g_{00})=\dl{\iota_0(f)L_j}$, which gives $u\in s$ with $g_{00}=\dl u$ and
$uL_j=\iota_0(f)L_j$, that is, $\iota_0(f)^{-1}u\in L_j$. This proves the claim.

Apply the claim with $j=j_0$, and let $u$ be the element it gives; so $g_{00}=\dl u$. For $j\ge j_0$,
the claim gives $f\in F$ and $u'$ with $g_{00}=\dl{u'}$ and $\iota_0(f)^{-1}u'\in L_j$; then
$\dl u=\dl{u'}$, so $u=u'$ and $u=\iota_0(f)\cdot\iota_0(f)^{-1}u\in\iota_0(F)\vee L_j$. For $j<j_0$,
$L_{j_0}\le L_j$, so $u\in\iota_0(F)\vee L_{j_0}\le\iota_0(F)\vee L_j$. Hence
$u\in\bigcap_j(\iota_0(F)\vee L_j)=\iota_0(F)$; write $u=\iota_0(f)$. Then $g_{00}=\dl{\iota_0(f)}$,
and the other entries of $g$ are $1$ on and $0$ off the diagonal. These are the entries of $\iota(f)$,
so $g=\iota(f)$ by the second fact.

(e) Let $g\in K_j$ for every $j$, and let $s$ and $j_0$ be as in the first paragraph of the proof of
(d). By the first fact, $\push{(\pi_{L_{j_0}})}(g_{ab})=\push{(\pi_{L_{j_0}})}(1_{ab})$ for all $a,b$, where
$1_{ab}$ is $\dl1$ for $a=b$ and $0$ for $a\ne b$; both $g_{ab}$ and $1_{ab}$ have support in $s$, so
$g_{ab}=1_{ab}$, and $g=1$ by the second fact.
\end{proof}

\begin{proof}[Proof of \cref{thm:embedding}]
Let $p$ be a prime and $F$ a finitely generated group, and let $S\subseteq F$ be a finite set that
generates $F$. Let $W=\Wre S$ and let $\psi\colon F\to W$ be the injective homomorphism of
\cref{prop:wreath-chain}(c), with $\psi(f)\in\comm WW$ for every $f\in F$. Put $G=\Kp pW$, and let
$\iota\colon F\to G$ be the homomorphism of \cref{prop:kernel-chain} for $P=W$ and $\iota_0=\psi$. If
$\iota(f)=\iota(f')$, the entries at $(0,0)$ give $\dl{\psi(f)}=\dl{\psi(f')}$, so $\psi(f)=\psi(f')$
as $1\ne0$ in $\F_p$, and $f=f'$; thus $\iota$ is injective (diagonalUnitEmbedding\_injective,
B0080/Embedding/Chain.lean).

The group $W$ is finitely generated (\cref{prop:wreath-chain}(b)), so $\ga{\F_p}W$ is an
$\F_p$-algebra of finite type (MonoidAlgebra.finiteType\_of\_fg, Mathlib/RingTheory/FiniteType.lean), and $\EL3{\ga{\F_p}W}$ is finitely generated by \cref{thm:ejz}(b).
The group $G$ is the kernel of a homomorphism to the finite group $\EL3{\F_p}$, so it has finite
index, and it is finitely generated by Schreier's lemma (augmentationKernel\_finiteIndex,
augmentationKernel\_fg, P0021/Instances.lean). The ring $\ga{\F_p}W$ is finitely generated by
\cref{thm:ejz}(d) (isFinitelyGeneratedRing\_zmod, B0080/Elementary/FG.lean) and has characteristic $p$
(charP\_monoidAlgebra, B0080/GroupRing/Nilpotent.lean), so $\EL3{\ga{\F_p}W}$ has the real property (T) by
\cref{thm:ejz}(a) with $n=3$, and so has $G$ by \cref{prop:finite-index}(b)
(hasKazhdanPropertyT\_augmentationKernel, B0080/Embedding/Chain.lean).

Let $(c_j)$ be a residual chain of $F$ with $p$-power indices. \Cref{prop:wreath-chain}(d) gives a
residual chain $(L_j)$ of $W$ with $p$-power indices such that $\psi^{-1}(L_j)=c_j$ for every $j$ and
$\bigcap_j(\psi(F)\vee L_j)=\psi(F)$. Let $c'_j=K_j=\ker\rho_{L_j}$ as in \cref{prop:kernel-chain}.
Every $c'_j$ is normal (\cref{prop:kernel-chain}(a)); its index is a power of $p$
(\cref{prop:kernel-chain}(b)), hence finite; the sequence decreases (\cref{prop:kernel-chain}(b)); and
$\bigcap_jc'_j=\{1\}$ (\cref{prop:kernel-chain}(e)). So $(c'_j)$ is a residual chain of $G$ with
$p$-power indices. By \cref{prop:kernel-chain}(c), $\iota^{-1}(c'_j)=\psi^{-1}(L_j)=c_j$. Every
$\iota(F)\vee c'_j$ contains $\iota(F)$, and an element of $\bigcap_j(\iota(F)\vee c'_j)$ lies in
$\iota(F)$ by \cref{prop:kernel-chain}(d). This proves the assertions of \cref{thm:embedding} with the
real property (T) in place of property (T) (exists\_kazhdan\_embedding, B0080/Embedding/Main.lean), and
by \cref{lem:real-complex} the group $G$ has property (T).
\end{proof}

\section{Rank transport}\label{sec:ranks}

This section shows that normalised ranks are preserved under induction along a homomorphism
(\cref{prop:induction}) and deduces \cref{thm:rank} from \cref{thm:embedding,thm:lueck}. It also
collects the rules for ranks of regular matrices over finite groups that
\cref{sec:heisenberg,sec:monomials,sec:adjacency} use.

Throughout, $k$ is a field. For an element $y$ of a ring we write $\underline y$ for the $1\times1$
matrix with entry $y$, indexed by a set $\{\ast\}$ with one element, and for a statement $P$ we write
$[P]$ for the element $1$ of the ring under consideration if $P$ holds and $0$ otherwise. Block
matrices $\begin{psmallmatrix}A&B\\C&D\end{psmallmatrix}$ and block diagonal matrices are as in
\cref{sec:conventions}; for a set $o$ and a matrix $A$, $\diag(A)_{\kappa\in o}$ is the block diagonal
matrix all of whose diagonal blocks equal $A$.

\subsection{Regular matrices}\label{sec:ranks-regular}

\begin{definition}\label{def:regular}
Let $k$ be a field, $Q$ a group, $I$ and $J$ sets and $A\in M_{I\times J}(\ga kQ)$.
\begin{enumerate}[label=(\alph*)]
\item The \emph{regular matrix} of $A$ is $\reg(A)\in M_{(I\times Q)\times(J\times Q)}(k)$ with
entries $\reg(A)\bigl((i,x),(j,y)\bigr)=A_{ij}(xy^{-1})$.
\item For $a\in\ga kQ$, $\adj a=\push{\mathrm{inv}}a$, where $\mathrm{inv}\colon Q\to Q$ is the map $g\mapsto g^{-1}$;
thus $\adj a(g)=a(g^{-1})$ for every $g\in Q$. The \emph{adjoint} of $A$ is the matrix
$\adj A\in M_{J\times I}(\ga kQ)$ with entries $(\adj A)_{ji}=\adj{(A_{ij})}$.
\end{enumerate}
\end{definition}
% Lean: regularMatrix, adjoint, coeff_mapDomain_inv (B0080/Rank/Regular.lean)

For a finite group $Q$ the product of $\ga kQ$ is $(ab)(g)=\sum_{h\in Q}a(gh^{-1})\,b(h)$. For every
group $Q$, entrywise computations show that $\reg$ respects the matrix operations: $\reg(0)=0$,
$\reg(cA)=c\reg(A)$ for $c\in k$, $\reg(1)=1$, $\reg(AB)=\reg(A)\reg(B)$ if $Q$ and the summation set
are finite (by the formula for the product), and $\reg(\adj A)=\tp{\reg(A)}$. The regular matrix of a
block matrix is the block matrix of the regular matrices, after reindexing rows and columns along the
bijections $(I\sqcup I')\times Q\to(I\times Q)\sqcup(I'\times Q)$ and
$(J\sqcup J')\times Q\to(J\times Q)\sqcup(J'\times Q)$; and $\reg(\diag(A)_{\kappa\in o})$ is
$\diag(\reg(A))_{\kappa\in o}$ after reindexing along $((i,\kappa),x)\mapsto((i,x),\kappa)$ and
$((j,\kappa),y)\mapsto((j,y),\kappa)$.
% Lean: coeff_mul_eq_sum, regularMatrix_zero, regularMatrix_smul, regularMatrix_one, regularMatrix_mul, regularMatrix_adjoint, regularMatrix_fromBlocks, regularMatrix_blockDiagonal (B0080/Rank/Regular.lean)

Three matrices over $k$ are attached to $A\in M_{I\times J}(\ga kG)$ and a normal subgroup $N$ of
$G$: the permutation image $\pim AN$ of \cref{def:normalised-rank}, in which $A$ acts through the left
action $g\cdot xN=gxN$; Lück's matrix $\matat AN$ of \cref{def:nullity}(c), whose formula defines it
for every set $J$ and in which $A$ acts by right translation of the coset argument; and, if
$f\colon G\to Q$ is a surjective homomorphism with kernel $N$, the regular matrix $\reg(\push fA)$.
Since $g\cdot y=x$ holds if and only if $x^{-1}(gN)=y^{-1}$, inverting the coset indices passes from
one of the first two to the other:
$\pim AN((i,x),(j,y))=\matat AN((i,x^{-1}),(j,y^{-1}))$ for all $i$, $j$ and $x,y\in G/N$. If
$e\colon G/N\to Q$ is the isomorphism $e(gN)=f(g)$, then $g\cdot y=x$ holds if and only if
$f(g)=e(x)e(y)^{-1}$, and hence
$\pim AN((i,x),(j,y))=\reg(\push fA)((i,e(x)),(j,e(y)))$. Finally, for every subgroup $N$ of $G$ and
every finite set $S\subseteq G$, the adjacency matrix of \cref{def:cayley-adjacency} is the
permutation image $\Adj NS(x,y)=\pim{\underline{\sum_{s\in S}\dl s}}N((\ast,x),(\ast,y))$. The survey of
Jaikin-Zapirain lets $A$ multiply row vectors over $k[G/N]$ from the right
\cite[p.~2]{JaikinZapirain2019}; this is the convention of $\matat AN$.
% Lean: smul_eq_iff_inv_mul_eq, permutationImage_eq_submatrix (B0080/Rank/Basic.lean), permutationImage_ker, cayleyAdjacency_eq (B0080/Rank/Quotient.lean), QuotientGroup.quotientKerEquivOfSurjective (Mathlib/GroupTheory/QuotientGroup/Basic.lean)

\begin{lemma}\label{lem:rank-rules}
Let $Q$ be a finite group.
\begin{enumerate}[label=(\alph*)]
\item Let $T$ and $P$ be finite sets, $X\in M_{T\times P}(\ga kQ)$ and $Z\in M_{P\times T}(\ga kQ)$ with
$ZX=1$, and $R\in M_P(\ga kQ)$. Then $\rk\reg(XRZ)=\rk\reg(R)$.
\item Let $I$ be a set and $J$ a finite set. If $I$ is finite, $X,X'\in M_I(\ga kQ)$ with $X'X=1$ and
$A\in M_{I\times J}(\ga kQ)$, then $\rk\reg(XA)=\rk\reg(A)$. If $Y,Y'\in M_J(\ga kQ)$ with $YY'=1$ and
$A\in M_{I\times J}(\ga kQ)$, then $\rk\reg(AY)=\rk\reg(A)$.
\item Let $I$ be a finite set. If $R,R'\in M_I(\ga kQ)$ and $RR'=1$, then
$\rk\reg(R)=\card I\cdot\card Q$. In particular $\rk\reg(1)=\card I\cdot\card Q$ for the identity matrix
$1\in M_I(\ga kQ)$.
\item Let $I$, $I'$, $J$, $J'$ be finite sets, $A\in M_{I\times J}(\ga kQ)$ and
$D\in M_{I'\times J'}(\ga kQ)$. Then
\[
\rk\reg\begin{psmallmatrix}A&0\\0&D\end{psmallmatrix}=\rk\reg(A)+\rk\reg(D)
=\rk\reg\begin{psmallmatrix}0&A\\D&0\end{psmallmatrix},
\]
where the second block matrix is indexed by $(I\sqcup I')\times(J'\sqcup J)$.
\item Let $J$ be a finite set. If $I$ is finite and $A\in M_{I\times J}(\ga kQ)$, then $\rk\reg(\adj A)=\rk\reg(A)$. For every set $I$, every $c\in k$ with $c\ne0$ and every $A\in M_{I\times J}(\ga kQ)$, $\rk\reg(cA)=\rk\reg(A)$.
\item Let $o$, $I$, $J$ be finite sets and $A\in M_{I\times J}(\ga kQ)$. Then
$\rk\reg(\diag(A)_{\kappa\in o})=\card o\cdot\rk\reg(A)$.
\item Let $G$ be a group, $N$ a normal subgroup of finite index of $G$, $I$ and $J$ finite sets and
$A\in M_{I\times J}(\ga kG)$. Then $\nrk NA=\card J-\nul AN$.
\item Let $G$ be a group, $f\colon G\to Q$ a surjective homomorphism, $I$ a set, $J$ a finite set and
$A\in M_{I\times J}(\ga kG)$. Then $\nrk{\ker f}A=\rk\reg(\push fA)/\card Q$.
\item Let $G$ be a group, $f\colon G\to Q$ a surjective homomorphism and $S\subseteq G$ a finite set.
Then
\[
\nark k{\ker f}S=\frac{\rk\reg\bigl(\underline{\textstyle\sum_{s\in S}\dl{f(s)}}\bigr)}{\card Q},
\]
where $\underline{\sum_{s\in S}\dl{f(s)}}$ is a $1\times1$ matrix over $\ga kQ$.
\end{enumerate}
\end{lemma}
% Lean: rank_regularMatrix_mul_mul, rank_regularMatrix_mul_left, rank_regularMatrix_mul_right, rank_regularMatrix_of_mul_eq_one, rank_regularMatrix_one, rank_regularMatrix_fromBlocks_zero_zero, rank_regularMatrix_fromBlocks_zero_diagonal, rank_regularMatrix_adjoint, rank_regularMatrix_smul, rank_regularMatrix_blockDiagonal (B0080/Rank/Regular.lean), Matrix.rank_mul_le_left, Matrix.rank_mul_le_right, Matrix.rank_transpose, Matrix.rank_mul_eq_right_of_isUnit_det (Mathlib/LinearAlgebra/Matrix/Rank.lean), Matrix.isUnit_det_of_right_inverse (Mathlib/LinearAlgebra/Matrix/NonsingularInverse.lean), smul_eq_iff_inv_mul_eq, permutationImage_eq_submatrix, normalizedRank_eq_sub (B0080/Rank/Basic.lean), permutationImage_ker, normalizedRank_ker, cayleyAdjacency_eq, normalizedAdjacencyRank_ker, mapDomain_finsetSum (B0080/Rank/Quotient.lean), QuotientGroup.quotientKerEquivOfSurjective (Mathlib/GroupTheory/QuotientGroup/Basic.lean), Matrix.rank_fromBlocks_zero_zero, Matrix.rank_blockDiagonal (Shared/LinearAlgebra/RankBlocks.lean), Lueck.rank_add_nullity, Lueck.index_cast_pos (Lueck/Nullity/Basic.lean)

\begin{proof}
By the paragraphs after \cref{def:regular}, each claim reduces to linear algebra over $k$ and to
reindexing rows and columns along bijections, which does not change ranks.

(a)--(c) Since $\reg(XRZ)=\reg(X)\reg(R)\reg(Z)$ and the rank of a product is at most the rank of each
factor, $\rk\reg(XRZ)\le\rk\reg(R)$; since $R=Z(XRZ)X$, also $\rk\reg(R)\le\rk\reg(XRZ)$. Part~(b) is
the same argument with $A=X'(XA)$ and $A=(AY)Y'$. In~(c), $\reg(R)$ is a square matrix indexed by the
finite set $I\times Q$ with the right inverse $\reg(R')$, so its determinant is a unit and
$\rk\reg(R)=\rk1=\card I\cdot\card Q$.

(d)--(f) The rank of a block diagonal matrix over $k$ is the sum of the ranks of its diagonal blocks
(\texttt{Matrix.rank\_fromBlocks\_zero\_zero}, \texttt{Matrix.rank\_blockDiagonal},
\texttt{Shared/LinearAlgebra/RankBlocks.lean});
this gives~(d) and~(f), the second
matrix of~(d) becoming $\begin{psmallmatrix}\reg(A)&0\\0&\reg(D)\end{psmallmatrix}$ when its two blocks
of columns are exchanged. Part~(e) holds because $\reg(\adj A)=\tp{\reg(A)}$, $\reg(cA)=c\reg(A)$, and
neither transposing nor multiplying by $c\ne0$ changes the rank.

(g) By the paragraph after \cref{def:regular}, $\pim AN$ and $\matat AN$ have the same rank. The
rank-nullity theorem (\texttt{Lueck.rank\_add\_nullity}, \texttt{Lueck/Nullity/Basic.lean}) gives
$\rk\matat AN+(\text{nullity of $A$ at $N$})=\card J\cdot\idx GN$, and dividing by the positive
integer $\idx GN$ (\texttt{Lueck.index\_cast\_pos},
\texttt{Lueck/Nullity/Basic.lean}) gives $\nrk NA+\nul AN=\card J$.

(h) By the first isomorphism theorem $\idx G{\ker f}=\card Q$, and by the paragraph after
\cref{def:regular} $\pim A{\ker f}$ is a reindexing of $\reg(\push fA)$, whose column index set
$J\times Q$ is finite.

(i) Since $\Adj{\ker f}S$ is a reindexing of $\pim{\underline{\sum_{s\in S}\dl s}}{\ker f}$, the
normalised adjacency rank equals $\nrk{\ker f}{\underline{\sum_{s\in S}\dl s}}$, and~(h) with
$I=J=\{\ast\}$ gives the claim, as $\push f\sum_{s\in S}\dl s=\sum_{s\in S}\dl{f(s)}$ by additivity of
$\push f$ on finite sums.
\end{proof}

\subsection{Induction along a homomorphism}\label{sec:ranks-induction}

Let $F$ and $G$ be groups, $\iota\colon F\to G$ a homomorphism, not necessarily injective, and $N$ a
normal subgroup of $G$. We write $N_F=\iota^{-1}(N)$, a normal subgroup of $F$, and
$\pi\colon F/N_F\to G/N$ for the homomorphism $\pi(\gamma N_F)=\iota(\gamma)N$, which is well defined
because $\iota(N_F)\subseteq N$. Let $R=\pi(F/N_F)$, a subgroup of $G/N$, and let $(G/N)/R$ be the set of
left cosets $qR$, $q\in G/N$; $R$ need not be normal in $G/N$. For a matrix $A$ over $\ga kF$,
$\push\iota A$ is the matrix over $\ga kG$ obtained by applying $\push\iota$ to every entry.

\begin{proposition}\label{prop:induction}
In this notation, let $I$ be a set, $J$ a finite set and $A\in M_{I\times J}(\ga kF)$.
\begin{enumerate}[label=(\alph*)]
\item $\pi$ is injective.
\item There is a $k$-linear isomorphism from the kernel of $\indm{\push\iota A}N$ onto the space of
functions from $(G/N)/R$ to the kernel of $\indm A{N_F}$.
\item If $N$ has finite index in $G$, then
\begin{align*}
(\text{nullity of $\push\iota A$ at $N$})&=\card{(G/N)/R}\cdot(\text{nullity of $A$ at $N_F$}),\\
\idx GN&=\card{(G/N)/R}\cdot\idx F{N_F},\\
\nul{\push\iota A}N&=\nul A{N_F},
\end{align*}
and, if moreover $I$ is finite, $\nrk N{\push\iota A}=\nrk{N_F}A$.
\item Let $p$ be a prime, $r,a,b\in\N$, $F=\Free r$, $M\in M_{a\times b}(\ga{\F_p}{\Free r})$, $(c_j)$ a
residual chain of $\Free r$ and $(d_j)$ a residual chain of $G$ with $\iota^{-1}(d_j)=c_j$ for every
$j\in\N$. Then $\nrk{d_j}{\push\iota M}=b-\nul M{c_j}$ for every $j\in\N$.
\end{enumerate}
\end{proposition}
% Lean: quotientMap, quotientMap_mk, quotientMap_injective, coset_mul_eq, out_inv_mul_mem, cosetCoordinate, quotientMap_cosetCoordinate, cosetCoordinate_mul, cosetCoordinate_out_mul, kernelEquiv, nullity_map, index_eq_card_mul_index, normalizedNullity_map, normalizedRank_map (B0080/Rank/Subgroup.lean), Subgroup.card_eq_card_quotient_mul_card_subgroup (Mathlib/GroupTheory/Coset/Card.lean), isResidualChain_term, normalizedRank_map_chain (B0080/Rank/ChainDependence.lean), Lueck.mem_kernel (Lueck/Nullity/Basic.lean), Lueck.pair_mapDomain (Lueck/Nullity/Scalars.lean)

\begin{proof}
(a) If $\pi(\gamma N_F)=1$, then $\iota(\gamma)\in N$, so $\gamma\in N_F$ and $\gamma N_F=1$.

(b) For every coset $r\in(G/N)/R$ we fix an element $\out(r)\in G/N$ with $\out(r)R=r$. If
$q,x\in G/N$ and $x\in R$, then $(qx)R=qR$, since $q^{-1}(qx)=x\in R$. For $q\in G/N$ we have
$\out(qR)^{-1}q\in R$, and by~(a) there is a unique $\theta(q)\in F/N_F$ with
\[
\pi(\theta(q))=\out(qR)^{-1}q.
\]
For $q\in G/N$ and $\gamma\in F$ we have $\theta(q\,\iota(\gamma)N)=\theta(q)\,\gamma N_F$: since
$\iota(\gamma)N\in R$, the cosets of $q\,\iota(\gamma)N$ and of $q$ agree, so both sides have the image
$\out(qR)^{-1}q\,\iota(\gamma)N$ under the injective map $\pi$. For $r\in(G/N)/R$ and $z\in F/N_F$ we have
$\theta(\out(r)\pi(z))=z$: the coset of $\out(r)\pi(z)$ is $\out(r)R=r$, so the image of the left side
under $\pi$ is $\out(r)^{-1}\out(r)\pi(z)=\pi(z)$.

By \cref{def:nullity}(a) (\texttt{Lueck.mem\_kernel}, \texttt{Lueck/Nullity/Basic.lean}), a function
$f\colon J\times G/N\to k$ lies in the kernel of $\indm{\push\iota A}N$ if and only if
$\sum_{j\in J}\sum_{\gamma'\in\supp\push\iota A_{ij}}(\push\iota A_{ij})(\gamma')f(j,q\gamma')=0$ for all
$i\in I$ and $q\in G/N$. Since the sum of the coefficients of $\push\iota a$ against a function $w$ on
$G$ is the sum of the coefficients of $a$ against $w\circ\iota$ (\texttt{Lueck.pair\_mapDomain},
\texttt{Lueck/Nullity/Scalars.lean}), this condition reads
\begin{equation}\label{eq:ranks-kernel}
\sum_{j\in J}\sum_{\gamma\in\supp A_{ij}}A_{ij}(\gamma)\,f\bigl(j,q\,\iota(\gamma)N\bigr)=0
\qquad(i\in I,\ q\in G/N).
\end{equation}
For $f$ in the kernel of $\indm{\push\iota A}N$ and $r\in(G/N)/R$ let
$\Theta(f)(r)\colon J\times F/N_F\to k$ be the function $(j,z)\mapsto f(j,\out(r)\pi(z))$. It lies in the
kernel of $\indm A{N_F}$: for $i\in I$ and $z\in F/N_F$, since $\pi(z\gamma N_F)=\pi(z)\iota(\gamma)N$,
\[
\sum_{j\in J}\sum_{\gamma\in\supp A_{ij}}A_{ij}(\gamma)\,\Theta(f)(r)(j,z\gamma N_F)
=\sum_{j\in J}\sum_{\gamma\in\supp A_{ij}}A_{ij}(\gamma)\,f\bigl(j,\out(r)\pi(z)\,\iota(\gamma)N\bigr),
\]
which is the left side of~\eqref{eq:ranks-kernel} at $q=\out(r)\pi(z)$ and hence $0$. Conversely, for a
function $\Lambda$ from $(G/N)/R$ to the kernel of $\indm A{N_F}$ let
$\Psi(\Lambda)\colon J\times G/N\to k$ be $(j,q)\mapsto\Lambda(qR)(j,\theta(q))$. It satisfies
\eqref{eq:ranks-kernel}: since the coset of $q\,\iota(\gamma)N$ is $qR$ and
$\theta(q\,\iota(\gamma)N)=\theta(q)\gamma N_F$, the left side of~\eqref{eq:ranks-kernel} for $\Psi(\Lambda)$
at $(i,q)$ is
$\sum_{j\in J}\sum_{\gamma\in\supp A_{ij}}A_{ij}(\gamma)\,\Lambda(qR)(j,\theta(q)\gamma N_F)$, the kernel
condition of $\Lambda(qR)$ at $(i,\theta(q))$, which is $0$. Both $\Theta$ and $\Psi$ are $k$-linear, as
they only evaluate functions at given points. They are inverse to each other:
$\Psi(\Theta(f))(j,q)=f\bigl(j,\out(qR)\pi(\theta(q))\bigr)=f(j,\out(qR)\out(qR)^{-1}q)=f(j,q)$, and
$\Theta(\Psi(\Lambda))(r)(j,z)=\Lambda\bigl((\out(r)\pi(z))R\bigr)\bigl(j,\theta(\out(r)\pi(z))\bigr)=\Lambda(r)(j,z)$
by the facts on cosets. So $\Theta$ is the required isomorphism.

(c) Let $N$ have finite index. Then $G/N$ and $(G/N)/R$ are finite, and $F/N_F$ is finite because $\pi$
is injective. The target of the isomorphism of~(b) is the space of functions from the finite set
$(G/N)/R$ to the kernel of $\indm A{N_F}$, whose dimension is $\card{(G/N)/R}$ times the dimension of that
kernel; this gives the first equation. By Lagrange's theorem,
$\card{G/N}=\card{(G/N)/R}\cdot\card R$, and $\card R=\card{F/N_F}$ because $\pi$ is injective; this gives
the second equation. Dividing the first by the second and cancelling the positive integer
$\card{(G/N)/R}$ gives $\nul{\push\iota A}N=\nul A{N_F}$. If $I$ is finite, \cref{lem:rank-rules}(g),
applied to $\push\iota A$ at $N$ and to $A$ at the normal subgroup $N_F$ of finite index of $F$, gives
$\nrk N{\push\iota A}=\card J-\nul{\push\iota A}N=\card J-\nul A{N_F}=\nrk{N_F}A$.

(d) A residual chain in the sense of the library \texttt{Lueck}, as used in \cref{thm:lueck}, is a
sequence of subgroups together with the four properties of \cref{def:residual-chain}, so the two notions
agree. Fix $j$. The subgroup $d_j$ is normal and of finite index in $G$, so by~(c) with $N=d_j$ and by
\cref{lem:rank-rules}(g), applied to $M$ at $c_j=\iota^{-1}(d_j)$ with the column set $\nset b$,
$\nrk{d_j}{\push\iota M}=\nrk{c_j}M=b-\nul M{c_j}$.
\end{proof}

\subsection{The proof of \texorpdfstring{\cref{thm:rank}}{Theorem 1.3}}\label{sec:ranks-proof}

\begin{proof}[Proof of \cref{thm:rank}]
Let $p$ be a prime. By \cref{thm:lueck} with $k=\F_p$ there are $r,a,b\in\N$ and
$M\in M_{a\times b}(\ga{\F_p}{\Free r})$ with properties (i), (ii) and (iii) of \cref{thm:lueck}: there
are residual chains $(c^1_j)$ and $(c^2_j)$ of $\Free r$ with $p$-power indices and $L_1\in\R$ with
$L_1\ge1$ such that $\nul M{c^1_j}\to L_1$, $\nul M{c^1_j}\ge1$ for every $j$ and $\nul M{c^2_j}\to0$;
and for every $\varepsilon>0$ there are a residual chain $(c^3_j)$ of $\Free r$ with $p$-power indices
and $L_3\in\R$ with $0<L_3<\varepsilon$ and $\nul M{c^3_j}\to L_3$.

The free group $\Free r$ is finitely generated, by its $r$ generators. By \cref{thm:embedding}, applied
to $p$ and $\Free r$, there are a finitely generated group $G$ with property (T) and a homomorphism
$\iota\colon\Free r\to G$ such that every residual chain of $\Free r$ with $p$-power indices is the
preimage under $\iota$, term by term, of a residual chain of $G$ with $p$-power indices. This gives
residual chains $(d^1_j)$ and $(d^2_j)$ of $G$ with $p$-power indices such that
$\iota^{-1}(d^1_j)=c^1_j$ and $\iota^{-1}(d^2_j)=c^2_j$ for every $j$. Put
$A=\push\iota M\in M_{a\times b}(\ga{\F_p}G)$. By \cref{prop:induction}(d),
\[
\nrk{d^2_j}A=b-\nul M{c^2_j}\quad\text{and}\quad\nrk{d^1_j}A=b-\nul M{c^1_j}\qquad(j\in\N).
\]

For the first assertion put $c_j=d^2_j$ and $c'_j=d^1_j$. Then $\nrk{c_j}A\to b-0=b$;
$\nrk{c'_j}A\le b-1$ for every $j$, because $\nul M{c^1_j}\ge1$; and $\nrk{c'_j}A\to b-L_1$.

For~(a) put $c_j=d^1_j\cap d^2_j$, $c'_j=d^1_j$ and $L=b-L_1$; clearly $c_j\le c'_j$, which is~(ii).
The intersection of two residual chains is a residual chain (\texttt{IsResidualChain.inf},
\texttt{B0080/Chains/Basic.lean}), and the index of the intersection of two normal subgroups of
$p$-power index is a power of $p$ (\texttt{exists\_index\_inf}, \texttt{B0080/Chains/Basic.lean}); so
$(c_j)$ is a residual chain of $G$ with $p$-power indices. Since $\iota^{-1}(c_j)=c^1_j\cap c^2_j$,
\cref{prop:induction}(c) and \cref{lem:rank-rules}(g) give $\nrk{c_j}A=b-\nul M{c^1_j\cap c^2_j}$.
The index of $c^1_j\cap c^2_j$ in $\Free r$ is a power of $p$, hence so is its index in $c^2_j$
(\texttt{exists\_relIndex\_of\_le}, \texttt{B0080/Chains/Basic.lean}), and, since normalised nullities
are nonnegative (\texttt{Lueck.normalizedNullity\_nonneg}, \texttt{Lueck/Nullity/Basic.lean}),
\cref{lem:nullity-monotone} gives $0\le\nul M{c^1_j\cap c^2_j}\le\nul M{c^2_j}\to0$; so $\nrk{c_j}A\to b$. Together with the
properties of $(c'_j)$ shown above and $L=b-L_1\le b-1$ this proves~(iii). If $G$ were finite, every
residual chain of $G$ would equal $\{1\}$ from some term on, since each of the finitely many elements
$g\ne1$ lies outside its terms from some index on (\texttt{eventually\_eq\_bot},
\texttt{P0021/Chains.lean}); then the limit $b$ of $\nrk{c_j}A$ would be $\nrk{\{1\}}A$, while
$\nrk{\{1\}}A=\nrk{c'_j}A\le b-1$ for large $j$ (\texttt{infinite\_of\_gap},
\texttt{P0021/Chains.lean}). So $G$ is infinite, and with the properties of $G$ above this is~(i).
For~(iv) let $\varepsilon>0$, take $(c^3_j)$ and $L_3$ as above, and let $(c''_j)$ be a residual chain
of $G$ with $p$-power indices and $\iota^{-1}(c''_j)=c^3_j$ for every $j$. By
\cref{prop:induction}(d), $\nrk{c''_j}A=b-\nul M{c^3_j}\to b-L_3=:L''$, and $b-\varepsilon<L''<b$.

For~(b) take $G$, $a$, $b$, $A$, $(c_j)$ and $(c'_j)$ of the first assertion. For every ring
homomorphism $f\colon k_0\to K$ of fields, every group $H$, finite sets $I$ and $J$, every
$B\in M_{I\times J}(\ga{k_0}H)$ and every normal subgroup $N$ of finite index of $H$, the matrix $B_f$
obtained by mapping every coefficient of $B$ along $f$ satisfies $\nrk N{B_f}=\nrk NB$
(\texttt{normalizedRank\_extendScalars}, \texttt{P0021/Corollaries.lean}), since this changes no
nullity (\texttt{Lueck.nullity\_transport}, \texttt{Lueck/Nullity/Scalars.lean}) and
$\nrk NB=\card J-\nul BN$ (\cref{lem:rank-rules}(g)). With $f$ the ring homomorphism $\F_p\to k$ and
$N=c_j$ or $N=c'_j$, this gives $\nrk{c_j}{A_k}=\nrk{c_j}A$ and $\nrk{c'_j}{A_k}=\nrk{c'_j}A$ for every
$j$, and (b) follows from the first assertion.
\end{proof}

\section{A finite-group encoding of matrices as adjacency operators}\label{sec:encoding}

\subsection{The Heisenberg group over \texorpdfstring{$\F_2$}{F\_2}}\label{sec:heisenberg}

This section computes ranks of regular matrices over the group algebra of a product $Q\times\Heis d$,
where $\Heis d$ is a finite Heisenberg group over $\F_2$. Over a field in which $2\ne0$, an explicit change
of basis splits the left regular representation of $\Heis d$ into copies of its Schrödinger
representation $\rho$ and the regular representation of $\F_2^d\times\F_2^d$ (\cref{prop:wedderburn}), and
\cref{prop:heisenberg-rank} turns this into a rank formula with one term for each of the two components.
Throughout, $d$ is a finite set, and for $i\in d$ we write $e_i\in\F_2^d$ for the function with $e_i(i)=1$ and
$e_i(j)=0$ for $j\ne i$. The bracket $[P]$, the $1\times1$ matrices $\underline y$ and the block
matrices $\diag(A)_{\kappa\in o}$ are as in \cref{sec:ranks}.

\subsubsection{The group}\label{sec:heisenberg-group}

\begin{definition}\label{def:heisenberg}
Let $d$ be a finite set and $k$ a commutative ring. We write $V=\F_2^d$ for the set of functions
$d\to\F_2$ with pointwise addition, $v=\card V$ for its order, and $\dotp uw=\sum_{i\in d}u_iw_i\in\F_2$ for
$u,w\in V$.
\begin{enumerate}[label=(\alph*)]
\item The set $\Heis d$ consists of the triples $c=(c.\varepsilon,c.x,c.z)$ with $c.\varepsilon\in\F_2$ and
$c.x,c.z\in V$. Its product, unit and inverse are
\begin{align*}
(\varepsilon,x,z)(\varepsilon',x',z')&=(\varepsilon+\varepsilon'+\dotp z{x'},\ x+x',\ z+z'),\\
1&=(0,0,0),\\
(\varepsilon,x,z)^{-1}&=(\varepsilon+\dotp zx,\ x,\ z).
\end{align*}
\item For $a\in\F_2$ we put $(-1)^a=1\in k$ if $a=0$ and $(-1)^a=-1\in k$ if $a=1$.
\item For $c\in\Heis d$ the matrix $\rho(c)\in M_V(k)$ has the entries
\[
\rho(c)_{u,w}=[u=w+c.x]\cdot(-1)^{c.\varepsilon+\dotp{c.z}w}\qquad(u,w\in V).
\]
We call $c\mapsto\rho(c)$ the \emph{Schrödinger representation}; the ring $k$ is not shown in the
notation, as it is always clear from the context.
\end{enumerate}
\end{definition}
% Lean: HeisenbergGroup, HeisenbergGroup.mul_phase, HeisenbergGroup.mul_x, HeisenbergGroup.mul_z, HeisenbergGroup.one_phase, HeisenbergGroup.one_x, HeisenbergGroup.one_z, HeisenbergGroup.inv_phase, HeisenbergGroup.inv_x, HeisenbergGroup.inv_z, negOnePow, heisenbergRepresentation, heisenbergRepresentation_apply (B0080/Heisenberg/Group.lean)

\begin{lemma}\label{lem:heisenberg-group}
Let $d$ be a finite set and $k$ a commutative ring.
\begin{enumerate}[label=(\alph*)]
\item The set $\Heis d$ with the product, unit and inverse of \cref{def:heisenberg}(a) is a group, and
$\card{\Heis d}=2v^2$.
\item If $d$ is nonempty, then $\Heis d$ is generated by the set $\{c\in\Heis d : c.x\ne0\}$.
\item $(-1)^0=1$, $(-1)^1=-1$, and $(-1)^{a+b}=(-1)^a(-1)^b$ for all $a,b\in\F_2$.
\item The map $\rho\colon\Heis d\to M_V(k)$ is a homomorphism of monoids: $\rho(1)=1$ and
$\rho(cc')=\rho(c)\rho(c')$ for all $c,c'\in\Heis d$.
\item $\rho(c^{-1})=\tp{\rho(c)}$ for every $c\in\Heis d$.
\item If $k$ is an integral domain and $2\ne0$ in $k$, then for every $w\in V$
\[
\sum_{u\in V}(-1)^{\dotp uw}=
\begin{cases}v\cdot1_k&\text{if }w=0,\\0&\text{otherwise.}\end{cases}
\]
\item If $k$ is an integral domain and $2\ne0$ in $k$, then for all $a,b\in V$ and $\varepsilon\in\F_2$
\[
\sum_{u\in V}\rho\bigl((\varepsilon+\dotp ub,\ a+b,\ u)\bigr)
=\bigl((-1)^\varepsilon v\bigr)\,\Eu ab1.
\]
\end{enumerate}
\end{lemma}
% Lean: zmod_two_cases, vector_add_self, HeisenbergGroup.equivProd, HeisenbergGroup.instGroup, HeisenbergGroup.card_eq, HeisenbergGroup.closure_x_ne_zero, negOnePow_zero, negOnePow_one, negOnePow_add, heisenbergRepresentation, heisenbergRepresentation_inv, sum_negOnePow_dotProduct, sum_heisenbergRepresentation (B0080/Heisenberg/Group.lean), heisenbergGroup_group, heisenbergGroup_group_eq (P0021/Instances.lean)

\begin{proof}
Every element of $\F_2$ is $0$ or $1$, and $u+u=0$ for every $u\in V$; we use both without mention.
(a) The axioms are checked componentwise: associativity in the first component reduces to the additivity of
the dot product in each argument, and every component of $c^{-1}c$ is an element added to itself. The map
$c\mapsto(c.\varepsilon,c.x,c.z)$ is a bijection onto $\F_2\times V\times V$, which gives the order.
(b) Choose $i\in d$ and let $e=(0,e_i,0)$. If $c.x=0$, then
$(ce).x=e_i\ne0$ and $c=(ce)e^{-1}$.
(c) Of the four cases only $a=b=1$ needs a word: $a+b=0$ and $(-1)(-1)=1$.
(d) The entry of $\rho(1)$ at $(u,w)$ is $[u=w]$. In $(\rho(c)\rho(c'))_{u,w}$ only the term with middle index $w+c'.x$ survives; its condition on $u$ is
that of $\rho(cc')_{u,w}$, and the two signs agree by~(c) and the additivity of the dot product.
(e) The condition $u=w+c.x$ is equivalent to $w=u+c.x$, and then
$\dotp{c.z}u=\dotp{c.z}w+\dotp{c.z}{c.x}$, which is the additional phase of $c^{-1}$; otherwise both entries are $0$.
(f) For $w=0$ every term is $1$. For $w\ne0$ choose $i$ with $w(i)=1$. The bijection $u\mapsto u+e_i$ of $V$ multiplies every term by
$-1$, so the sum $\sigma$ satisfies $2\sigma=0$, and $\sigma=0$ since $k$ is an integral domain with $2\ne0$.
(g) Both sides have the entry $0$ at $(x,y)$ unless $x=y+a+b$ (for the right side, since $a=b+a+b$). If
$x=y+a+b$, then by~(c) the entry of the left side is
$(-1)^\varepsilon\sum_u(-1)^{\dotp u{(b+y)}}$. By~(f) this is $(-1)^\varepsilon v$ if $y=b$, in which case
$x=a$, and $0$ otherwise; this is the entry of the right side.
\end{proof}

\subsubsection{The decomposition of the regular representation}\label{sec:heisenberg-decomposition}

Let $\mathcal T=(V\times V)\sqcup(V\times V)$, and write $\mathrm{in}_1(a,b)$ and $\mathrm{in}_2(w)$ for the
elements of the first and of the second copy of $V\times V$ in $\mathcal T$. In $\diag(A)_{\kappa\in V}$ the
index $(a,b)$ is the row $a$ of the copy $b$.

\begin{definition}\label{def:wedderburn-matrices}
Let $k$ be a field and $d$ a finite set.
\begin{enumerate}[label=(\alph*)]
\item The matrix $D\in M_{\mathcal T\times\Heis d}(k)$ has the entries
\[
D(\mathrm{in}_1(a,b),c)=\rho(c)_{a,b},\qquad D(\mathrm{in}_2(w),c)=[(c.x,c.z)=w].
\]
\item If $2\ne0$ in $k$, the matrix $D^-\in M_{\Heis d\times\mathcal T}(k)$ has the entries
\[
D^-(c,\mathrm{in}_1(a,b))=[c.x=a+b]\cdot(-1)^{c.\varepsilon+\dotp{c.z}b}\cdot(2v)^{-1},\qquad
D^-(c,\mathrm{in}_2(w))=[(c.x,c.z)=w]\cdot2^{-1}.
\]
\item For $c\in\Heis d$, the matrix $L(c)\in M_{\Heis d}(k)$ has the entries $L(c)_{a,b}=[a=cb]$.
\item For $u,w\in V$, the matrix $\Tr uw\in M_{V\times V}(k)$ has the entries
$\Tr uw_{t,t'}=[t=(u,w)+t']$.
\item For $c\in\Heis d$, the matrix $B(c)\in M_{\mathcal T}(k)$ is
$B(c)=\begin{psmallmatrix}\diag(\rho(c))_{\kappa\in V}&0\\0&\Tr{c.x}{c.z}\end{psmallmatrix}$.
\end{enumerate}
\end{definition}
% Lean: decompositionMatrix, decompositionInverse, leftRegularMatrix, translationMatrix, blockMatrix (B0080/Heisenberg/Decomposition.lean)

\begin{proposition}\label{prop:wedderburn}
Let $k$ be a field and $d$ a finite set.
\begin{enumerate}[label=(\alph*)]
\item $\Tr00=1$.
\item If $2\ne0$ in $k$, then $v\cdot1_k\ne0$.
\item If $2\ne0$ in $k$, then $D^-D=1$ in $M_{\Heis d}(k)$ and $DD^-=1$ in $M_{\mathcal T}(k)$.
\item For every $c_0\in\Heis d$, $D\,L(c_0)=B(c_0)\,D$.
\item If $2\ne0$ in $k$, then $D\,L(c_0)\,D^-=B(c_0)$ for every $c_0\in\Heis d$.
\end{enumerate}
\end{proposition}
% Lean: translationMatrix_zero, vector_add_eq_zero_iff, natCast_card_ne_zero, decompositionInverse_mul_first, decompositionInverse_mul_second, decompositionInverse_mul, card_decompositionIndex, decompositionMatrix_mul_inverse, decompositionMatrix_mul_leftRegularMatrix, decompositionMatrix_mul_mul_inverse (B0080/Heisenberg/Decomposition.lean), Matrix.mul_eq_one_comm_of_equiv (Mathlib/Data/Matrix/Mul.lean), Fintype.card_fun (Mathlib/Data/Fintype/BigOperators.lean)

\begin{proof}
(a) is immediate from the definition, and (b) holds because $v=2^{\card d}$ and $2\ne0$ in the field $k$.

(c) For $u,w\in V$ we have $u+w=0$ if and only if $u=w$. Let $c,c'\in\Heis d$. The entry of $D^-D$ at
$(c,c')$ is $\Sigma_1+\Sigma_2$, the sums over the first and over the second copy of $V\times V$ in
$\mathcal T$. In $\Sigma_1=\sum_{(a,b)}D^-(c,\mathrm{in}_1(a,b))\,\rho(c')_{a,b}$ only $a=b+c'.x$ contributes,
and then $a+b=c'.x$. Hence $\Sigma_1=0$ if $c.x\ne c'.x$, and otherwise, by \cref{lem:heisenberg-group}(c),
\[
\Sigma_1=(-1)^{c.\varepsilon+c'.\varepsilon}(2v)^{-1}\sum_{b\in V}(-1)^{\dotp b{(c.z+c'.z)}}.
\]
By \cref{lem:heisenberg-group}(f), applied in the integral domain $k$, and by~(b),
$\Sigma_1=[c.x=c'.x\text{ and }c.z=c'.z]\cdot(-1)^{c.\varepsilon+c'.\varepsilon}\cdot2^{-1}$. In $\Sigma_2$ only
$w=(c.x,c.z)$ contributes, so $\Sigma_2=[c.x=c'.x\text{ and }c.z=c'.z]\cdot2^{-1}$. If
$(c.x,c.z)\ne(c'.x,c'.z)$, the entry is $0$ and $c\ne c'$. Otherwise the sum $\Sigma_1+\Sigma_2=\bigl((-1)^{c.\varepsilon+c'.\varepsilon}+1\bigr)2^{-1}$ is $1$ if
$c.\varepsilon=c'.\varepsilon$, that is, if $c=c'$, and $0$ otherwise. Hence $D^-D=1$. By
\cref{lem:heisenberg-group}(a), $\card{\Heis d}=2v^2=\card{\mathcal T}$; after reindexing the rows of $D$ and
the columns of $D^-$ along a bijection $\mathcal T\to\Heis d$, the matrix $D^-$ is a left inverse of a square
matrix over a field, hence also a right inverse, and reindexing back gives $DD^-=1$.

(d) For $t\in\mathcal T$ and $c'\in\Heis d$, $(D\,L(c_0))(t,c')=D(t,c_0c')$. For $t=\mathrm{in}_1(a,b)$ this
is $\rho(c_0c')_{a,b}$, and $(B(c_0)D)(\mathrm{in}_1(a,b),c')=\sum_{a'\in V}\rho(c_0)_{a,a'}\rho(c')_{a',b}$,
the same by \cref{lem:heisenberg-group}(d). For $t=\mathrm{in}_2(w)$ both sides are
$[w=(c_0.x+c'.x,\ c_0.z+c'.z)]$, by \cref{def:heisenberg}(a) on the left and by the definition of
$\Tr{c_0.x}{c_0.z}$ on the right.

(e) By~(d) and~(c), $D\,L(c_0)\,D^-=B(c_0)\,D\,D^-=B(c_0)$.
\end{proof}

\subsubsection{The rank formula}\label{sec:heisenberg-rank}

Let $k$ be a field and $Q$ a group. For a matrix $X$ over $k$ we write $\widetilde X$ for the matrix over
$\ga kQ$ obtained by applying $\lambda\mapsto\lambda\dl1$ to every entry; the entries of $\widetilde X$ are
central in $\ga kQ$, $\widetilde{XY}=\widetilde X\,\widetilde Y$ and $\widetilde1=1$. For
$y\in\ga k{Q\times\Heis d}$ and $c\in\Heis d$, the \emph{component} $y_c\in\ga kQ$ is the element with the
coefficients $y_c(q)=y(q,c)$ for $q\in Q$.

\begin{proposition}\label{prop:heisenberg-rank}
Let $k$ be a field, $Q$ a group and $d$ a finite set. For $y\in\ga k{Q\times\Heis d}$ put
\[
\rho(y)=\sum_{c\in\Heis d}y_c\,\widetilde{\rho(c)}\in M_V(\ga kQ),\qquad
\tau(y)=\sum_{c\in\Heis d}y_c\,\widetilde{\Tr{c.x}{c.z}}\in M_{V\times V}(\ga kQ).
\]
\begin{enumerate}[label=(\alph*)]
\item If $2\ne0$ in $k$ and $Q$ is finite, then for every $y\in\ga k{Q\times\Heis d}$
\[
\rk\reg(\underline y)=v\cdot\rk\reg(\rho(y))+\rk\reg(\tau(y)),
\]
where $\reg$ is the regular matrix of \cref{def:regular}, over $\ga k{Q\times\Heis d}$ on the left and over
$\ga kQ$ on the right.
\item Let $s$ be a finite set, $(q_i,c_i)_{i\in s}$ a family of elements of $Q\times\Heis d$ and
$y=\sum_{i\in s}\dl{(q_i,c_i)}$. Then
\[
\rho(y)=\sum_{i\in s}\dl{q_i}\,\widetilde{\rho(c_i)},\qquad
\tau(y)=\sum_{i\in s}\dl{q_i}\,\widetilde{\Tr{c_i.x}{c_i.z}}.
\]
\end{enumerate}
\end{proposition}
% Lean: component, coeff_component, heisenbergImage, translationImage, heisenbergRegularMatrix, map_mul_smul_map_mul, heisenbergRegularMatrix_eq_sum, sum_smul_blockMatrix, regularMatrix_eq_submatrix, rank_regularMatrix_heisenberg, component_single, component_sum, sum_component_smul, heisenbergImage_sum, translationImage_sum (B0080/Heisenberg/Decomposition.lean)

\begin{proof}
(a) Let $Y\in M_{\Heis d}(\ga kQ)$ have the entries $Y_{c,c'}=y_{cc'^{-1}}$.

Step 1. The entry of $\reg(\underline y)$ at $((\ast,(q,c)),(\ast,(q',c')))$ and the entry of $\reg(Y)$ at
$((c,q),(c',q'))$ are both $y(qq'^{-1},cc'^{-1})$. So $\reg(\underline y)$ arises from $\reg(Y)$ by
reindexing rows and columns along the bijection $(\ast,(q,c))\mapsto(c,q)$, and
$\rk\reg(\underline y)=\rk\reg(Y)$.

Step 2. $Y=\sum_{c\in\Heis d}y_c\widetilde{L(c)}$, since for given $a,b\in\Heis d$ the only $c$ with $a=cb$
is $c=ab^{-1}$.

Step 3. For matrices $X$, $N$, $Z$ over $k$ of compatible finite sizes and $r\in\ga kQ$ we have
$\widetilde X\,(r\widetilde N)\,\widetilde Z=r\,\widetilde{XNZ}$, because the entries of $\widetilde X$ commute
with $r$. With Step 2 and \cref{prop:wedderburn}(e) this gives
\[
\widetilde D\,Y\,\widetilde{D^-}=\sum_{c\in\Heis d}y_c\,\widetilde{D\,L(c)\,D^-}
=\sum_{c\in\Heis d}y_c\,\widetilde{B(c)}
=\begin{pmatrix}\diag(\rho(y))_{\kappa\in V}&0\\0&\tau(y)\end{pmatrix},
\]
the last equality blockwise by the definitions of $B(c)$, $\rho(y)$ and $\tau(y)$.

Step 4. By \cref{prop:wedderburn}(c), $\widetilde{D^-}\,\widetilde D=\widetilde{D^-D}=1$. By
\cref{lem:rank-rules}(a), applied with $X=\widetilde D$, $Z=\widetilde{D^-}$ and $R=Y$, by Step 3 and by
\cref{lem:rank-rules}(d) and~(f),
\[
\rk\reg(Y)=\rk\reg\bigl(\widetilde DY\widetilde{D^-}\bigr)
=\rk\reg\bigl(\diag(\rho(y))_{\kappa\in V}\bigr)+\rk\reg(\tau(y))
=v\cdot\rk\reg(\rho(y))+\rk\reg(\tau(y)).
\]
Together with Step 1 this proves~(a).

(b) The map $y\mapsto y_c$ is additive, and the component of $\dl{(q,c')}$ at $c$ is $\dl q$ if $c'=c$ and
$0$ otherwise; hence $y_c=\sum_{i\in s}[c_i=c]\,\dl{q_i}$. Inserting this into the definitions of $\rho(y)$
and $\tau(y)$ and exchanging the two finite sums, for each $i$ only $c=c_i$ contributes.
\end{proof}

\subsection{Matrices as sums of signed monomials}\label{sec:monomials}

We first express an arbitrary matrix over $\ga{\Z/p}F$ as a sum of group-labelled matrix units, allowing
repeated positions. We then replace it by a larger matrix with signed group elements in distinct positions.
Both steps, with the rank of a symmetrised matrix, form \cref{lem:linearisation-rank}, which the proofs of
\cref{prop:adjacency-rank} and \cref{thm:cayley} use.

We use the indicator $[P]$ of \cref{sec:ranks}, the entry matrices $\ent$ and the block matrices of
\cref{sec:conventions}, and $\reg$ and $\adj A$ of \cref{def:regular}. For sets $I$ and $J$ we write
$\mathrm{in}_1\colon I\to I\sqcup J$ and $\mathrm{in}_2\colon J\to I\sqcup J$ for the two inclusions. For a
monoid $F$ and a commutative ring $k$, the monoid algebra $\ga kF$ and its elements $c\dl h$ are defined by the
formulas of \cref{sec:conventions}.

\subsubsection{Monomial decompositions and linearisation}\label{sec:monomials-linear}

Let $I$, $J$ and $E_0$ be sets and $i_0\colon E_0\to I$, $j_0\colon E_0\to J$ maps. We write
$\ME=E_0\sqcup E_0\sqcup E_0$ and $e_1$, $e_2$, $e_3$ for the copies of $e\in E_0$ in the first, second and
third summand, and define $\erow_{i_0}\colon\ME\to I\sqcup E_0$, $\ecol_{j_0}\colon\ME\to J\sqcup E_0$ and
$\esgn\colon\ME\to\F_2$ by
\[
\begin{array}{lll}
\erow_{i_0}(e_1)=i_0(e)\in I,&\erow_{i_0}(e_2)=e\in E_0,&\erow_{i_0}(e_3)=e\in E_0,\\
\ecol_{j_0}(e_1)=e\in E_0,&\ecol_{j_0}(e_2)=j_0(e)\in J,&\ecol_{j_0}(e_3)=e\in E_0,\\
\esgn(e_1)=0,&\esgn(e_2)=1,&\esgn(e_3)=0.
\end{array}
\]
For a set $H$ with a multiplication, $\tau\in H$ and a map $\gamma\colon E_0\to H$, the map
$\elab_{\tau,\gamma}\colon\ME\to H$ is given by $\elab_{\tau,\gamma}(e_1)=\elab_{\tau,\gamma}(e_3)=\tau$ and
$\elab_{\tau,\gamma}(e_2)=\tau\gamma(e)$. For a monoid $F$, a \emph{monomial decomposition} of type $(F,I,J)$ is a
quadruple $(E_0,i_0,j_0,g)$ of a finite set $E_0$ and maps $i_0\colon E_0\to I$, $j_0\colon E_0\to J$ and
$g\colon E_0\to F$.

\begin{lemma}\label{lem:linearisation-rank}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $p\in\N$ with $p\ne0$, $F$ a monoid, $I$ and $J$ finite sets and $M\in M_{I\times J}(\ga{\Z/p}F)$.
There is a monomial decomposition $(E_0,i_0,j_0,g)$ of type $(F,I,J)$ with
$M=\ent(i_0,j_0,e\mapsto\dl{g(e)})$.
\item Let $I$, $J$ and $E_0$ be sets and $i_0\colon E_0\to I$, $j_0\colon E_0\to J$ maps. The map
$\ME\to(I\sqcup E_0)\times(J\sqcup E_0)$, $e\mapsto(\erow_{i_0}(e),\ecol_{j_0}(e))$, is injective.
\item Let $E_0$ be a set, $H$ and $H'$ monoids, $\varphi\colon H\to H'$ a monoid homomorphism, $\tau\in H$ and
$\gamma\colon E_0\to H$ a map. Then $\varphi(\elab_{\tau,\gamma}(e))=\elab_{\varphi(\tau),\varphi\circ\gamma}(e)$
for every $e\in\ME$.
\item Let $k$ be a field, $Q$ a group, $I$ and $E_0$ finite sets, $J$ a set, $i_0\colon E_0\to I$ and
$j_0\colon E_0\to J$ maps, $\tau\in Q$ and $q\colon E_0\to Q$ a map. Put
$\hat M=\ent(\erow_{i_0},\ecol_{j_0},e\mapsto(-1)^{\esgn(e)}\dl{\elab_{\tau,q}(e)})\in
M_{(I\sqcup E_0)\times(J\sqcup E_0)}(\ga kQ)$, with $(-1)^a$ as in \cref{def:heisenberg}(b), and let
$U\in M_{I\times E_0}(\ga kQ)$ and $W\in M_{E_0\times J}(\ga kQ)$ be the matrices with the entries
$U_{i,e}=[i_0(e)=i]$ and $W_{e,j}=-[j_0(e)=j]\,\dl{q(e)}$. Then
\[
\hat M=D_\tau\begin{pmatrix}0&U\\W&1\end{pmatrix},
\]
where $D_\tau\in M_{I\sqcup E_0}(\ga kQ)$ is the diagonal matrix all of whose diagonal entries are $\dl\tau$.
\item In the situation of~(d), if $Q$ and $J$ are finite, then
$\rk\reg(\hat M)=\rk\reg\bigl(\ent(i_0,j_0,e\mapsto\dl{q(e)})\bigr)+\card{E_0}\cdot\card Q$.
\item Let $k$ be a field, $Q$ a finite group, $E$, $I$, $J$ and $X$ finite sets, $\kappa\colon I\sqcup J\to X$
an injective map, and $\alpha\colon E\to I$, $\beta\colon E\to J$ and $c\colon E\to\ga kQ$ maps. Then
\[
\rk\reg\bigl(\ent(\kappa\circ\mathrm{in}_1\circ\alpha,\kappa\circ\mathrm{in}_2\circ\beta,c)
+\ent(\kappa\circ\mathrm{in}_2\circ\beta,\kappa\circ\mathrm{in}_1\circ\alpha,\adj c)\bigr)
=2\rk\reg\bigl(\ent(\alpha,\beta,c)\bigr),
\]
where $\adj c(e)=\adj{(c(e))}$.
\end{enumerate}
\end{lemma}
% Lean: MonomialDecomposition, exists_monomialDecomposition, entryRow, entryCol, entrySign, entryLabel, entryRow_entryCol_injective, map_entryLabel (B0080/Cayley/GeneratingSet.lean), sum_ite_and_eq, sum_ite_eq_and, entryMatrix_eq_diagonal_mul, rank_regularMatrix_entryMatrix (B0080/Cayley/Rank.lean), rank_regularMatrix_schur, rank_regularMatrix_diagonal_mul, rank_regularMatrix_entryMatrix_add_adjoint, selectionMatrix, selectionMatrix_mul_transpose, transpose_mul_single_mul, transpose_mul_entryMatrix_mul, fromBlocks_entryMatrix, adjoint_entryMatrix (B0080/Cayley/Matrix.lean)

\begin{proof}
(a) The matrices $\ent(i_0,j_0,e\mapsto\dl{g(e)})$ of monomial decompositions of type $(F,I,J)$ form an
additive submonoid of $M_{I\times J}(\ga{\Z/p}F)$: the empty index set gives $0$, and the disjoint union of two
index sets gives the sum. It contains $\Eu ij{\dl h}$ (one index), hence $\Eu ij{c\dl h}$ for $c\in\Z/p$, the sum
of $\bar c$ copies of $\Eu ij{\dl h}$ with $\bar c\in\{0,\dots,p-1\}$ the representative of $c$. As every $x\in\ga{\Z/p}F$ is
a finite sum of elements $c\dl h$ and $\Eu ijx$ is additive in $x$, it contains $\Eu ijx$ for every such $x$, and so
it contains $M=\sum_{i,j}\Eu ij{M_{ij}}$.

(b) The first component of the pair lies in $I$ only for $e_1$, and the second lies in $J$ only for $e_2$; so two
elements with the same pair lie in the same summand of $\ME$, and the component of the pair in $E_0$ determines $e$.

(c) Both sides are $\varphi(\tau)$ at $e_1$ and $e_3$, and $\varphi(\tau\gamma(e))=\varphi(\tau)\varphi(\gamma(e))$
at $e_2$.

(d) By~(b), each entry of $\hat M$ is a sum over $\ME$ with at most one nonzero term. At $(i,j)\in I\times J$ there
is none. At $(i,e)\in I\times E_0$ the only term comes from $e_1$ and is $\dl\tau$ if $i_0(e)=i$; at
$(e,j)\in E_0\times J$ it comes from $e_2$ and is $-\dl{\tau q(e)}=-\dl\tau\dl{q(e)}$ if $j_0(e)=j$; at
$(e,e')\in E_0\times E_0$ it comes from $e_3$ and is $\dl\tau$ if $e=e'$. These are the entries of the right side.

(e) Put $M=\ent(i_0,j_0,e\mapsto\dl{q(e)})$. Both $M_{ij}$ and $-(UW)_{ij}$ are the sum of the $\dl{q(e)}$ over the
$e\in E_0$ with $i_0(e)=i$ and $j_0(e)=j$, so $M+UW=0$. The matrix $D_\tau$ has the left inverse
$D_{\tau^{-1}}$, so by~(d) and \cref{lem:rank-rules}(b), $\rk\reg(\hat M)$ is the rank of the regular
matrix of $\begin{psmallmatrix}0&U\\W&1\end{psmallmatrix}$. Since $M+UW=0$,
\[
\begin{pmatrix}0&U\\W&1\end{pmatrix}
=\begin{pmatrix}1&U\\0&1\end{pmatrix}\begin{pmatrix}M&0\\0&1\end{pmatrix}\begin{pmatrix}1&0\\W&1\end{pmatrix},
\]
where the outer factors have the inverses $\begin{psmallmatrix}1&-U\\0&1\end{psmallmatrix}$ and
$\begin{psmallmatrix}1&0\\-W&1\end{psmallmatrix}$. By \cref{lem:rank-rules}(b), (d) and~(c), the rank is therefore
$\rk\reg(M)+\rk\reg(1)=\rk\reg(M)+\card{E_0}\cdot\card Q$.

(f) Let $A=\ent(\alpha,\beta,c)$ and let $\sigma\in M_{(I\sqcup J)\times X}(\ga kQ)$ have the entries
$\sigma_{x,y}=[\kappa(x)=y]$. Since $\tp\sigma\,\Eu xy r\,\sigma=\Eu{\kappa(x)}{\kappa(y)}r$ for $x,y\in I\sqcup J$
and $r\in\ga kQ$, conjugation by $\sigma$ composes the row and column maps of an entry matrix with $\kappa$. Since
$\adj A=\ent(\beta,\alpha,\adj c)$, comparing entries in the four blocks gives
$\ent(\mathrm{in}_1\circ\alpha,\mathrm{in}_2\circ\beta,c)+\ent(\mathrm{in}_2\circ\beta,\mathrm{in}_1\circ\alpha,\adj c)
=\begin{psmallmatrix}0&A\\\adj A&0\end{psmallmatrix}$. So the matrix on the left is
$\tp\sigma\begin{psmallmatrix}0&A\\\adj A&0\end{psmallmatrix}\sigma$. As $\kappa$ is injective,
$\sigma\tp\sigma=1$, and by \cref{lem:rank-rules}(a), (d) and~(e) the rank of the left side is
$\rk\reg\begin{psmallmatrix}0&A\\\adj A&0\end{psmallmatrix}=\rk\reg(A)+\rk\reg(\adj A)=2\rk\reg(A)$.
\end{proof}

\subsection{The generating set}\label{sec:generators}

This subsection constructs a finite set $S$ of elements of $G\times\Heis d$, for a suitable finite set $d$, from
an injective homomorphism $\iota$ of a free group into a group $G$, a monomial decomposition of a matrix $M$ over
the group algebra of the free group, and a finite set $\Lambda\subseteq G$. For an odd prime $p$ and a
homomorphism of $G$ to a finite group $Q$, the
rank of the regular matrix of the sum $y_S$ of the images of the elements of $S$ in $\ga{\F_p}{Q\times\Heis d}$ is
$v$ times that of its Schrödinger component $\rho(y_S)$ plus that of its remaining component $\tau(y_S)$
(\cref{prop:heisenberg-rank}), and $S$ is built so that $\rho(y_S)$ is $v$ times the image of the linearised matrix
of $M$ in $\ga{\F_p}Q$, placed in $M_V(\ga{\F_p}Q)$ along $e\mapsto(a_e,b_e)$, plus its adjoint
(\cref{lem:schroedinger-part}) while $\tau(y_S)$ has a right inverse (\cref{lem:abelian-part}).

The type 2 generators produce the linearised matrix, and the type 3 generators produce its adjoint. The type 1
and type 4 generators contribute zero to the Schrödinger component. Their role is to guarantee generation and
control the remaining component.

Under the augmentation of $\ga{\F_p}Q$, the matrix $\tau(y_S)$ maps to $\sum_{i\in\CI}\Tr{\cgen(i)_2.x}{\cgen(i)_2.z}$
(proof of \cref{lem:abelian-part}(b)). In this sum a generator with coordinates $x$ and $z$ contributes the matrix $\Tr xz$ of
\cref{def:wedderburn-matrices}, and for each index $e$ of the linearised matrix the generators of types 2 and 3
with $x=u_e$ contribute $2\sum_{z\in V}\Tr{u_e}z$. If $u_e$ is also the padding vector of $m$ padding indices,
each taken in type 4 with both signs $\sigma$ and both $\varepsilon\in\F_2$, the coefficient becomes $2+4m$, which
vanishes in $\F_p$ for odd $p$ and $m=(p-1)/2$; the padding indices of the second part, $p$ for each nonzero
$u\in V$, serve generation and contribute $4p\sum_{z\in V}\Tr uz=0$; what remains is the contribution
$2\card\Lambda\cdot1$ of type 1 (\cref{lem:abelian-part}(a)), which yields a right inverse of $\tau(y_S)$ when
$2\card\Lambda\ne0$ in $\F_p$ and $Q$ is a finite $p$-group (\cref{lem:abelian-part}(b)); such sets $\Lambda$
are provided by \cref{lem:symmetric-generators}.

\subsubsection{The construction}\label{sec:generators-construction}

\begin{lemma}\label{lem:symmetric-generators}
Let $G$ be a finitely generated group, $p$ a prime with $p\ne2$, and $\theta\colon\N\to G$ an injective
map with $\theta(m)\theta(m)\ne1$ for every $m\in\N$. Then there is a finite set $\Lambda\subseteq G$ that
generates $G$ such that $x^{-1}\in\Lambda$ for every $x\in\Lambda$, $1\notin\Lambda$, and $p$ does not
divide $2\card\Lambda$.
\end{lemma}
% Lean: exists_symmetric_generators (B0080/Chains/Basic.lean)

\begin{proof}
For a finite generating set $T_0$ of $G$, the set $\Lambda_0=(T_0\cup\{h^{-1}:h\in T_0\})\setminus\{1\}$
generates $G$, is closed under inverses and avoids $1$; if $p\nmid2\card{\Lambda_0}$, take $\Lambda=\Lambda_0$.
Otherwise choose $m$ with $y=\theta(m)\notin\Lambda_0$ (the image of $\theta$ is infinite) and put
$\Lambda=\Lambda_0\cup\{y,y^{-1}\}$: as $y^2\ne1$ and $\Lambda_0$ is closed under inverses, $y$, $y^{-1}$ are
distinct, different from $1$ and not in $\Lambda_0$, so $2\card\Lambda=2\card{\Lambda_0}+4\equiv4\not\equiv0\pmod p$.
\end{proof}

Throughout the rest of this subsection we fix a group $G$, $r\in\N$, finite sets $I$ and $J$, a homomorphism
$\iota\colon\Free{r+1}\to G$, a monomial decomposition $(E_0,i_0,j_0,g)$ of type $(\Free{r+1},I,J)$ in the
sense of \cref{lem:linearisation-rank}(a), a finite set $\Lambda\subseteq G$ and $p\in\N$. We write $t$ for the
generator $0$ of $\Free{r+1}$, $\ME=E_0\sqcup E_0\sqcup E_0$ as in \cref{sec:monomials-linear}, and
$\erow=\erow_{i_0}$ and $\ecol=\ecol_{j_0}$ for the maps of \cref{lem:linearisation-rank}. Elements of
$G\times\Heis d$ are written $s=(s_1,s_2)$ with $s_1\in G$ and $s_2\in\Heis d$, and elements of $\Heis d$ as
triples $(\varepsilon,x,z)$ as in \cref{def:heisenberg}, where
$(\varepsilon,x,z)^{-1}=(\varepsilon+\dotp zx,x,z)$.

\needspace{12\baselineskip}
\begin{definition}\label{def:generators}
In the situation just described:
\begin{enumerate}[label=(\alph*)]
\item The \emph{exponent sum} $\ex\colon\Free{r+1}\to\Z$ is the homomorphism into the additive group $\Z$
that sends every generator of $\Free{r+1}$ to $1$. Thus $\ex(ww')=\ex(w)+\ex(w')$,
$\ex(w^{-1})=-\ex(w)$, and $\ex(t^k)=k$ for $k\in\Z$.
\item The finite set $d$ is $\{\ast\}\sqcup\bigl((I\sqcup E_0)\sqcup(J\sqcup E_0)\bigr)$, so that $V=\F_2^d$. For
$x\in(I\sqcup E_0)\sqcup(J\sqcup E_0)$ let $e_x\in V$ be as in \cref{sec:heisenberg}. For $e\in\ME$ put
\[
a_e=e_{\mathrm{in}_1(\erow(e))},\qquad b_e=e_{\mathrm{in}_2(\ecol(e))},\qquad u_e=a_e+b_e\in V,
\]
where $\mathrm{in}_1$ and $\mathrm{in}_2$ are the inclusions of $I\sqcup E_0$ and $J\sqcup E_0$ into their disjoint
union.
\item The \emph{label exponent} is $K=1+\sum_{e\in E_0}\abs{\ex(g(e))}$, and the \emph{label} of $e\in\ME$ is
$\elab(e)=\elab_{t^K,g}(e)\in\Free{r+1}$; thus $\elab(e_1)=\elab(e_3)=t^K$ and $\elab(e_2)=t^Kg(e)$.
\item The \emph{padding index set} is
\[
\PI=\Bigl(\ME\times\nset{\bigl\lfloor\tfrac{\max(p-1,0)}2\bigr\rfloor}\Bigr)\sqcup\bigl(\{u\in V:u\ne0\}\times\nset p\bigr).
\]
The \emph{padding vector} $\padv\colon\PI\to V$ is $\padv(e,i)=u_e$ on the first part and $\padv(u,i)=u$
on the second part. We fix a bijection $\operatorname{idx}\colon\PI\to\nset{\card\PI}$, and for $x\in\PI$ and
$\sigma\in\{\tru,\fal\}$ the \emph{padding label} is
\[
\padl(x,\sigma)=t^{\pm(2K+1+\operatorname{idx}(x))}\in\Free{r+1},
\]
with the sign $+$ if $\sigma=\tru$ and $-$ if $\sigma=\fal$.
\item The \emph{index set} is
\[
\CI=(\Lambda\times\F_2)\sqcup(\ME\times V)\sqcup(\ME\times V)\sqcup
\bigl(\PI\times\{\tru,\fal\}\times\F_2\times V\bigr),
\]
whose four parts we call the parts of type 1, 2, 3 and 4.
\item For $(e,z)\in\ME\times V$ let
$s_{e,z}=\bigl(\iota(\elab(e)),\ (\esgn(e)+\dotp z{b_e},\ u_e,\ z)\bigr)\in G\times\Heis d$. The map
$\cgen\colon\CI\to G\times\Heis d$ is given by the table
\[
\begin{array}{llll}
\text{type}&\text{index }i&\cgen(i)_1&\cgen(i)_2\\\hline
1&(\lambda,\varepsilon)&\lambda&(\varepsilon,0,0)\\
2&(e,z)&\iota(\elab(e))&(\esgn(e)+\dotp z{b_e},u_e,z)\\
3&(e,z)&\iota(\elab(e))^{-1}&(\esgn(e)+\dotp z{b_e},u_e,z)^{-1}\\
4&(x,\sigma,\varepsilon,z)&\iota(\padl(x,\sigma))&(\varepsilon,\padv(x),z)
\end{array}
\]
so that $\cgen(e,z)=s_{e,z}$ on type 2 and $\cgen(e,z)=s_{e,z}^{-1}$ on type 3.
\item If $\iota$ is injective, the finite set $S\subseteq G\times\Heis d$ is $S=\{\cgen(i):i\in\CI\}$.
\end{enumerate}
\end{definition}
% Lean: exponentSum, exponentSum_mul, exponentSum_inv, exponentSum_zpow, Coordinate, MatrixEntry, coordinateVector, rowVector, colVector, entryVector, labelExponent, generatorLabel, PaddingIndex, paddingVector, paddingLabel, CayleyIndex, entryGenerator, cayleyGenerator, cayleyGeneratingSet (B0080/Cayley/GeneratingSet.lean)

\subsubsection{Distinctness}\label{sec:generators-distinct}

\begin{lemma}\label{lem:distinct}
In the situation of \cref{def:generators}:
\begin{enumerate}[label=(\alph*)]
\item For $e\in\ME$, $i\in I\sqcup E_0$ and $j\in J\sqcup E_0$,
$u_e(\mathrm{in}_1(i))=[\erow(e)=i]$ and $u_e(\mathrm{in}_2(j))=[\ecol(e)=j]$. Moreover $u_e\ne0$ for every $e\in\ME$,
the map $e\mapsto u_e$ is injective, and $\padv(x)\ne0$ for every $x\in\PI$.
\item For every $e\in\ME$, $1\le\ex(\elab(e))\le2K$. For $x\in\PI$ and $\sigma\in\{\tru,\fal\}$,
$\ex(\padl(x,\sigma))=\pm(2K+1+\operatorname{idx}(x))$ with the sign of \cref{def:generators}(d), and
$\padl(x,\lnot\sigma)=\padl(x,\sigma)^{-1}$.
\item If $\iota$ is injective, then $\cgen$ is injective; so the elements $\cgen(i)$, $i\in\CI$, of $S$ are
pairwise distinct, and $s\in S$ if and only if $s=\cgen(i)$ for some $i\in\CI$.
\end{enumerate}
\end{lemma}
% Lean: entryVector_apply_inl, entryVector_apply_inr, entryVector_ne_zero, entryVector_injective, paddingVector_ne_zero, exponentSum_generatorLabel, exponentSum_paddingLabel, paddingLabel_not, cayleyGenerator_injective, mem_cayleyGeneratingSet (B0080/Cayley/GeneratingSet.lean)

\begin{proof}
(a) The vector $b_e$ vanishes at every $\mathrm{in}_1(i)$ and $a_e(\mathrm{in}_1(i))=[\erow(e)=i]$, which gives the
first formula; the second is symmetric. Evaluating at $\mathrm{in}_1(\erow(e))$ gives $u_e\ne0$. If $u_e=u_{e'}$,
evaluating at $\mathrm{in}_1(\erow(e))$ and at $\mathrm{in}_2(\ecol(e))$ gives $\erow(e')=\erow(e)$ and
$\ecol(e')=\ecol(e)$, so $e=e'$ by \cref{lem:linearisation-rank}(b). Finally $\padv(x)$ is some $u_e$ or a
nonzero $u$.

(b) For $e_1$ and $e_3$, $\ex(\elab(e))=\ex(t^K)=K$, and $1\le K\le2K$. For $e_2$,
$\ex(\elab(e_2))=K+\ex(g(e))$ with $\abs{\ex(g(e))}\le K-1$ by the definition of $K$. The rest is
$\ex(t^k)=k$ and $t^{-k}=(t^k)^{-1}$.

(c) Three coordinates separate the elements. The coordinate $x$ of $\cgen(i)_2$ is $0$ for type 1 and
nonzero for the other types, by~(a): it is $u_e$ for types 2 and 3 (inversion keeps $x$) and $\padv(\xi)$ for
type 4, where $(\xi,\sigma,\varepsilon,z)$ denotes an index of type 4. For types 2, 3 and 4 the first component is $\iota(w)$ with $w=\elab(e)$, $\elab(e)^{-1}$ and
$\padl(\xi,\sigma)$ respectively, and by~(b) the exponent sum $\ex(w)$ lies in $[1,2K]$, lies in $[-2K,-1]$, and
has absolute value at least $2K+1$. So if $\cgen(i)=\cgen(i')$, the coordinate $x$ and, since $\iota$ is
injective, the labels show that $i$ and $i'$ have the same type. For type 1 the two components give
$(\lambda,\varepsilon)=(\lambda',\varepsilon')$. For type 2 the coordinate $x$ gives $u_e=u_{e'}$, so $e=e'$
by~(a), and the coordinate $z$ gives $z=z'$; for type 3 the same applies to the inverses. For type 4 the labels
have the same exponent sum $\pm(2K+1+\operatorname{idx}(\cdot))$, whose absolute value is positive, so
$\sigma=\sigma'$ and $\operatorname{idx}(\xi)=\operatorname{idx}(\xi')$, hence $\xi=\xi'$; the coordinates $\varepsilon$
and $z$ give the rest. The last assertion is the definition of $S$.
\end{proof}

\subsubsection{Properties of the generating set}\label{sec:generators-properties}

\begin{lemma}\label{lem:generator-properties}
In the situation of \cref{def:generators}, let $\iota$ be injective.
\begin{enumerate}[label=(\alph*)]
\item If $\lambda^{-1}\in\Lambda$ for every $\lambda\in\Lambda$, then $s^{-1}\in S$ for every $s\in S$.
\item If $1\notin\Lambda$, then $1\notin S$.
\item If $\Lambda$ generates $G$ and $p>0$, then $S$ generates $G\times\Heis d$.
\item If $p>0$, then $v\le\card S$.
\item With $\ell=1+\card I+\card J+2\card{E_0}$,
\[
\card S=2\card\Lambda+6\card{E_0}\cdot2^\ell+4\cdot2^\ell\Bigl(3\card{E_0}\Bigl\lfloor\frac{\max(p-1,0)}2\Bigr\rfloor
+p(2^\ell-1)\Bigr).
\]
If $p$ is a prime with $p\ne2$, then
$\card S=2\card\Lambda+6p\card{E_0}\cdot2^\ell+4p\cdot2^\ell(2^\ell-1)$.
\end{enumerate}
\end{lemma}
% Lean: inv_mem_cayleyGeneratingSet, one_notMem_cayleyGeneratingSet, closure_cayleyGeneratingSet, card_le_card_cayleyGeneratingSet (B0080/Cayley/GeneratingSet.lean), card_cayleyGeneratingSet, card_cayleyGeneratingSet_odd (P0021/Corollaries.lean)

\begin{proof}
By \cref{lem:distinct}(c), the elements of $S$ are the $\cgen(i)$, $i\in\CI$, and $\card S=\card\CI$.

(a) The inverse of $\cgen(\lambda,\varepsilon)$ is $(\lambda^{-1},(\varepsilon,0,0))=\cgen(\lambda^{-1},\varepsilon)$.
Inversion exchanges $\cgen$ of the index $(e,z)$ of type 2 and of the index $(e,z)$ of type 3. For type 4, with
$u=\padv(x)$, \cref{lem:distinct}(b) gives
\[
\bigl(\iota(\padl(x,\sigma)),(\varepsilon,u,z)\bigr)^{-1}
=\bigl(\iota(\padl(x,\lnot\sigma)),(\varepsilon+\dotp zu,u,z)\bigr)=\cgen(x,\lnot\sigma,\varepsilon+\dotp zu,z).
\]

(b) If $\cgen(\lambda,\varepsilon)=1$, then $\lambda=1\in\Lambda$; the elements of the other types have
$s_2.x\ne0$ (proof of \cref{lem:distinct}(c)).

(c) The elements $\cgen(\lambda,0)=(\lambda,1)$, $\lambda\in\Lambda$, generate $G\times\{1\}$. Let $c\in\Heis d$
with $c.x\ne0$. Since $p>0$, $\xi=(c.x,0)$ lies in the second part of $\PI$, with $\padv(\xi)=c.x$, so
$\cgen(\xi,\tru,c.\varepsilon,c.z)=(\iota(\padl(\xi,\tru)),c)\in S$, and multiplying by the inverse of
$(\iota(\padl(\xi,\tru)),1)\in\langle S\rangle$ gives $(1,c)\in\langle S\rangle$. Since $\ast\in d$, these
elements $c$ generate $\Heis d$ by \cref{lem:heisenberg-group}(b), and every $(g,c)$ is $(g,1)(1,c)$.

(d) Since $p>0$ and $e_\ast\ne0$, the pair $(e_\ast,0)$ lies in the second part of $\PI$, and
$z\mapsto((e_\ast,0),\tru,0,z)$ is an injective map from $V$ to $\CI$.

(e) The set $d$ has $\ell$ elements, so $\card V=2^\ell$, and $\card\ME=3\card{E_0}$. Hence
$\card\PI=3\card{E_0}\lfloor\max(p-1,0)/2\rfloor+p(2^\ell-1)$, and the four parts of $\CI$ have $2\card\Lambda$,
$3\card{E_0}\cdot2^\ell$, $3\card{E_0}\cdot2^\ell$ and $4\cdot2^\ell\card\PI$ elements. For an odd prime $p$,
$2\lfloor(p-1)/2\rfloor=p-1$, and the formula becomes the second one.
\end{proof}

\subsection{The adjacency rank of the encoded Cayley graph and the proof of \texorpdfstring{\cref{cor:encoding}}{Theorem 1.6}}\label{sec:adjacency}

This subsection computes the normalised adjacency rank over $\F_p$, for an odd prime $p$, of the Cayley
graph of a quotient $Q\times\Heis d$ of $G\times\Heis d$ with respect to the set $S$ of
\cref{def:generators}, where $Q$ is a finite $p$-group (\cref{prop:adjacency-rank}), and proves
\cref{cor:encoding}. We count the image of each generator with its multiplicity in the quotient; in
\cref{sec:cayley} we discard finitely many levels so that all remaining Cayley graphs are simple. By
\cref{lem:rank-rules}(h), (i) and \cref{prop:heisenberg-rank}, the rank is governed by the images
$\rho(y_S)$ and $\tau(y_S)$ of the sum $y_S$ of the elements of $S$: the first is $v$ times the symmetrised
linearised matrix (\cref{lem:schroedinger-part}), and the second has a right inverse
(\cref{lem:abelian-part}).

Throughout, we keep the data fixed in \cref{sec:generators-construction} and the notation of
\cref{def:generators}, and in addition we fix a prime $p$, a group $Q$ and a homomorphism $f\colon G\to Q$.
We use the notation of \cref{sec:heisenberg-rank}: $\widetilde X$ is the matrix over $\ga{\F_p}Q$ obtained
from a matrix $X$ over $\F_p$, and $\rho(y)$ and $\tau(y)$ are defined for $y\in\ga{\F_p}{Q\times\Heis d}$
by the formulas of \cref{prop:heisenberg-rank}, which make sense for every group $Q$. We write
$a,b\colon\ME\to V$ for the maps $e\mapsto a_e$ and $e\mapsto b_e$, and we put
\[
y_S=\sum_{i\in\CI}\dl{(f(\cgen(i)_1),\,\cgen(i)_2)}\in\ga{\F_p}{Q\times\Heis d},\qquad
c_e=(-1)^{\esgn(e)}\dl{f(\iota(\elab(e)))}\in\ga{\F_p}Q\quad(e\in\ME),
\]
with $(-1)^a\in\F_p$ as in \cref{def:heisenberg}(b). The integer $v=\card V$ is also read as an element
of $\F_p$.

\subsubsection{The Schrödinger part}\label{sec:adjacency-schroedinger}

\begin{lemma}\label{lem:schroedinger-part}
In this situation:
\begin{enumerate}[label=(\alph*)]
\item For every field $k$, every finite set $d'$ and all $u,w\in\F_2^{d'}$, in $M_{\F_2^{d'}}(k)$,
\[
\sum_{\varepsilon\in\F_2}\rho\bigl((\varepsilon,u,w)\bigr)=0
\qquad\text{and}\qquad
\sum_{(\varepsilon,w')\in\F_2\times\F_2^{d'}}\rho\bigl((\varepsilon,u,w')\bigr)=0.
\]
\item The sums of the contributions of the parts of type 1 and of type 4 vanish:
\[
\sum_{(\lambda,\varepsilon)\in\Lambda\times\F_2}\dl{f(\lambda)}\,\widetilde{\rho((\varepsilon,0,0))}=0,
\qquad
\sum_{(x,\sigma,\varepsilon,z)}\dl{f(\iota(\padl(x,\sigma)))}\,\widetilde{\rho((\varepsilon,\padv(x),z))}=0,
\]
the second sum over $\PI\times\{\tru,\fal\}\times\F_2\times V$.
\item If $p\ne2$, then
\[
\sum_{(e,z)\in\ME\times V}\dl{f(s_{e,z,1})}\,\widetilde{\rho(s_{e,z,2})}=v\cdot\ent(a,b,c),
\qquad
\sum_{(e,z)\in\ME\times V}\dl{f((s_{e,z}^{-1})_1)}\,\widetilde{\rho((s_{e,z}^{-1})_2)}=v\cdot\ent(b,a,\adj c),
\]
where $s_{e,z}=(s_{e,z,1},s_{e,z,2})$ and $\adj c(e)=\adj{(c_e)}$.
\item If $p\ne2$, then
$\rho(y_S)=v\cdot\bigl(\ent(a,b,c)+\ent(b,a,\adj c)\bigr)$ in $M_V(\ga{\F_p}Q)$.
\end{enumerate}
\end{lemma}
% Lean: sum_heisenbergRepresentation_phase, sum_heisenbergRepresentation_phase_prod, sum_smul_map_algebraMap, single_smul_map_single, entryCoefficient, two_ne_zero_of_ne, sum_generators_heisenberg, sum_paddings_heisenberg, sum_entries_heisenberg, sum_inverses_heisenberg, heisenbergImage_cayley (B0080/Cayley/Rank.lean)

\begin{proof}
We use two identities for a field $k$ and a group $Q$, both checked entrywise: for a finite family of
matrices $A_i$ over $k$ and $r\in\ga kQ$, $\sum_ir\widetilde{A_i}=r\,\widetilde{\sum_iA_i}$; and for
$q\in Q$, $\lambda\in k$ and indices $\alpha,\beta$, $\dl q\,\widetilde{\lambda\Eu\alpha\beta1}=\Eu\alpha\beta{\lambda\dl q}$.

(a) By \cref{def:heisenberg}(c), the entries of $\rho((0,u,w))$ and $\rho((1,u,w))$ at $(\alpha,\beta)$ are
$[\alpha=\beta+u](-1)^{\dotp w\beta}$ and $[\alpha=\beta+u](-1)^{1+\dotp w\beta}$, and by
\cref{lem:heisenberg-group}(c) the second is the negative of the first. The second identity follows by
writing the sum over $\F_2\times\F_2^{d'}$ as a sum over $w'$ of sums over $\varepsilon$.

(b) For fixed $\lambda$, the first sum over $\varepsilon$ is $\dl{f(\lambda)}$ times the image of
$\sum_\varepsilon\rho((\varepsilon,0,0))$, which is $0$ by~(a). In the second sum, for fixed $(x,\sigma)$ the
factor $\dl{f(\iota(\padl(x,\sigma)))}$ does not depend on $(\varepsilon,z)$, and the sum over $(\varepsilon,z)$
of $\rho((\varepsilon,\padv(x),z))$ is $0$ by the second identity of~(a).

(c) Since $p$ is a prime different from $2$, $2\ne0$ in the field $\F_p$. Fix $e\in\ME$. Then
$s_{e,z,1}=\iota(\elab(e))$ does not depend on $z$, and $s_{e,z,2}=(\esgn(e)+\dotp z{b_e},a_e+b_e,z)$. By the
first identity above and \cref{lem:heisenberg-group}(g),
\[
\sum_{z\in V}\dl{f(\iota(\elab(e)))}\,\widetilde{\rho(s_{e,z,2})}
=\dl{f(\iota(\elab(e)))}\,\widetilde{(-1)^{\esgn(e)}v\,\Eu{a_e}{b_e}1}
=\Eu{a_e}{b_e}{v\,c_e},
\]
the last step by the second identity. Summing over $e$ gives $v\cdot\ent(a,b,c)$. For the inverses,
$f((s_{e,z}^{-1})_1)=f(\iota(\elab(e)))^{-1}$, and $\rho((s_{e,z}^{-1})_2)=\tp{\rho(s_{e,z,2})}$ by
\cref{lem:heisenberg-group}(e). The sum over $z$ of these transposes is the transpose
$(-1)^{\esgn(e)}v\,\Eu{b_e}{a_e}1$ of the sum computed above, and the same two identities give
$\Eu{b_e}{a_e}{v\,(-1)^{\esgn(e)}\dl{f(\iota(\elab(e)))^{-1}}}=\Eu{b_e}{a_e}{v\,\adj{(c_e)}}$, since the
pushforward of $\dl h$ along inversion is $\dl{h^{-1}}$. Summing over $e$ gives the second identity.

(d) By \cref{prop:heisenberg-rank}(b), applied to the family $(f(\cgen(i)_1),\cgen(i)_2)_{i\in\CI}$,
$\rho(y_S)=\sum_{i\in\CI}\dl{f(\cgen(i)_1)}\widetilde{\rho(\cgen(i)_2)}$. Splitting the sum along the four
types of $\CI$ and using \cref{def:generators}(f), the parts of type 1 and 4 vanish by~(b), and the parts of
type 2 and 3 are the two sums of~(c).
\end{proof}

\subsubsection{The abelian part}\label{sec:adjacency-abelian}

\begin{lemma}\label{lem:abelian-part}
In this situation, let $p$ be odd.
\begin{enumerate}[label=(\alph*)]
\item In $M_{V\times V}(\F_p)$,
\[
\sum_{i\in\CI}\Tr{\cgen(i)_2.x}{\cgen(i)_2.z}=(2\card\Lambda)\cdot1.
\]
\item If $Q$ is a finite $p$-group and $2\card\Lambda\ne0$ in $\F_p$, then there is
$X\in M_{V\times V}(\ga{\F_p}Q)$ with $\tau(y_S)\,X=1$.
\end{enumerate}
\end{lemma}
% Lean: translationSum, nsmul_eq_zero_of_cast, sum_translationMatrix_cayley, exists_translationImage_mul_eq_one (B0080/Cayley/Rank.lean), IsPGroup.of_card (Mathlib/GroupTheory/PGroup.lean)

\begin{proof}
(a) For $u\in V$ put $\Sigma_u=\sum_{z\in V}\Tr uz$. We split the sum along the four types of $\CI$.
The $2\card\Lambda$ indices of type 1 contribute $\Tr00=1$ each (\cref{prop:wedderburn}(a)). An index $(e,z)$
of type 2 contributes $\Tr{u_e}z$, and so does the index $(e,z)$ of type 3, since inversion in $\Heis d$ keeps
the coordinates $x$ and $z$; so each of these two parts contributes $\sum_{e\in\ME}\Sigma_{u_e}$. For fixed
$x\in\PI$, the indices $(x,\sigma,\varepsilon,z)$ of type 4 contribute $\Tr{\padv(x)}z$, and summing over the two
values of $\sigma$ and of $\varepsilon$ gives $4\Sigma_{\padv(x)}$. Summing over the first part of $\PI$ gives
$((p-1)/2)\cdot4\cdot\Sigma_{u_e}$ for each $e\in\ME$, and summing over the second part gives $4p\,\Sigma_u$ for
each $u\ne0$. Altogether
\[
\sum_{i\in\CI}\Tr{\cgen(i)_2.x}{\cgen(i)_2.z}=(2\card\Lambda)\cdot1
+\sum_{e\in\ME}\bigl(2+4\cdot(p-1)/2\bigr)\Sigma_{u_e}+\sum_{u\ne0}4p\,\Sigma_u.
\]
Since $p$ is odd, $2+4\cdot(p-1)/2=2p$. The natural numbers $2p$ and $4p$ are $0$ in $\F_p$, so the last two
sums vanish.

(b) Put $T=\tau(y_S)$ and $\gamma=2\card\Lambda\in\F_p$, which is nonzero. By \cref{prop:heisenberg-rank}(b),
$T=\sum_{i\in\CI}\dl{f(\cgen(i)_1)}\widetilde{\Tr{\cgen(i)_2.x}{\cgen(i)_2.z}}$. The augmentation $\aug_Q$ of
\cref{def:augmentation} is a ring homomorphism with $\aug_Q(\lambda\dl q)=\lambda$ (\texttt{augmentation\_single},
\texttt{B0080/GroupRing/Nilpotent.lean}). So for all indices $\alpha,\beta\in V\times V$, by~(a),
\[
\aug_Q\bigl((\gamma^{-1}T)_{\alpha,\beta}\bigr)=\gamma^{-1}\sum_{i\in\CI}\Tr{\cgen(i)_2.x}{\cgen(i)_2.z}_{\alpha,\beta}
=\gamma^{-1}\gamma\,[\alpha=\beta]=[\alpha=\beta].
\]
Every element of $Q$ has order a power of $p$, since its order divides $\card Q$. The index set $V\times V$ is
finite and nonempty, so \cref{prop:unipotent}(b) gives $m\in\N$ with $(\gamma^{-1}T)^{p^m}=1$. Put
$X=\gamma^{-1}(\gamma^{-1}T)^{p^m-1}$. Since $p^m\ge1$,
$TX=(\gamma^{-1}T)(\gamma^{-1}T)^{p^m-1}=(\gamma^{-1}T)^{p^m}=1$.
\end{proof}

\subsubsection{The rank formula}\label{sec:adjacency-rank}

\begin{proposition}\label{prop:adjacency-rank}
In the situation of \cref{sec:generators-construction}, let $\iota$ be injective, $p$ a prime with $p\ne2$,
$Q$ a finite $p$-group, $f\colon G\to Q$ a surjective homomorphism, and suppose that $2\card\Lambda\ne0$ in
$\F_p$. Let $S$ be the set of \cref{def:generators}(g), let $N$ be the kernel of the homomorphism
$f\times\mathrm{id}\colon G\times\Heis d\to Q\times\Heis d$, and put
$\bar M=\ent(i_0,j_0,e\mapsto\dl{f(\iota(g(e)))})\in M_{I\times J}(\ga{\F_p}Q)$. Then
\[
\nark{\F_p}NS=\frac12+\frac{\rk\reg(\bar M)/\card Q+\card{E_0}}{v}.
\]
\end{proposition}
% Lean: coordinateVector_injective, normalizedAdjacencyRank_cayleyGeneratingSet (B0080/Cayley/Rank.lean), IsPGroup.of_card (Mathlib/GroupTheory/PGroup.lean)

\begin{proof}
Since $p$ is a prime different from $2$, it is odd, and $2\ne0$ in $\F_p$.

Step 1. The homomorphism $f\times\mathrm{id}$ is surjective, since $f$ is, and $Q\times\Heis d$ is finite. By
\cref{lem:rank-rules}(i),
$\nark{\F_p}NS=\rk\reg\bigl(\underline{\sum_{s\in S}\dl{(f\times\mathrm{id})(s)}}\bigr)/\card{Q\times\Heis d}$.
By \cref{lem:distinct}(c), $S$ is the image of the injective map $\cgen$, so the sum over $S$ is the sum over
$\CI$, which is $y_S$.

Step 2. By \cref{prop:heisenberg-rank}(a), $\rk\reg(\underline{y_S})=v\cdot\rk\reg(\rho(y_S))+\rk\reg(\tau(y_S))$.

Step 3. By \cref{lem:schroedinger-part}(d), $\rho(y_S)=v\cdot(\ent(a,b,c)+\ent(b,a,\adj c))$. Since $v\ne0$ in
$\F_p$ (\cref{prop:wedderburn}(b)), \cref{lem:rank-rules}(e) gives
$\rk\reg(\rho(y_S))=\rk\reg(\ent(a,b,c)+\ent(b,a,\adj c))$.

Step 4. Let $\kappa\colon(I\sqcup E_0)\sqcup(J\sqcup E_0)\to V$ be the map $x\mapsto e_x$ of
\cref{def:generators}(b). It is injective: $e_x$ takes the value $1$ at $x$, and $e_y$ takes the value $0$ there
if $y\ne x$. By definition $a=\kappa\circ\mathrm{in}_1\circ\erow$ and $b=\kappa\circ\mathrm{in}_2\circ\ecol$. So
\cref{lem:linearisation-rank}(f), applied to the finite sets $\ME$, $I\sqcup E_0$, $J\sqcup E_0$ and $V$, gives
$\rk\reg(\ent(a,b,c)+\ent(b,a,\adj c))=2\rk\reg(\ent(\erow,\ecol,c))$.

Step 5. By \cref{lem:linearisation-rank}(c), applied to the homomorphism $f\circ\iota$,
$f(\iota(\elab(e)))=f(\iota(\elab_{t^K,g}(e)))=\elab_{h,q}(e)$ with $h=f(\iota(t^K))$ and
$q=f\circ\iota\circ g$. So $c_e=(-1)^{\esgn(e)}\dl{\elab_{h,q}(e)}$, and \cref{lem:linearisation-rank}(e),
applied to the element $h$ of $Q$, gives $\rk\reg(\ent(\erow,\ecol,c))=\rk\reg(\bar M)+\card{E_0}\cdot\card Q$.

Step 6. By \cref{lem:abelian-part}(b), $\tau(y_S)$ has a right inverse, so by \cref{lem:rank-rules}(c),
$\rk\reg(\tau(y_S))=v^2\card Q$.

Step 7. By \cref{lem:heisenberg-group}(a), $\card{Q\times\Heis d}=2v^2\card Q$. Write $R=\rk\reg(\bar M)$.
Steps 1 to 6 give
\[
\nark{\F_p}NS=\frac{2v(R+\card{E_0}\card Q)+v^2\card Q}{2v^2\card Q}
=\frac12+\frac{R/\card Q+\card{E_0}}v,
\]
as $v>0$ and $\card Q>0$.
\end{proof}

\begin{proof}[Proof of \cref{cor:encoding}]
Let $p$, $r$, $a$, $b$, $M$, $G$ and $\iota$ be as in \cref{cor:encoding}; in this proof $a$ and $b$ are these
natural numbers. By \cref{lem:linearisation-rank}(a), applied with $p\ne0$, there is a monomial decomposition
$(E_0,i_0,j_0,g)$ of type $(\Free{r+1},\nset a,\nset b)$ with $M=\ent(i_0,j_0,e\mapsto\dl{g(e)})$. Let $t$ be the
generator $0$ of $\Free{r+1}$ and put $\theta(m)=\iota(t^{m+1})$ for $m\in\N$. Since $\ex(t^{m+1})=m+1$
(\cref{def:generators}(a)) and $\iota$ is injective, $\theta$ is injective, and $\theta(m)\theta(m)\ne1$ because
$\ex(t^{m+1}t^{m+1})=2m+2\ne0=\ex(1)$. By \cref{lem:symmetric-generators}, applied to the finitely generated
group $G$, the prime $p\ne2$ and the map $\theta$, there is a finite set $\Lambda\subseteq G$ that generates $G$, with $\lambda^{-1}\in\Lambda$ for every
$\lambda\in\Lambda$, $1\notin\Lambda$ and $2\card\Lambda\ne0$ in $\F_p$. This gives the data of
\cref{sec:generators-construction} with $I=\nset a$ and $J=\nset b$; let $d$ be the finite set and
$S\subseteq G\times\Heis d$ the set of \cref{def:generators}, and put $P=\Heis d$ and $\ell=\card d$. The second
natural number of the statement is $\card{E_0}$.

Let $H$ be a normal subgroup of $G$ such that $\idx GH$ is a power of $p$. Then $H$ has finite index, $G/H$ is a
finite $p$-group, and the quotient map $\pi\colon G\to G/H$ is surjective with kernel $H$, so that the kernel of
$\pi\times\mathrm{id}\colon G\times P\to G/H\times P$ is $H\times\{1\}$. By \cref{prop:adjacency-rank}, applied
to $f=\pi$,
\[
\nark{\F_p}{H\times\{1\}}S=\frac12+\frac{\rk\reg(\bar M)/\card{G/H}+\card{E_0}}{v},\qquad
\bar M=\ent(i_0,j_0,e\mapsto\dl{\pi(\iota(g(e)))}).
\]
Pushing an entry matrix forward along a homomorphism pushes its entries forward (\texttt{entryMatrix\_mapDomain},
\texttt{B0080/Cayley/Main.lean}), and $\push\varphi\dl h=\dl{\varphi(h)}$; so $\bar M=\push\pi\push\iota M$, and
$\rk\reg(\bar M)/\card{G/H}=\nrk H{\push\iota M}$ by \cref{lem:rank-rules}(h). Since $v=\card V=2^\ell$, this is
the displayed identity of \cref{cor:encoding}.

Finally $\card P=2v^2=2^{2\ell+1}$ by \cref{lem:heisenberg-group}(a), and by
\cref{lem:generator-properties}(c), (a), (b) and (d), $S$ generates $G\times P$, $s^{-1}\in S$ for every
$s\in S$, $1\notin S$, and $2^\ell=v\le\card S$.
\end{proof}

\section{Cayley graphs and the proof of \texorpdfstring{\cref{thm:cayley}}{Theorem 1.4}}\label{sec:cayley}

This section proves \cref{thm:cayley}. The group $\Gamma$ is $G\times P$, where $G$ is the Kazhdan group of
\cref{thm:embedding} for a free group carrying the matrix of \cref{thm:lueck}, and $P$ and $S$ are given by
\cref{cor:encoding}, so that the normalised adjacency ranks along the two chains are affine functions of Lück's
normalised nullities (\cref{prop:induction}). The chain along which the ranks converge is the intersection of
the two extended chains; the corresponding subgroups of the free group have $p$-power index in the terms of
the chain along which the nullities tend to $0$, so by \cref{lem:nullity-monotone} they still tend to $0$.

\begin{proof}[Proof of \cref{thm:cayley}]
Let $p$ be a prime with $p\ne2$. We construct the data of part (2) and then derive part (1).

Step 1 (the matrix over a free group). By \cref{thm:lueck} with $k=\F_p$, (i) and (ii), there are $r,a,b\in\N$,
$M\in M_{a\times b}(\ga{\F_p}{\Free r})$, residual chains $(c^1_j)$ and $(c^2_j)$ of $\Free r$ with $p$-power
indices and $L_1\in\R$ with $L_1\ge1$ such that $\nul M{c^1_j}\ge1$ for every $j$, $\nul M{c^1_j}\to L_1$ and
$\nul M{c^2_j}\to0$. If $r=0$, every subgroup of the trivial group $\Free0$ is $\Free0$, so
$\nul M{c^2_j}=\nul M{c^1_0}\ge1$ for every $j$, which contradicts $\nul M{c^2_j}\to0$. Hence $r=r_0+1$ with
$r_0\in\N$.

Step 2 (the Kazhdan group and the encoding). By the proof of \cref{thm:embedding}
(\texttt{exists\_kazhdan\_embedding}, \texttt{B0080/Embedding/Main.lean}), applied to the finitely generated group
$\Free{r_0+1}$, there are a finitely generated group $G$ with the real property (T) and an injective homomorphism
$\iota\colon\Free{r_0+1}\to G$ such that every residual chain of $\Free{r_0+1}$ with $p$-power indices is the
termwise preimage under $\iota$ of a residual chain of $G$ with $p$-power indices. This gives residual chains
$(d^1_j)$ and $(d^2_j)$ of $G$ with $p$-power indices and $\iota^{-1}(d^1_j)=c^1_j$, $\iota^{-1}(d^2_j)=c^2_j$ for
every $j$. By \cref{cor:encoding}, applied to $M$, $G$ and $\iota$, there are a group $P$,
natural numbers $\ell$ and $e$ with $\card P=2^{2\ell+1}$ and a finite set $S\subseteq G\times P$ that generates
$G\times P$, with $s^{-1}\in S$ for every $s\in S$, $1\notin S$ and $2^\ell\le\card S$, such that for every normal
subgroup $H$ of $G$ of index a power of $p$
\begin{equation}\label{eq:cayley-hrank}
\nark{\F_p}{H\times\{1\}}S=\frac12+\frac{\nrk H{\push\iota M}+e}{2^\ell}.
\end{equation}

Step 3 (ranks along the chains). By \cref{prop:induction}(d), $\nrk{d^1_j}{\push\iota M}=b-\nul M{c^1_j}$ for
every $j$. The subgroup $d^1_j\cap d^2_j$ is normal of finite index in $G$ and
$\iota^{-1}(d^1_j\cap d^2_j)=c^1_j\cap c^2_j$, so by \cref{prop:induction}(c) and \cref{lem:rank-rules}(g)
\[
\nrk{d^1_j\cap d^2_j}{\push\iota M}=\nrk{c^1_j\cap c^2_j}M=b-\nul M{c^1_j\cap c^2_j}\qquad(j\in\N).
\]
Since $c^1_j$ is normal and $c^1_j$ and $c^2_j$ have $p$-power index, $c^1_j\cap c^2_j$ has $p$-power index in
$\Free{r_0+1}$ (\texttt{exists\_index\_inf}, \texttt{B0080/Chains/Basic.lean}) and hence in $c^2_j$
(\texttt{exists\_relIndex\_of\_le}, \texttt{B0080/Chains/Basic.lean}). By \cref{lem:nullity-monotone} and since
normalised nullities are nonnegative (\texttt{Lueck.normalizedNullity\_nonneg},
\texttt{Lueck/Nullity/Basic.lean}), $0\le\nul M{c^1_j\cap c^2_j}\le\nul M{c^2_j}$, so
$\nul M{c^1_j\cap c^2_j}\to0$.

Step 4 (the chains and the shift). The sequence $(d^1_j\cap d^2_j)_j$ is a residual chain of $G$
(\texttt{IsResidualChain.inf}, \texttt{B0080/Chains/Basic.lean}), and its indices are powers of $p$
(\texttt{exists\_index\_inf}), as $d^1_j$ is normal. Since $P$ is finite, for every $l\in\N$ the sequences
$((d^1_{j+l}\cap d^2_{j+l})\times\{1\})_j$ and $(d^1_{j+l}\times\{1\})_j$ are residual chains of $G\times P$
(\texttt{IsResidualChain.prod\_bot}, \texttt{B0080/Chains/Basic.lean}). A finite set maps injectively to the
quotient by the terms of a residual chain for all large $j$ (\texttt{IsResidualChain.eventually\_injOn},
\texttt{B0080/Chains/Basic.lean}); applied to the finite set $\{1\}\cup S$ and the two chains with $l=0$, this gives
$l_0\in\N$ such that for every $j\ge l_0$ the quotient maps of $G\times P$ by $(d^1_j\cap d^2_j)\times\{1\}$ and by
$d^1_j\times\{1\}$ are injective on $\{1\}\cup S$. Put
\[
d_j=d^1_{j+l_0}\cap d^2_{j+l_0},\qquad d'_j=d^1_{j+l_0}\qquad(j\in\N);
\]
these are residual chains of $G$ (\texttt{isResidualChain\_shift}, \texttt{P0021/Chains.lean}) with $p$-power
indices and $d_j\le d'_j$, and $(d_j\times\{1\})_j$ and $(d'_j\times\{1\})_j$ are residual chains of $G\times P$.

Part (2). We take $G$, $P$, $\ell$, $S$, $(d_j)$ and $(d'_j)$ as above, $m=b+e$, the numbers $r_0+1$,
$a$ and $b$, the matrix $M$, the map $\iota$, the chain $c_j=c^1_{j+l_0}$ and $L_1$. Clause (a): $G$ is finitely generated, it has property (T) by
\cref{lem:real-complex}, $G\times P$ has property (T) by \cref{prop:product}(b), and $\card P=2^{2\ell+1}$.
Clause (b) is part of Step 2. Clause (c): $d_j\le d'_j$, the indices of $d_j$ and $d'_j$ in $G$ are powers of
$p$ (Steps 2 and 4), and for every subgroup $H$ of $G$ the index of $H\times\{1\}$ in $G\times P$ is $\idx GH\cdot2^{2\ell+1}$
(\texttt{Subgroup.index\_prod}, \texttt{Subgroup.index\_bot}, \texttt{Mathlib/GroupTheory/Index.lean}).
Clause (d): the quotient maps by $d_j\times\{1\}$ and $d'_j\times\{1\}$ are injective on $\{1\}\cup S$ by the
choice of $l_0$, as $j+l_0\ge l_0$; for $k\in\N$ the ball $\ball Sk$ is finite (\texttt{wordBall\_finite},
\texttt{B0080/Chains/Basic.lean}), so by \texttt{IsResidualChain.eventually\_injOn}, applied to the two residual
chains $(d_j\times\{1\})_j$ and $(d'_j\times\{1\})_j$, both maps are injective on $\ball Sk$ for all large $j$.
Clause (f): $\iota$ is injective, $(c_j)$ is a residual chain of $\Free{r_0+1}$ with $p$-power indices, as
$(c^1_j)$ is, $\iota^{-1}(d'_j)=c^1_{j+l_0}=c_j$ by Step 2, and $\nul M{c_j}\to L_1\ge1$ by Step 1.
Clauses (e) and (g): by~\eqref{eq:cayley-hrank} and Step 3, for every $j$,
\begin{align*}
\nark{\F_p}{d_j\times\{1\}}S&=\frac12+\frac{b-\nul M{c^1_{j+l_0}\cap c^2_{j+l_0}}+e}{2^\ell}
\;\longrightarrow\;\frac12+\frac{b+e}{2^\ell},\\
\nark{\F_p}{d'_j\times\{1\}}S&=\frac12+\frac{b+e}{2^\ell}-\frac{\nul M{c_j}}{2^\ell}
\;\longrightarrow\;\frac12+\frac{b+e}{2^\ell}-\frac{L_1}{2^\ell},
\end{align*}
by Steps 3 and 1. Since $\nul M{c_j}\ge1$, the terms of the second sequence are at most
$\frac12+\frac{b+e}{2^\ell}-\frac1{2^\ell}$.

Part (1). Put $\Gamma=G\times P$, $N_j=d_j\times\{1\}$, $N'_j=d'_j\times\{1\}$ and $L=\frac12+\frac{b+e}{2^\ell}$.
Clause (a) is (2)(a). Clause (b) is (2)(b), and $S$ is nonempty since $\card S\ge2^\ell\ge1$. Clause (c) was shown
in Step 4. Clause (d): since $(d'_j)$ is descending, $d_j\le d'_j\le d'_0$, so $N_j\le N'_0$ and $N'_j\le N'_0$;
the index of $N_j$ in $N'_0$ is $\idx{d'_0}{d_j}$ and that of $N'_j$ is $\idx{d'_0}{d'_j}$
(\texttt{relIndex\_prod\_bot}, \texttt{B0080/Chains/Basic.lean}), and both are powers of $p$
(\texttt{exists\_relIndex\_of\_le}), since the indices of $d_j$ and $d'_j$ in $G$ are. Clauses (e) and (f) are
(2)(d), and (g) is (2)(e). Clause (h): by (2)(g) and $0<2^\ell\le\card S$,
$\nark{\F_p}{N'_j}S\le L-1/2^\ell\le L-1/\card S$ for every $j$.
\end{proof}

\Needspace{12\baselineskip}
\section{Open questions}\label{sec:open}

The notation is that of \cref{sec:defs}.

\begin{enumerate}[label=(\arabic*)]
\item Let $p$ be a prime, $G$ a finitely generated group with property (T), $a,b\in\N$,
$A\in M_{a\times b}(\F_p[G])$ and $(c_j)$ a residual chain of $G$ whose indices $\idx G{c_j}$ need not
be powers of $p$. Does the sequence $(\nrk{c_j}A)_j$ of normalised ranks converge?
\item Can the group $G$ of \cref{thm:rank} be chosen finitely presented?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{clareLab}},
  shorthand = {CL26},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0080 at commit 5b563f85},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@online{Mimura2019,
  author       = {Mimura, Masato},
  title        = {An extreme counterexample to the {L}ubotzky--{W}eiss conjecture},
  date         = {2019-04-25},
  eprint       = {1809.08918v4},
  eprinttype   = {arxiv},
  eprintclass  = {math.GR},
  url          = {https://arxiv.org/abs/1809.08918v4}
}

@article{ErshovJaikinZapirain2010,
  author       = {Ershov, Mikhail and Jaikin-Zapirain, Andrei},
  title        = {Property ({T}) for noncommutative universal lattices},
  journaltitle = {Inventiones Mathematicae},
  volume       = {179},
  number       = {2},
  pages        = {303--347},
  date         = {2010},
  doi          = {10.1007/s00222-009-0218-2},
  eprint       = {0809.4095v2},
  eprinttype   = {arxiv}
}

@incollection{JaikinZapirain2019,
  author       = {Jaikin-Zapirain, Andrei},
  title        = {{$L^2$}-{B}etti numbers and their analogues in positive characteristic},
  booktitle    = {Groups St Andrews 2017 in Birmingham},
  editor       = {Campbell, C. M. and Parker, C. W. and Quick, M. R. and Robertson, E. F. and Roney-Dougal, C. M.},
  series       = {London Mathematical Society Lecture Note Series},
  number       = {455},
  publisher    = {Cambridge University Press},
  date         = {2019},
  pages        = {346--405},
  doi          = {10.1017/9781108692397.015},
  addendum     = {Preprint version: \url{https://matematicas.uam.es/~andrei.jaikin/preprints/surveyl2.pdf}}
}

@article{AbertJaikinZapirainNikolov2011,
  author       = {Ab{\'e}rt, Mikl{\'o}s and Jaikin-Zapirain, Andrei and Nikolov, Nikolay},
  title        = {The rank gradient from a combinatorial viewpoint},
  journaltitle = {Groups, Geometry, and Dynamics},
  volume       = {5},
  number       = {2},
  pages        = {213--230},
  date         = {2011},
  doi          = {10.4171/GGD/124},
  eprint       = {math/0701925v3},
  eprinttype   = {arxiv}
}

@misc{Abert2010,
  author       = {Ab{\'e}rt, Mikl{\'o}s},
  title        = {Some questions},
  howpublished = {Problem list, dated 2~November 2010},
  date         = {2010-11-02},
  url          = {https://users.renyi.hu/~abert/questions.pdf}
}

@article{Meszaros2020,
  author       = {M{\'e}sz{\'a}ros, Andr{\'a}s},
  title        = {The distribution of sandpile groups of random regular graphs},
  journaltitle = {Transactions of the American Mathematical Society},
  volume       = {373},
  number       = {9},
  pages        = {6529--6594},
  date         = {2020},
  doi          = {10.1090/tran/8127},
  eprint       = {1806.03736v4},
  eprinttype   = {arxiv}
}

@misc{Yoshida2026,
  author       = {Yoshida, Yuichi},
  title        = {Local Graph Limits Do Not Determine Normalized Adjacency Rank over {$\mathbb{F}_2$}},
  howpublished = {Hexagon preprint hexagon:2611.01037v1},
  date         = {2026-11-25},
  url          = {https://hexagonmath.org/2611.01037v1}
}

@misc{Claude2026,
  author       = {{Claude}},
  title        = {L{\"u}ck Approximation Fails in Positive Characteristic},
  howpublished = {Note 000195 of the GitHub repository anthropics/crypto-notes at commit a9d52cd5},
  date         = {2026-12-22},
  url          = {https://github.com/anthropics/crypto-notes}
}

@misc{BrendeClaude2026,
  author       = {Brende, Hans and {Claude Opus 5.5}},
  title        = {L{\"u}ck Approximation Fails in Positive Characteristic},
  howpublished = {GitHub repository HansBrende/papers, file Luck-Approximation-Fails-in-Positive-Characteristic/paper/main.pdf at commit a2c99b54 of 2~November 2026},
  date         = {2026-11-02},
  url          = {https://github.com/HansBrende/papers}
}

@misc{Naik2026,
  author       = {Naik, Gajesh},
  title        = {Expanding Signed Cubic Bipartite Graphs with Logarithmic Sign Girth, Linear 2-Torsion Excess, and Residual-Chain Rank Non-Uniqueness over Free Group Rings},
  howpublished = {GitHub repository Gajesh2007/math, folder 14-expanding-signed-cubic-graphs-and-residual-chain-rank-limits, first commit c1d2ad3b of 19~December 2026; PDF at commit a67e90fe},
  date         = {2026-12},
  url          = {https://github.com/Gajesh2007/math}
}

@misc{Ganz2026,
  author       = {Ganz, David},
  title        = {A Continuum of Torsion Growth Rates on One Closed Five-Manifold},
  howpublished = {Hexagon preprint hexagon:2612.06211v1},
  date         = {2026-12-22},
  url          = {https://hexagonmath.org/2612.06211v1}
}

@software{GroupApproximation2026,
  author       = {{The group-approximation authors}},
  title        = {group-approximation},
  howpublished = {GitHub repository SauersML/group-approximation, commit b4cbab68},
  date         = {2026},
  url          = {https://github.com/SauersML/group-approximation}
}

@software{Burton2026,
  author       = {Burton, Peter},
  title        = {hyperlinear-not-sofic},
  howpublished = {GitHub repository peterburton1728/hyperlinear-not-sofic, commit 5aab8250},
  date         = {2026},
  url          = {https://github.com/peterburton1728/hyperlinear-not-sofic}
}

@article{JaikinZapirainSouza2026,
  author       = {Jaikin-Zapirain, Andrei and Souza, Henrique},
  title        = {Sylvester domains and pro-$p$ groups},
  journaltitle = {Documenta Mathematica},
  volume       = {31},
  number       = {2},
  pages        = {453--502},
  date         = {2026},
  doi          = {10.4171/DM/1034},
  eprint       = {2402.14130v2},
  eprinttype   = {arxiv}
}

@article{BergeronLinnellLueckSauer2014,
  author       = {Bergeron, Nicolas and Linnell, Peter and L{\"u}ck, Wolfgang and Sauer, Roman},
  title        = {On the growth of {B}etti numbers in $p$-adic analytic towers},
  journaltitle = {Groups, Geometry, and Dynamics},
  volume       = {8},
  number       = {2},
  pages        = {311--329},
  date         = {2014},
  doi          = {10.4171/GGD/227},
  eprint       = {1204.3298v3},
  eprinttype   = {arxiv}
}

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row of the table below lists, for a numbered statement, the declarations whose statements
together give it and the files that contain them; a row may collect several declarations, among them
definitions and specialisations of more general declarations. Each declaration of a row belongs to
the development of the file of that row that contains it, and the path of each file says to which
development it belongs, as follows.

A path such as \texttt{B0080/Statements/Main.lean} denotes the file
\path{batches/B0080/B0080/Statements/Main.lean} of \cite{clarelab2026math} at commit
\texttt{\rev}, and the names in it are relative to the namespace \texttt{B0080}. A path such as
\texttt{GroupApproximation/Kazhdan/Kazhdan.lean}, \texttt{Lueck/Nullity/Basic.lean} or
\texttt{Shared/LinearAlgebra/RankBlocks.lean} denotes the file
\path{batches/B0080/vendor/GroupApproximation/GroupApproximation/Kazhdan/Kazhdan.lean},
\path{batches/B0080/vendor/Lueck/Lueck/Nullity/Basic.lean} or
\path{batches/B0080/vendor/Shared/Shared/LinearAlgebra/RankBlocks.lean} of \cite{clarelab2026math} at
the same commit, and the names in these files are written with their full namespaces. A path such as
\texttt{P0021/Theorems.lean} denotes the file \path{papers/P0021/lean/P0021/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0021}. A path such as
\path{Mathlib/GroupTheory/Index.lean} denotes that file of Mathlib at the commit \texttt{fc4f59e5}
recorded in the file \path{batches/B0080/lake-manifest.json} of \cite{clarelab2026math}, and the
names in it are written with their full namespaces. The directory \path{batches/B0080/vendor} of
\cite{clarelab2026math} ships, from the libraries \texttt{GroupApproximation}, \texttt{Shared} and
\texttt{Lueck} of other authors, only the Lean files in the import closure of the batch, with the
changes made for the versions of Lean and Mathlib of the batch recorded in the file
\path{batches/B0080/NOTICE}.

The statements of the paper are meant with the conventions of the formal statements, as follows. We
fix a universe $\mathcal U$ of sets that contains $\N$, $\R$ and $\C$ and is closed under the
constructions of this paper. Every group of this paper has its underlying set in $\mathcal U$, and in
the definitions of property (T) and of a Kazhdan pair the Hilbert spaces are those whose underlying
set lies in $\mathcal U$. An index or a relative index that is infinite has the value $0$. The rank of
a matrix over a field whose columns span an infinite dimensional space is $0$, and so is the nullity
of a matrix over a group algebra at a subgroup whose induced map has an infinite dimensional kernel.
For real numbers $x/0=0$. In particular $\nrk NA=0$ and $\nul MN=0$ if $N$ has infinite index.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:embedding}] \path{thm_embedding}, \path{Statements.KazhdanEmbedding}, \path{R0179}, \path{kazhdan_embedding}, \path{exists_kazhdan_embedding}, in \path{P0021/Theorems.lean}, \path{B0080/Statements/Main.lean}, \path{B0080/Verify.lean}, \path{B0080/Embedding/Main.lean}
\item[\cref{cor:residually-p}] \path{cor_residually_p}, \path{IsResiduallyP}, \path{exists_residualChain_of_isResiduallyP}, \path{infPrefix}, \path{infPrefix_succ}, \path{infPrefix_normal}, \path{infPrefix_index}, \path{infPrefix_le}, \path{thm_embedding}, \path{exists_index_inf}, \path{IsResidualChain.exists_notMem}, in \path{P0021/Chains.lean}, \path{P0021/Theorems.lean}, \path{B0080/Chains/Basic.lean}
\item[\cref{thm:rank}] \path{thm_rank}, \path{Statements.RankDependsOnChain}, \path{R0180}, \path{rank_depends_on_chain}, \path{cor_rank_nested}, \path{thm_rank_all_fields}, \path{normalizedRank_extendScalars}, in \path{P0021/Theorems.lean}, \path{B0080/Statements/Main.lean}, \path{B0080/Verify.lean}, \path{B0080/Rank/ChainDependence.lean}, \path{P0021/Rank.lean}, \path{P0021/Corollaries.lean}
\item[\cref{thm:cayley}] \path{thm_cayley}, \path{Statements.CayleyRankDependence}, \path{R0181}, \path{cayley_rank_dependence}, \path{cor_cayley_second_limit}, in \path{P0021/Theorems.lean}, \path{B0080/Statements/Main.lean}, \path{B0080/Verify.lean}, \path{B0080/Cayley/Main.lean}, \path{P0021/Cayley.lean}
\item[\cref{cor:alternating}] \path{cor_alternating}, \path{alternate}, \path{alternate_even}, \path{alternate_odd}, \path{alternate_cases}, \path{thm_cayley}, \path{cor_expander}, \path{permAction}, \path{permAction_apply}, \path{permAction_mul}, \path{permAction_one}, \path{permAction_add}, \path{permAction_smul}, \path{norm_permAction}, \path{sum_permAction}, \path{permRepresentation}, \path{meanZero}, \path{mem_meanZero}, \path{meanZeroAction}, \path{meanZeroRepresentation}, \path{meanZeroRepresentation_apply}, \path{norm_meanZero}, \path{norm_meanZeroRepresentation_sub}, \path{eq_zero_of_invariant}, \path{moved_le_of_closure}, \path{exists_moved_of_noInvariant}, \path{exists_moved_of_meanZero}, \path{cor_expander_quadratic}, \path{quadratic_identity}, \path{cayleyAdjacency_mulVec}, \path{correlation}, \path{conj_correlation}, \path{sum_correlation_inv}, \path{sum_norm_sub_sq}, in \path{P0021/Cayley.lean}, \path{P0021/Theorems.lean}, \path{P0021/Expander.lean}
\item[\cref{cor:encoding}] \path{cor_encoding}, \path{exists_monomialDecomposition}, \path{closure_cayleyGeneratingSet}, \path{inv_mem_cayleyGeneratingSet}, \path{one_notMem_cayleyGeneratingSet}, \path{card_le_card_cayleyGeneratingSet}, \path{normalizedAdjacencyRank_cayleyGeneratingSet}, \path{normalizedRank_ker}, \path{entryMatrix_mapDomain}, \path{exists_symmetric_generators}, \path{HeisenbergGroup.card_eq}, in \path{P0021/Cayley.lean}, \path{B0080/Cayley/GeneratingSet.lean}, \path{B0080/Cayley/Rank.lean}, \path{B0080/Rank/Quotient.lean}, \path{B0080/Cayley/Main.lean}, \path{B0080/Chains/Basic.lean}, \path{B0080/Heisenberg/Group.lean}
\item[\cref{def:property-t}] \path{HasPropertyT}, in \path{B0080/Statements/Main.lean}
\item[\cref{def:kazhdan-pair}] \path{GroupApproximation.IsKazhdanPair}, \path{GroupApproximation.HasKazhdanPropertyT}, \path{GroupApproximation.IsKazhdanPair.HasNoInvariantVectors}, in \path{GroupApproximation/Kazhdan/Kazhdan.lean}
\item[\cref{def:residual-chain}] \path{IsResidualChain}, in \path{B0080/Statements/Main.lean}
\item[\cref{def:normalised-rank}] \path{permutationImage}, \path{normalizedRank}, in \path{B0080/Statements/Main.lean}
\item[\cref{def:cayley-adjacency}] \path{cayleyAdjacency}, \path{normalizedAdjacencyRank}, in \path{B0080/Statements/Main.lean}
\item[\cref{def:word-ball}] \path{wordBall}, in \path{B0080/Statements/Main.lean}
\item[\cref{def:nullity}] \path{Lueck.inducedMap}, \path{Lueck.nullity}, \path{Lueck.normalizedNullity}, \path{Lueck.matrixAt}, \path{Lueck.pair}, in \path{Lueck/Definitions/Approximation.lean}, \path{Lueck/Nullity/Basic.lean}
\item[\cref{def:elementary}] \path{GroupApproximation.elementaryUnit}, \path{GroupApproximation.elementaryGroup}, in \path{GroupApproximation/Leavitt/ElementaryGroup.lean}
\item[\cref{thm:ejz}] \path{GroupApproximation.primeCharFinitelyGeneratedRingElementary_hasKazhdanPropertyT}, \path{GroupApproximation.isFinitelyGeneratedRing_iff_finiteType_zmod}, \path{GroupApproximation.IsFinitelyGeneratedRing}, \path{GroupApproximation.primeCharGeneralRankElementary_hasKazhdanPropertyT}, \path{GroupApproximation.elementaryGroup_finitelyGenerated_finiteField}, \path{GroupApproximation.elementaryUnit_mul}, \path{GroupApproximation.elementaryUnit_commutator}, \path{GroupApproximation.finiteElementaryGenerators}, \path{GroupApproximation.mem_finiteElementaryGenerators}, \path{GroupApproximation.elementaryCoefficientSubalgebraOver}, \path{GroupApproximation.elementaryMatrixUnitMap}, \path{GroupApproximation.elementaryMatrixUnitMap_elementaryUnit}, \path{GroupApproximation.elementaryGroup_map_le}, \path{GroupApproximation.elementaryGroupMap}, \path{GroupApproximation.elementaryGroupMap_apply}, \path{GroupApproximation.elementaryUnit_mem}, in \path{GroupApproximation/PropertyT/FinitelyGeneratedRing.lean}, \path{GroupApproximation/Steinberg/GeneralRankFiniteFieldPropertyT.lean}, \path{GroupApproximation/Leavitt/ElementaryGroup.lean}
\item[\cref{lem:nullity-monotone}] \path{Lueck.normalizedNullity_le}, \path{Lueck.nullity_le_relIndex_mul}, \path{Lueck.translate}, \path{Lueck.finrank_le_card_mul_finrank_invariants}, \path{Lueck.exists_fixed_ne_zero}, in \path{Lueck/Nullity/Monotone.lean}, \path{Lueck/Background/PGroups.lean}
\item[\cref{thm:lueck}] \path{thm_lueck}, \path{Lueck.Setting.exists_counterexample}, \path{Lueck.Setting.ofPrime}, \path{Lueck.IsCounterexample}, \path{Lueck.ResidualChain}, \path{Lueck.HasLimit}, \path{Lueck.HasPowerIndex}, \path{Lueck.ResidualChain.IsPChain}, in \path{P0021/Theorems.lean}, \path{Lueck/Theorem.lean}, \path{Lueck/Definitions/Approximation.lean}
\item[\cref{def:augmentation}] \path{augmentation}, in \path{B0080/GroupRing/Nilpotent.lean}
\item[\cref{prop:unipotent}] \path{matrix_pow_eq_zero}, \path{exists_pow_eq_one_of_augmentation}, \path{socleSeries}, \path{single_mul_mem_socleSeries}, \path{socleSeries_le_succ}, \path{mul_sub_augmentation_smul_mem}, \path{mul_mem_socleSeries}, \path{quotientRepresentation}, \path{exists_mem_socleSeries_succ_notMem}, \path{socleSeries_finrank_eq_top}, \path{augmentation_single}, \path{charP_monoidAlgebra}, \path{IsPGroup.iff_card}, \path{IsPGroup.card_modEq_card_fixedPoints}, in \path{B0080/GroupRing/Nilpotent.lean}, \path{Mathlib/GroupTheory/PGroup.lean}
\item[\cref{lem:real-complex}] \path{realIsometryHom}, \path{hasPropertyT_of_real}, in \path{B0080/Kazhdan/Complex.lean}
\item[\cref{prop:diagonal-commutator}] \path{diagUnit}, \path{diagUnit_val}, \path{diagUnit_mul}, \path{diagUnit_one}, \path{diagUnit_inv}, \path{single_mul_single_eq}, \path{weyl_eq}, \path{diagonal_update_eq}, \path{whitehead}, \path{diagUnit_mem}, \path{diagUnit_commutator}, \path{diagUnit_commutator_mem}, \path{diagonalUnitHom}, \path{diagonalUnitHom_val}, \path{diagonalUnitHom_mem_of_mem_commutator}, in \path{B0080/Elementary/Basic.lean}
\item[\cref{def:wreath}] \path{RegularWreathProduct}, \path{RegularWreathProduct.mul_left}, \path{RegularWreathProduct.mul_right}, \path{RegularWreathProduct.one_left}, \path{RegularWreathProduct.one_right}, \path{RegularWreathProduct.inv_left}, \path{RegularWreathProduct.inv_right}, \path{constDiagonal}, \path{shift}, \path{powerSequence}, \path{constDiagonal_left}, \path{constDiagonal_right}, \path{generatingSet}, \path{wreathSubgroup}, \path{dvd_sub_val}, \path{periodicSubgroup}, \path{reduction}, in \path{Mathlib/GroupTheory/RegularWreathProduct.lean}, \path{B0080/Embedding/WreathProduct.lean}
\item[\cref{prop:wreath-chain}] \path{constDiagonal}, \path{constDiagonal_injective}, \path{commutator_powerSequence_shift}, \path{shift_mem}, \path{powerSequence_mem}, \path{constDiagonal_mem}, \path{diagonalEmbedding}, \path{diagonalEmbedding_val}, \path{diagonalEmbedding_injective}, \path{diagonalEmbedding_mem_commutator}, \path{wreathSubgroup_fg}, \path{exists_residualChain}, in \path{B0080/Embedding/WreathProduct.lean}, \path{P0021/Instances.lean}, \path{B0080/Embedding/Periodic.lean}
\item[\cref{def:aug-kernel}] \path{unitHom}, \path{unitHom_val}, \path{augmentationKernel}, \path{matrixEntry}, \path{GroupApproximation.elementaryGroupMap}, \path{GroupApproximation.elementaryGroupMap_apply}, \path{GroupApproximation.elementaryMatrixUnitMap}, in \path{B0080/Embedding/Chain.lean}, \path{GroupApproximation/Leavitt/ElementaryGroup.lean}
\item[\cref{prop:kernel-chain}] \path{reductionHom}, \path{reductionHom_matrixEntry}, \path{mem_ker_reductionHom}, \path{ker_reductionHom_mono}, \path{augmentation_mapDomain}, \path{isPGroup_range_reductionHom}, \path{index_ker_reductionHom}, \path{diagonalUnitEmbedding}, \path{matrixEntry_diagonalUnitEmbedding}, \path{ext_matrixEntry}, \path{augmentation_matrixEntry}, \path{single_eq_one_iff}, \path{eq_of_mapDomain_eq}, \path{eq_single_of_mapDomain_eq_single}, \path{kernelChain}, \path{kernelChain_normal}, \path{kernelChain_antitone}, \path{index_kernelChain}, \path{diagonalUnitEmbedding_mem_kernelChain}, \path{comap_kernelChain}, \path{mem_range_of_forall_mem_sup}, \path{iInf_kernelChain_of_residualChain}, \path{support_one_apply_subset}, \path{IsPGroup.iff_card}, \path{Subgroup.index_ker}, in \path{B0080/Embedding/Chain.lean}, \path{P0021/Embedding.lean}, \path{Mathlib/GroupTheory/PGroup.lean}, \path{Mathlib/GroupTheory/Index.lean}
\item[\cref{def:regular}] \path{regularMatrix}, \path{adjoint}, \path{coeff_mapDomain_inv}, in \path{B0080/Rank/Regular.lean}
\item[\cref{lem:rank-rules}] \path{rank_regularMatrix_mul_mul}, \path{rank_regularMatrix_mul_left}, \path{rank_regularMatrix_mul_right}, \path{rank_regularMatrix_of_mul_eq_one}, \path{rank_regularMatrix_one}, \path{rank_regularMatrix_fromBlocks_zero_zero}, \path{rank_regularMatrix_fromBlocks_zero_diagonal}, \path{rank_regularMatrix_adjoint}, \path{rank_regularMatrix_smul}, \path{rank_regularMatrix_blockDiagonal}, \path{Matrix.rank_mul_le_left}, \path{Matrix.rank_mul_le_right}, \path{Matrix.rank_transpose}, \path{Matrix.rank_mul_eq_right_of_isUnit_det}, \path{Matrix.isUnit_det_of_right_inverse}, \path{smul_eq_iff_inv_mul_eq}, \path{permutationImage_eq_submatrix}, \path{normalizedRank_eq_sub}, \path{permutationImage_ker}, \path{normalizedRank_ker}, \path{cayleyAdjacency_eq}, \path{normalizedAdjacencyRank_ker}, \path{mapDomain_finsetSum}, \path{QuotientGroup.quotientKerEquivOfSurjective}, \path{Matrix.rank_fromBlocks_zero_zero}, \path{Matrix.rank_blockDiagonal}, \path{Lueck.rank_add_nullity}, \path{Lueck.index_cast_pos}, in \path{B0080/Rank/Regular.lean}, \path{Mathlib/LinearAlgebra/Matrix/Rank.lean}, \path{Mathlib/LinearAlgebra/Matrix/NonsingularInverse.lean}, \path{B0080/Rank/Basic.lean}, \path{B0080/Rank/Quotient.lean}, \path{Mathlib/GroupTheory/QuotientGroup/Basic.lean}, \path{Shared/LinearAlgebra/RankBlocks.lean}, \path{Lueck/Nullity/Basic.lean}
\item[\cref{prop:induction}] \path{quotientMap}, \path{quotientMap_mk}, \path{quotientMap_injective}, \path{coset_mul_eq}, \path{out_inv_mul_mem}, \path{cosetCoordinate}, \path{quotientMap_cosetCoordinate}, \path{cosetCoordinate_mul}, \path{cosetCoordinate_out_mul}, \path{kernelEquiv}, \path{nullity_map}, \path{index_eq_card_mul_index}, \path{normalizedNullity_map}, \path{normalizedRank_map}, \path{Subgroup.card_eq_card_quotient_mul_card_subgroup}, \path{isResidualChain_term}, \path{normalizedRank_map_chain}, \path{Lueck.mem_kernel}, \path{Lueck.pair_mapDomain}, in \path{B0080/Rank/Subgroup.lean}, \path{Mathlib/GroupTheory/Coset/Card.lean}, \path{B0080/Rank/ChainDependence.lean}, \path{Lueck/Nullity/Basic.lean}, \path{Lueck/Nullity/Scalars.lean}
\item[\cref{def:heisenberg}] \path{HeisenbergGroup}, \path{HeisenbergGroup.mul_phase}, \path{HeisenbergGroup.mul_x}, \path{HeisenbergGroup.mul_z}, \path{HeisenbergGroup.one_phase}, \path{HeisenbergGroup.one_x}, \path{HeisenbergGroup.one_z}, \path{HeisenbergGroup.inv_phase}, \path{HeisenbergGroup.inv_x}, \path{HeisenbergGroup.inv_z}, \path{negOnePow}, \path{heisenbergRepresentation}, \path{heisenbergRepresentation_apply}, in \path{B0080/Heisenberg/Group.lean}
\item[\cref{lem:heisenberg-group}] \path{zmod_two_cases}, \path{vector_add_self}, \path{HeisenbergGroup.equivProd}, \path{HeisenbergGroup.instGroup}, \path{HeisenbergGroup.card_eq}, \path{HeisenbergGroup.closure_x_ne_zero}, \path{negOnePow_zero}, \path{negOnePow_one}, \path{negOnePow_add}, \path{heisenbergRepresentation}, \path{heisenbergRepresentation_inv}, \path{sum_negOnePow_dotProduct}, \path{sum_heisenbergRepresentation}, \path{heisenbergGroup_group}, \path{heisenbergGroup_group_eq}, in \path{B0080/Heisenberg/Group.lean}, \path{P0021/Instances.lean}
\item[\cref{def:wedderburn-matrices}] \path{decompositionMatrix}, \path{decompositionInverse}, \path{leftRegularMatrix}, \path{translationMatrix}, \path{blockMatrix}, in \path{B0080/Heisenberg/Decomposition.lean}
\item[\cref{prop:wedderburn}] \path{translationMatrix_zero}, \path{vector_add_eq_zero_iff}, \path{natCast_card_ne_zero}, \path{decompositionInverse_mul_first}, \path{decompositionInverse_mul_second}, \path{decompositionInverse_mul}, \path{card_decompositionIndex}, \path{decompositionMatrix_mul_inverse}, \path{decompositionMatrix_mul_leftRegularMatrix}, \path{decompositionMatrix_mul_mul_inverse}, \path{Matrix.mul_eq_one_comm_of_equiv}, \path{Fintype.card_fun}, in \path{B0080/Heisenberg/Decomposition.lean}, \path{Mathlib/Data/Matrix/Mul.lean}, \path{Mathlib/Data/Fintype/BigOperators.lean}
\item[\cref{prop:heisenberg-rank}] \path{component}, \path{coeff_component}, \path{heisenbergImage}, \path{translationImage}, \path{heisenbergRegularMatrix}, \path{map_mul_smul_map_mul}, \path{heisenbergRegularMatrix_eq_sum}, \path{sum_smul_blockMatrix}, \path{regularMatrix_eq_submatrix}, \path{rank_regularMatrix_heisenberg}, \path{component_single}, \path{component_sum}, \path{sum_component_smul}, \path{heisenbergImage_sum}, \path{translationImage_sum}, in \path{B0080/Heisenberg/Decomposition.lean}
\item[\cref{lem:linearisation-rank}] \path{MonomialDecomposition}, \path{exists_monomialDecomposition}, \path{entryRow}, \path{entryCol}, \path{entrySign}, \path{entryLabel}, \path{entryRow_entryCol_injective}, \path{map_entryLabel}, \path{sum_ite_and_eq}, \path{sum_ite_eq_and}, \path{entryMatrix_eq_diagonal_mul}, \path{rank_regularMatrix_entryMatrix}, \path{rank_regularMatrix_schur}, \path{rank_regularMatrix_diagonal_mul}, \path{rank_regularMatrix_entryMatrix_add_adjoint}, \path{selectionMatrix}, \path{selectionMatrix_mul_transpose}, \path{transpose_mul_single_mul}, \path{transpose_mul_entryMatrix_mul}, \path{fromBlocks_entryMatrix}, \path{adjoint_entryMatrix}, in \path{B0080/Cayley/GeneratingSet.lean}, \path{B0080/Cayley/Rank.lean}, \path{B0080/Cayley/Matrix.lean}
\item[\cref{lem:symmetric-generators}] \path{exists_symmetric_generators}, in \path{B0080/Chains/Basic.lean}
\item[\cref{def:generators}] \path{exponentSum}, \path{exponentSum_mul}, \path{exponentSum_inv}, \path{exponentSum_zpow}, \path{Coordinate}, \path{MatrixEntry}, \path{coordinateVector}, \path{rowVector}, \path{colVector}, \path{entryVector}, \path{labelExponent}, \path{generatorLabel}, \path{PaddingIndex}, \path{paddingVector}, \path{paddingLabel}, \path{CayleyIndex}, \path{entryGenerator}, \path{cayleyGenerator}, \path{cayleyGeneratingSet}, in \path{B0080/Cayley/GeneratingSet.lean}
\item[\cref{lem:distinct}] \path{entryVector_apply_inl}, \path{entryVector_apply_inr}, \path{entryVector_ne_zero}, \path{entryVector_injective}, \path{paddingVector_ne_zero}, \path{exponentSum_generatorLabel}, \path{exponentSum_paddingLabel}, \path{paddingLabel_not}, \path{cayleyGenerator_injective}, \path{mem_cayleyGeneratingSet}, in \path{B0080/Cayley/GeneratingSet.lean}
\item[\cref{lem:generator-properties}] \path{inv_mem_cayleyGeneratingSet}, \path{one_notMem_cayleyGeneratingSet}, \path{closure_cayleyGeneratingSet}, \path{card_le_card_cayleyGeneratingSet}, \path{card_cayleyGeneratingSet}, \path{card_cayleyGeneratingSet_odd}, in \path{B0080/Cayley/GeneratingSet.lean}, \path{P0021/Corollaries.lean}
\item[\cref{lem:schroedinger-part}] \path{sum_heisenbergRepresentation_phase}, \path{sum_heisenbergRepresentation_phase_prod}, \path{sum_smul_map_algebraMap}, \path{single_smul_map_single}, \path{entryCoefficient}, \path{two_ne_zero_of_ne}, \path{sum_generators_heisenberg}, \path{sum_paddings_heisenberg}, \path{sum_entries_heisenberg}, \path{sum_inverses_heisenberg}, \path{heisenbergImage_cayley}, in \path{B0080/Cayley/Rank.lean}
\item[\cref{lem:abelian-part}] \path{translationSum}, \path{nsmul_eq_zero_of_cast}, \path{sum_translationMatrix_cayley}, \path{exists_translationImage_mul_eq_one}, \path{IsPGroup.of_card}, in \path{B0080/Cayley/Rank.lean}, \path{Mathlib/GroupTheory/PGroup.lean}
\item[\cref{prop:adjacency-rank}] \path{coordinateVector_injective}, \path{normalizedAdjacencyRank_cayleyGeneratingSet}, \path{IsPGroup.of_card}, in \path{B0080/Cayley/Rank.lean}, \path{Mathlib/GroupTheory/PGroup.lean}
\item[\cref{prop:finite-index}] \path{cocycle_mem}, \path{cocycle}, \path{cocycle_mul}, \path{cocycle_one}, \path{inducedAction}, \path{inducedAction_apply}, \path{inducedAction_mul}, \path{inducedAction_one}, \path{inducedAction_add}, \path{inducedAction_smul}, \path{norm_inducedAction}, \path{inducedRepresentation}, \path{inducedRepresentation_apply}, \path{hasKazhdanPropertyT_of_finiteIndex}, \path{isKazhdanPair_finiteIndex}, in \path{B0080/Kazhdan/FiniteIndex.lean}, \path{P0021/Kazhdan.lean}
\item[\cref{prop:product}] \path{leftFactor}, \path{representation_mul_apply}, \path{hasKazhdanPropertyT_prod}, \path{hasPropertyT_prod}, \path{isKazhdanPair_prod}, in \path{B0080/Kazhdan/Product.lean}, \path{P0021/Kazhdan.lean}
\end{itemize}
\end{small}

\section{Quantitative pairs for property (T)}\label{app:kazhdan}

We fix a function $\out$ that assigns to every nonempty set $X\in\mathcal U$ an element
$\out(X)\in X$. For a subgroup $H$ of a group $G$ this gives a map $\out\colon G/H\to G$ with
$\out(c)H=c$ for every $c\in G/H$, and we write $c_0=H\in G/H$ for the coset of $1$. For $g\in G$ and
$c\in G/H$ put
\[
\alpha(g,c)=\out(c)^{-1}\,g\,\out(g^{-1}c).
\]

\begin{proposition}\label{prop:finite-index}
Let $G$ be a group and $H\le G$ a subgroup of finite index.
\begin{enumerate}[label=(\alph*)]
\item If $(Q,\varepsilon)$ is a Kazhdan pair for $G$, then $(Q_H,\varepsilon)$ is a Kazhdan pair for
$H$, where $Q_H=\{\alpha(q,c):q\in Q,\ c\in G/H\}$.
\item If $G$ has the real property (T), then $H$ has the real property (T).
\end{enumerate}
\end{proposition}
% Lean: cocycle_mem, cocycle, cocycle_mul, cocycle_one, inducedAction, inducedAction_apply, inducedAction_mul, inducedAction_one, inducedAction_add, inducedAction_smul, norm_inducedAction, inducedRepresentation, inducedRepresentation_apply, hasKazhdanPropertyT_of_finiteIndex (B0080/Kazhdan/FiniteIndex.lean), isKazhdanPair_finiteIndex (P0021/Kazhdan.lean)

\begin{proof}
Part (b) follows from part (a). Since $g\,\out(g^{-1}c)H=c=\out(c)H$, we have $\alpha(g,c)\in H$, and
$\alpha(g_1g_2,c)=\alpha(g_1,c)\,\alpha(g_2,g_1^{-1}c)$ and $\alpha(1,c)=1$ by cancellation. Let $E$ be
a real Hilbert space and $\pi\colon H\to\Ort E$ a homomorphism. On the real Hilbert space $\hat E$ of
functions $F\colon G/H\to E$ with $\nrm F^2=\sum_{c\in G/H}\nrm{F(c)}^2$, the formula
$(\hat\pi(g)F)(c)=\pi(\alpha(g,c))F(g^{-1}c)$ defines, by these identities and because
$c\mapsto g^{-1}c$ permutes $G/H$, a homomorphism $\hat\pi\colon G\to\Ort{\hat E}$.

Let $(Q,\varepsilon)$ be a Kazhdan pair for $G$ and $\xi\in E$ a unit vector with
$\nrm{\pi(h)\xi-\xi}<\varepsilon$ for all $h\in Q_H$. Let $n=\idx GH$ and let $F_0\in\hat E$ be the
constant function with value $n^{-1/2}\xi$, a unit vector. For $q\in Q$ every value
$(\hat\pi(q)F_0-F_0)(c)=n^{-1/2}(\pi(\alpha(q,c))\xi-\xi)$ has norm less than $n^{-1/2}\varepsilon$,
so $\nrm{\hat\pi(q)F_0-F_0}<\varepsilon$, and the Kazhdan pair gives $y\in\hat E$, $y\ne0$, fixed by
every $\hat\pi(g)$. For $c\in G/H$ we have $\out(c)^{-1}c=c_0$, so the invariance under $\out(c)$
gives $y(c)=\pi(\alpha(\out(c),c))\,y(c_0)$; hence $y(c_0)\ne0$. Let $s=\out(c_0)$, which lies in $H$,
let $h'\in H$ and $h=sh's^{-1}$. Then $h^{-1}c_0=c_0$ and $\alpha(h,c_0)=h'$, so the invariance under
$h$ at $c_0$ gives $y(c_0)=\pi(h')\,y(c_0)$. Thus $y(c_0)$ is a nonzero vector fixed by $\pi(H)$.
\end{proof}

\begin{proposition}\label{prop:product}
Let $G$ and $P$ be groups, $P$ finite.
\begin{enumerate}[label=(\alph*)]
\item If $(Q,\varepsilon)$ is a Kazhdan pair for $G$, then $(K,\min(\varepsilon/2,1/4))$ is a Kazhdan
pair for $G\times P$, where $K=\{(q,1):q\in Q\}\cup\{(1,c):c\in P\}$.
\item If $G$ has the real property (T), then $G\times P$ has the real property (T) and property (T).
\end{enumerate}
\end{proposition}
% Lean: leftFactor, representation_mul_apply, hasKazhdanPropertyT_prod, hasPropertyT_prod (B0080/Kazhdan/Product.lean), isKazhdanPair_prod (P0021/Kazhdan.lean)

\begin{proof}
Part (b) follows from part (a) and \cref{lem:real-complex}. For (a) put
$\theta=\min(\varepsilon/2,1/4)$, let $E$ be a real Hilbert space, $\rho\colon G\times P\to\Ort E$ a
homomorphism and $\xi\in E$ a unit vector with $\nrm{\rho(k)\xi-\xi}<\theta$ for all $k\in K$. Let
$H=G\times\{1\}$, a normal subgroup, and $\Fix EH$ the closed subspace of vectors fixed by $\rho(H)$.
Write $\xi=a+m$ with $a\in\Fix EH$ and $m\in(\Fix EH)^\perp$, the orthogonal projections of $\xi$
(\texttt{GroupApproximation.KazhdanFixedSpace.fixedProjection}, \texttt{fixedProjection\_mem},
\texttt{subgroupMovingProjection}, \texttt{subgroupMovingProjection\_mem},
\path{subgroupMovingProjection_eq_sub_fixedProjection},
\path{GroupApproximation/Kazhdan/KazhdanFixedSpace.lean}).

First, $\nrm m<1/2$. Otherwise $m\ne0$. The restriction of $\rho|_H$ to the closed invariant
subspace $(\Fix EH)^\perp$ has no nonzero invariant vectors (\texttt{subgroupMovingRepresentation},
\texttt{subgroupMovingRepresentation\_hasNoInvariantVectors}, same file); composed with the
isomorphism $G\to H$, $g\mapsto(g,1)$ (\texttt{leftFactor}, \texttt{B0080/Kazhdan/Product.lean}), it
gives a homomorphism $G\to\Ort{(\Fix EH)^\perp}$, $g\mapsto\rho(g,1)$, with no nonzero invariant
vectors, so the Kazhdan pair $(Q,\varepsilon)$ gives $q\in Q$ with
$\varepsilon\nrm m\le\nrm{\rho(q,1)m-m}$
(\texttt{GroupApproximation.IsKazhdanPair.exists\_moved\_mul\_norm\_of\_noInvariant},
\texttt{GroupApproximation/Kazhdan/Kazhdan.lean}). As $\rho(q,1)a=a$, the right-hand side equals
$\nrm{\rho(q,1)\xi-\xi}<\theta\le\varepsilon/2$, so $\nrm m<1/2$, a contradiction. Hence
$\nrm a\ge1-\nrm m>1/2$.

Since $H$ is normal, the orthogonal projection onto $\Fix EH$ commutes with every $\rho(1,c)$
(\texttt{fixedProjection\_equivariant\_of\_normal}) and does not increase norms
(\texttt{norm\_sq\_fixedProjection\_add\_movingProjection}), so
$\nrm{\rho(1,c)a-a}\le\nrm{\rho(1,c)\xi-\xi}<1/4$ for every $c\in P$. Put
$\eta=\sum_{c\in P}\rho(1,c)a$. Then $\nrm{\eta-\card P\,a}\le\card P/4<\card P\,\nrm a$, so
$\eta\ne0$. The vector $\eta$ is fixed by every $\rho(1,c')$, as $c\mapsto c'c$ permutes $P$, and by
every $\rho(g,1)$, as $(g,1)$ commutes with every $(1,c)$ and fixes $a$. Since $(g,c)=(g,1)(1,c)$,
$\eta$ is fixed by $\rho(G\times P)$.
\end{proof}

\end{document}